\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\PSH}{\operatorname{PSH}}

\DeclareMathOperator{\interior}{int}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\dist}{dist}

\usepackage{tikz}
\title[Analytic discs and complete K\"ahler metrics]{An analytic disc criterion for complete K\"ahler metrics on bounded domains}
\author{Ryosuke Adachi}
\email{ryosuke.adc38@gmail.com}
\urladdr{https://orcid.org/0009-0004-2953-4345}
\date{December 27, 2026}
\begin{document}
\begin{abstract}
Which bounded domains $D\subset\mathbb C^n$, $n\ge2$, admit a complete
K\"ahler metric? Pseudoconvex domains do, and so does a ball minus a point.
We answer this question in terms of a smooth exhaustion $r\ge1$ of $D$
and its restrictions $v=r\circ h$ to analytic discs
$h\colon\overline\Delta\to D$, where $\Delta$ is the unit disc.
Write $M$ for the mean over $\partial\Delta$.
It is well known that $D$ is pseudoconvex if and only if $r$ can be
chosen so that $v(0)\le M(v)$ for all $h$.
We prove that $D$ admits a complete K\"ahler metric if and only if
$r$ can be chosen so that
$\int_\Delta|\nabla v|^2\log\frac1{|\zeta|}\,dA\le C\,M(v^2)$ for all
$h$, with $C$ independent of $h$.
Thus pseudoconvexity controls the value of $v$ at the center, and a
complete K\"ahler metric only its energy.
We also show that, for some smooth embedding $g$ of $\overline\Delta$
into a ball $B\subset\mathbb C^2$, holomorphic on $\Delta$, and every
compact $K\subsetneq\overline\Delta$, the domain $B\setminus g(K)$
admits a complete K\"ahler metric if and only if $K\cap\Delta$ is polar.
\end{abstract}
\maketitle
{\setcounter{tocdepth}{1}\hypersetup{linkcolor=black}\tableofcontents}
\section{Introduction}\label{sec:introduction}

Which bounded domains admit a complete K\"ahler metric?
Grauert \cite[Satz~7]{Gr56} proved that every pseudoconvex domain in
$\C^n$ does. One can also remove a relatively closed complete pluripolar set.
Diederich and Forn\ae ss observed this in \cite{DF82m} (see \cite[p.~477]{DF84}),
and Xieping Wang \cite[Theorem~5.1]{XW23} gives a proof.
Conversely, we showed in an earlier paper \cite[Theorem~1.2]{A} that,
for $n\ge2$, every bounded domain in $\C^n$ with a complete K\"ahler
metric is obtained by removing a relatively closed pluripolar set from
a pseudoconvex domain.
The problem is to decide which pluripolar sets are \emph{removable}, that is,
leave a domain with a complete K\"ahler metric.

\subsection{Results}\label{subsec:results}

Let $\Delta$ be the open unit disc in $\C$.
An \emph{analytic disc} in an open set $D$ is a map $h$ holomorphic
near $\overline\Delta$ with $h(\overline\Delta)\subset D$.
Write $dA$ for planar area, $d\sigma$ for normalized arc length
on $\partial\Delta$ and $\nabla$ for the Euclidean gradient.
For a real $C^1$ function $r$ on $D$, the \emph{Green energy} of
$r\circ h$ is
\begin{equation}\label{eq:intro-exhaustion}
 H_r(h)=\frac1{2\pi}\int_\Delta\log\frac1{|\zeta|}
           |\nabla(r\circ h)(\zeta)|^2\,dA(\zeta).
\end{equation}
A continuous function $r\colon D\to[0,\infty)$ is an
\emph{exhaustion} of $D$ if the set $\{x\in D:r(x)\le c\}$ is compact
for every $c$.

\begin{theorem}\label{thm:intrinsic}
Let $n\ge2$.
\begin{enumerate}
\item\label{it:intrinsic-domain}
A bounded domain $D\subset\C^n$ admits a complete K\"ahler metric if
and only if there exists a smooth exhaustion $r\colon D\to[1,\infty)$
such that for every analytic disc $h$ in $D$,
\begin{equation}\label{eq:intrinsic}
              H_r(h)\le\frac14\int_{\partial\Delta}(r\circ h)^2\,d\sigma .
\end{equation}
No smaller constant works for all bounded pseudoconvex domains.
\item\label{it:intrinsic-hole}
Let $A$ be any compact subset of a ball $B\subset\C^n$ and put
$D=B\setminus A$. The following two conditions are equivalent.
First, $D$ is connected and admits a complete K\"ahler metric.
Second, some smooth exhaustion $r\colon D\to[1,\infty)$ satisfies
\[
                 E_D(r):=\sup_h H_r(h)<\infty ,
\]
where the supremum is over all analytic discs in $D$.
If they hold, then $A$ is pluripolar.
\end{enumerate}
\end{theorem}

One function $r$ must work for all discs.
Any finite constant in place of $1/4$ also implies that a metric exists
(\cref{subsec:endpoint}).

Pseudoconvexity has a test of the same form. A domain $D$ is
pseudoconvex if and only if some smooth exhaustion
$r\colon D\to[1,\infty)$ satisfies
\[
      r(h(0))\le\int_{\partial\Delta}r\circ h\,d\sigma
      \qquad\text{for every analytic disc }h\text{ in }D ,
\]
since this means that $r$ is plurisubharmonic, and pseudoconvexity is
the existence of a smooth plurisubharmonic exhaustion
\cite[Chapter~I, Theorem~7.2]{Dem}.
This test bounds the value of $r$ at the center of a disc, while
\eqref{eq:intrinsic} bounds only the energy.
If $r$ passes this test, then Green's formula for $(r\circ h)^2$ gives
\eqref{eq:intrinsic} with $1/2$ in place of $1/4$.
For example, let $D=B\setminus\{0\}$, where $B$ is the unit ball in
$\C^2$, and let $h_\varepsilon(\zeta)=(\zeta/2,\varepsilon)$ for
$0<\varepsilon<1/2$.
The circles $h_\varepsilon(\partial\Delta)$ stay in one compact subset
of $D$, but $h_\varepsilon(0)=(0,\varepsilon)$ tends to the missing
point as $\varepsilon\to0$. Then
\[
\begin{aligned}
 r(h_\varepsilon(0))&\to\infty &&\text{for every exhaustion $r$ of $D$},\\
 \sup_\varepsilon H_r(h_\varepsilon)&<\infty
   &&\text{for some smooth exhaustion $r$ of $D$}.
\end{aligned}
\]
The first line shows that $D$ is not pseudoconvex.
The second follows from \cref{thm:intrinsic}~\ref{it:intrinsic-hole},
since $D$ admits a complete K\"ahler metric \cite[Satz~A]{Gr56}.

Our second result decides which parts of a disc are removable.
A set $A\subset\C^n$ is \emph{pluripolar} if $A\subset\{v=-\infty\}$ for
some plurisubharmonic function $v\not\equiv-\infty$ on $\C^n$, and
\emph{polar} if also $n=1$.
A closed set $A$ is \emph{complete pluripolar} if locally
$A=\{v=-\infty\}$ with $v\not\equiv-\infty$ plurisubharmonic.

\begin{theorem}\label{thm:graph}
Let $n\ge2$, and let $f\colon\overline\Delta\to\C^{n-1}$ be continuous
and holomorphic on $\Delta$. Put $g(z)=(z,f(z))$, and suppose that
$g(\overline\Delta)$ is complete pluripolar in $\C^n$.
For a compact set $K\subsetneq\overline\Delta$, put $I=K\cap\Delta$ and
$J=K\cap\partial\Delta$, and write $|J|$ for the length of $J$.
For every open ball $B\supset g(K)$,
\[
\begin{aligned}
 B\setminus g(K)\text{ admits a complete K\"ahler metric}
      &\iff I\text{ is polar},\\
 g(K)\text{ is complete pluripolar in }\C^n
      &\iff I\text{ is polar and }|J|=0.
\end{aligned}
\]
\end{theorem}

For $n=2$, there is such an $f$ that is smooth on $\overline\Delta$, by
Levenberg, Martin and Poletsky (\cref{lem:q8-8}).
Thus one can remove the boundary circle $g(\partial\Delta)$ from $B$,
although it is not complete pluripolar, but no circle
$g(\{|z|=t\})$ with $0<t<1$.
We exclude $K=\overline\Delta$, since $g(\overline\Delta)$ is complete
pluripolar and hence removable.
\Cref{thm:main} extends the theorem to sets with several or infinitely
many points over each point of the base.

The sets $g(K)$ all lie in the complete pluripolar set
$g(\overline\Delta)$. In general, a removable set need not lie in a closed
complete pluripolar set, even locally. In \cref{thm:circle} we give, for
every $n\ge2$, an explicit removable smooth circle in $\C^n$ for which this
fails near one point.

To our knowledge, both theorems are new.
Diederich and Pflug \cite[Theorem~1]{DP81}, after Ohsawa
\cite[Theorem~2.3]{Oh80b} for $C^1$ boundaries, showed that a domain
$D=\interior\overline D$ with a complete K\"ahler metric is pseudoconvex.
In \cref{thm:graph}, it was known that real analytic curves in $\C^2$, such as
the circles $g(\{|z|=t\})$ with $t<1$, are not removable \cite[Proposition~1]{DF82}, and that
$g(K)$ is not complete pluripolar if $|J|>0$ \cite[Proposition~2.18]{LMP}.

\subsection{Method of proof}\label{subsec:method}

The proofs of \cref{thm:intrinsic,thm:graph} rest on one observation,
but \cref{thm:graph} does not use \cref{thm:intrinsic}.
Write $dd^c=i\partial\bar\partial$. Let $D=G\setminus A$, where $G$ is a
domain and $A$ is the missing set. Suppose that an exhaustion $r$ of $D$ and
a plurisubharmonic function $u$ on $D$ satisfy
\begin{equation}\label{eq:intro-pair}
              i\partial r\wedge\bar\partial r\le dd^cu .
\end{equation}
Since $r$ tends to infinity at $A$, $v_t=\min(1,r/t)$ equals one near $A$,
and
\[
       i\partial v_t\wedge\bar\partial v_t\le dd^c(t^{-2}u).
\]
Where $u$ is bounded, the potential $t^{-2}u$ tends to zero uniformly as
$t\to\infty$. So we can cut off near $A$ at arbitrarily small cost.
If $u$ is not known to be bounded near $A$, an integrated form of this
estimate suffices.

\emph{\Cref{thm:intrinsic}.}
If $D$ admits a complete K\"ahler metric, it admits one of the form
$dd^c\Phi$ with $\Phi\ge1$ smooth (\cref{cor:q7-21,lem:gluing}).
From $\Phi$ and an exhaustion with bounded gradient we construct $r$ and $u$
with \eqref{eq:intro-pair} and $0\le u\le r^2/4$, and Green's formula yields
\eqref{eq:intrinsic}. If $D$ is a ball minus a compact set, we can take $u$
bounded, so the energies are uniformly bounded.
Conversely, \eqref{eq:intrinsic} says that
\[
 u(x)=\inf\Bigl\{\frac14\int_{\partial\Delta}(r\circ h)^2\,d\sigma-H_r(h):
        h(0)=x\Bigr\}
\]
is nonnegative, and this function is plurisubharmonic and satisfies
\eqref{eq:intro-pair} (\cref{lem:weighted-envelope}).
If $u$ were smooth, $dd^c(u+|z|^2)$ would be a complete K\"ahler metric.
Since $u$ need not be continuous a priori, we use the cutoffs $v_t$ twice.
First, the integrated estimate lets us extend $u$ across the missing set
to a pseudoconvex domain (\cref{prop:singular-criterion}).
Second, near the missing set, we replace $u$ by a sum of small
potentials of cutoffs. The sum converges uniformly, so it is continuous
and can be smoothed (\cref{lem:regular-pairs,thm:q7-8}).

\emph{\Cref{thm:graph}.}
Suppose that $B\setminus g(K)$ admits a complete K\"ahler metric.
Locally on $\Delta$, the functions $v_t\circ g$ equal one near $K$ and
tend to zero uniformly on compact sets that do not meet $K$, while their
energies tend to zero.
Thus $K\cap\Delta$ has capacity zero, so it is polar (\cref{thm:q7-3}).
The boundary circle escapes this argument because $g(\Delta)$ does not
meet $g(\partial\Delta)$. There, a peak function, that is, a
plurisubharmonic function that attains its maximum over $g(\overline\Delta)$
exactly on $g(J)$, provides the cutoffs that give a metric (\cref{thm:peak}).
If $I$ is polar, the rest of $g(K)$ is a countable union of complete
pluripolar sets, and countable unions of removable sets are removable if they
are closed (\cref{cor:q7-24}).
In the general form of the theorem, the set over $\overline\Delta$ may contain no
analytic disc. Then a positive closed current on this set takes the place of
$g(\Delta)$ (\cref{thm:slice-mass}). For a graph, it is integration over $g(\Delta)$.

\subsection{Relation to earlier work}\label{subsec:earlier}

\emph{Removable sets.}
Ohsawa first studied which closed sets can be removed from a pseudoconvex
domain so that a complete K\"ahler metric exists.
He proved that a closed $C^1$ submanifold of real codimension two can be
removed only if it is complex analytic \cite{Oh80a}.
Diederich and Forn\ae ss proved the same for real analytic sets of
codimension at least three \cite[Theorem~1]{DF82}.
They also constructed smooth submanifolds that can be removed but are not
complex analytic \cite[Theorem~2]{DF82}, or not even complete pluripolar
\cite[Theorems~2 and~3]{DF84}.
Their last example is the boundary of a complex graph over the unit ball
of $\C^2$, and corresponds to the boundary circle in \cref{thm:graph}.

\emph{Pluripolar graphs.}
We cannot omit the hypothesis that $g(\overline\Delta)$ is complete pluripolar in
\cref{thm:graph}. Levenberg, Martin and Poletsky constructed a function
$f$, holomorphic on $\Delta$ and continuous on $\overline\Delta$, whose
graph over some compact set $K\subset\partial\Delta$ of length zero is
not pluripolar \cite[proof of Theorem~2.20]{LMP}.
Then $B\setminus g(K)$ admits no complete K\"ahler metric by
\cref{thm:intrinsic}~\ref{it:intrinsic-hole}, although $K\cap\Delta$ is empty.
Here, $B\setminus g(K)$ is connected because $g(K)$ is totally disconnected.

\emph{Methods.}
For a given metric, completeness is equivalent to the existence of a
smooth exhaustion whose gradient is bounded in that metric
\cite[Chapter~VIII, Lemma~2.4]{Dem}.
In \cref{thm:intrinsic}, no metric is given, and we start from an
envelope of the kind studied by Poletsky \cite{Po93}.
For a form $dd^cv$ in place of $i\partial r\wedge\bar\partial r$, it is
that of Magn\'usson \cite[Corollary~1.2]{Ma12}. The form
$i\partial r\wedge\bar\partial r$ need not be closed.
We extend the envelope by adapting an argument from our earlier paper \cite{A}.
The sum of small potentials and its smoothing by Richberg's method come from
Diederich and Forn\ae ss \cite[p.~494]{DF84}, and the gluing of local metrics from
Xu Liu \cite[Proposition~2.1]{Liu}.

\subsection{Outline}\label{subsec:outline}

\Cref{sec:preliminaries} collects facts on pluripolar sets and metrics.
\Cref{sec:ends} defines cK-complements, the sets with locally complete
K\"ahler complement, and relates them to the energy of separating functions. \Cref{sec:discs} gives the disc formula and the local criterion.
\Cref{sec:intrinsic} proves \cref{thm:intrinsic}, including sharpness.
\Cref{sec:wermer} treats projection and the interior obstruction.
\Cref{sec:graphs} proves \cref{thm:graph} in a more general form and
finds the least closed supersets with either property.
\Cref{sec:rate-applications} computes how the energy decays when a
removed set in the interior approaches the boundary.
\Cref{sec:questions} constructs the circle of \cref{thm:circle} and ends with a
question about peak sets.

\subsection{Notation}\label{subsec:notation}

A domain is open and connected, and $S^1=\partial\Delta$ is the unit circle.
We use $d^c=\tfrac i2(\bar\partial-\partial)$, so that
$dd^c=i\partial\bar\partial$, and write
$Q(v)=dv\wedge d^cv=i\partial v\wedge\bar\partial v$ for a real $C^1$
function $v$.

\subsection{AI disclosure}\label{subsec:ai}
The proofs of the main results were found with GPT-6.3 Astra and Claude Fable~5.2.
The text, the comparison with the literature and checks of individual arguments were produced with GPT-6.3 Astra, Claude Fable~5.2 and Claude Opus~5.6.
\section{Preliminaries}\label{sec:preliminaries}

We fix the conventions on forms, currents and pluripolar sets, and state the known facts that the proofs use.

\subsection{Conventions}\label{subsec:preliminaries-conventions}

The conventions are those of \cite[Section~2.1]{A}.
Let $m\ge1$, and let $z_1,\dots,z_m$ be the coordinates of $\C^m$.

\emph{Forms and currents.}
We put $\beta=dd^c\lvert z\rvert^2$ and write $dV$ for the Lebesgue measure.
For real $(1,1)$-currents $T$ and $T'$, we write $T\le T'$ if $T'-T$ is positive.
For $T=i\sum_{j,k}T_{jk}\,dz_j\wedge d\bar z_k$ and a constant vector $\xi\in\C^m$, we put
\[
T(\xi,\bar\xi)=\sum_{j,k=1}^mT_{jk}\,\xi_j\bar\xi_k
\quad\text{and}\quad
\partial_\xi=\sum_{j=1}^m\xi_j\frac{\partial}{\partial z_j} .
\]
The current $T$ is positive if and only if $T(\xi,\bar\xi)$ is a positive measure for every $\xi$.
The \emph{trace measure} of a positive $(1,1)$-current $T$ is $T\wedge\beta^{m-1}$, and the coefficients of $T$ are measures bounded by a constant multiple of it.
The \emph{extension by zero} of a form on an open set $X$ to a larger open set $O$ has the coefficients of the form on $X$ and the coefficients $0$ on $O\setminus X$.
It is a current on $O$ if these coefficients are locally integrable in $O$.

For a real function $a$ in the Sobolev space $W^{1,2}_{\mathrm{loc}}$, the form $da\wedge d^ca=i\partial a\wedge\bar\partial a$ is defined with the distributional derivatives.
It is positive since $(da\wedge d^ca)(\xi,\bar\xi)=\lvert\partial_\xi a\rvert^2$.
For the Euclidean gradient $\nabla$, we have
\begin{equation}\label{eq:preliminaries-gradient}
da\wedge d^ca\wedge\beta^{m-1}=2^{m-2}(m-1)!\,\lvert\nabla a\rvert^2\,dV .
\end{equation}
Let $\mathcal J$ be the complex structure.
For every real tangent vector $Y$, we have
\begin{equation}\label{eq:preliminaries-levi}
(da\wedge d^ca)(Y,\mathcal J Y)=\tfrac12\bigl(da(Y)^2+da(\mathcal J Y)^2\bigr) .
\end{equation}

\emph{K\"ahler forms.}
The Riemannian metric of a K\"ahler form $\omega$ is $g_\omega(X,Y)=\omega(X,\mathcal J Y)$, and $d_\omega$ is its distance on a connected component.
We call $\omega$ \emph{complete} if $d_\omega$ is complete on every connected component.
For an open ball $B\subset\C^m$ with center $z_0$ and radius $r$, we use the complete K\"ahler form
\[
\omega_B=dd^c\bigl(-\log(r^2-\lvert z-z_0\rvert^2)\bigr) .
\]

\emph{Pluripolar sets.}
A subset of $\C^m$ is \emph{pluripolar} if it is contained in $\{v=-\infty\}$ for a plurisubharmonic function $v\not\equiv-\infty$ on $\C^m$.
By Josefson's theorem \cite{Jo78} (see also \cite[Theorem~6.8]{BT82}), local pluripolarity suffices.
Pluripolar sets have measure zero, and countable unions of pluripolar sets are pluripolar.
For $m=1$, we say \emph{polar}.
On a Riemann surface, polar means locally polar in holomorphic coordinates.
A closed subset $A$ of a complex manifold is \emph{locally pluripolar} if every point of the manifold has a connected coordinate neighborhood $P$ with a plurisubharmonic function on $P$, not identically $-\infty$, that is $-\infty$ on $A\cap P$.
A subset $A$ of an open set $\Omega\subset\C^m$ is \emph{complete pluripolar} in $\Omega$ if every point of $\Omega$ has a connected open neighborhood $O\subset\Omega$ and a plurisubharmonic function $v\not\equiv-\infty$ on $O$ with $A\cap O=\{v=-\infty\}$.

\emph{Mollifiers.}
We fix a smooth radial probability density $\eta$ on $\C^m$ with support in the closed unit ball, and we put $\eta_\varepsilon(z)=\varepsilon^{-2m}\eta(z/\varepsilon)$ for $\varepsilon>0$.
If $u\not\equiv-\infty$ is plurisubharmonic on a domain, then the smooth plurisubharmonic functions $u*\eta_\varepsilon$ decrease to $u$ at every point as $\varepsilon\to0$ \cite[Chapter~I, Theorem~5.5]{Dem}.

\emph{The function $1/\log(-t)$.}
For $t\le-e^2$, put $\chi(t)=1/\log(-t)$, and put $\chi(-\infty)=0$.
With $s=-t$ and $\ell=\log s\ge2$, we have
\begin{equation}\label{eq:preliminaries-chi}
\chi'(t)=\frac1{s\ell^2}>0,
\qquad
\chi''(t)=\frac1{s^2\ell^2}\Bigl(1+\frac2\ell\Bigr)>0 .
\end{equation}
Hence $\chi$ is convex and increasing with values in $[0,\tfrac12]$, and it is continuous at $-\infty$.
Continued affinely beyond $-e^2$, it is convex and nondecreasing on $\R$.
By \cite[Chapter~I, Theorem~5.6]{Dem}, $\chi\circ u$ is therefore plurisubharmonic for every plurisubharmonic function $u\le-e^2$.
If $u$ is smooth, then $d\log\log(-u)=du/(u\log(-u))$, and \eqref{eq:preliminaries-chi} gives
\begin{equation}\label{eq:preliminaries-loglog}
d\log\log(-u)\wedge d^c\log\log(-u)\le\chi''(u)\,du\wedge d^cu\le dd^c(\chi\circ u) .
\end{equation}

\subsection{Pluripolar sets and complete metrics}\label{subsec:preliminaries-facts}

We first quote the structure of bounded complete K\"ahler domains.

\begin{lemma}[{\cite[Theorem~1.2]{A}}]\label{fact:ambient}
Let $D\subset\C^n$, $n\ge2$, be a bounded domain and $\omega$ a complete K\"ahler form on $D$.
Then there is a pseudoconvex domain $G$ with $D\subset G\subset\interior\overline D$ and the following properties.
\begin{enumerate}
\item\label{it:ambient-pluripolar} The set $G\setminus D$ is pluripolar.
\item\label{it:ambient-current} The coefficients of $\omega$ are locally integrable in $G$, and the extension of $\omega$ by zero is a closed positive current on $G$.
\end{enumerate}
\end{lemma}

\begin{lemma}[{\cite[Lemma~3.1]{A}}]\label{fact:cutoff}
Let $X\subset\C^m$ be an open set and $\omega$ a complete K\"ahler form on $X$.
\begin{enumerate}
\item\label{it:cutoff-functions} There are functions $\chi_\nu\in C_c^\infty(X)$ with $0\le\chi_\nu\le1$ and $d\chi_\nu\wedge d^c\chi_\nu\le4^{-\nu}\omega$ for $\nu\ge1$.
For every compact set $K\subset X$, we have $\chi_\nu=1$ on $K$ for all large $\nu$.
\item\label{it:cutoff-null} If an open ball $B\subset\C^m$ meets $X$ and $\int_{B\cap X}\omega\wedge\beta^{m-1}<\infty$, then $B\setminus X$ has measure zero.
\end{enumerate}
\end{lemma}

\begin{lemma}\label{fact:pluripolar}
Let $O\subset\C^m$ be an open set and $A\subset O$ a relatively closed pluripolar set.
\begin{enumerate}
\item\label{it:pluripolar-removable} \textup{(\cite[Chapter~I, Theorem~5.24]{Dem})} Every plurisubharmonic function on $O\setminus A$ that is bounded above near every point of $A$ extends to a unique plurisubharmonic function on $O$.
\item\label{it:pluripolar-connected} \textup{(\cite[Chapter~I, Corollary~5.26]{Dem})} If $O$ is connected, then $O\setminus A$ is connected.
\end{enumerate}
\end{lemma}

For a compact subset $K$ of a bounded open ball $B\subset\C^m$, the relative capacity of Bedford and Taylor is
\[
C(K,B)=\sup\Bigl\{\int_K(dd^cu)^m:\ u\text{ plurisubharmonic on }B,\ 0<u<1\Bigr\} .
\]
The set $K$ is pluripolar if and only if $C(K,B)=0$ \cite[Proposition~6.4~(iii) and Theorem~6.9]{BT82}.

\Cref{lem:null-pluripolar} generalizes \cite[Lemma~3.3]{A} to a wider class of cutoff functions.

\begin{lemma}\label{lem:null-pluripolar}
Let $O\subset\C^m$ be an open set, $E\subset O$ a relatively closed set of measure zero, and $T$ a closed positive $(1,1)$-current on $O$.
Suppose there are continuous functions $b_\nu\colon O\to[0,1]$ in $W^{1,2}_{\mathrm{loc}}(O)$ such that $b_\nu=1$ on $E$ and $db_\nu\wedge d^cb_\nu\le4^{-\nu}T$ for $\nu\ge1$.
Assume that $b_\nu$ converges pointwise to the indicator function of $E$.
Then $E$ is pluripolar.
\end{lemma}

\begin{proof}
We follow the proof of \cite[Lemma~3.3]{A}, with $b_\nu$ in place of the functions $1-\chi_\nu$ there.
It shows for every ball $B$ with $\overline B\subset O$, every compact set $K\subset E\cap B$ and every plurisubharmonic function $u$ on $B$ with $0<u<1$ that $\int_K(dd^cu)^m=0$.
Hence $C(K,B)=0$, and $E$ is a countable union of such pluripolar sets $K$.

The Chern--Levine--Nirenberg bounds \cite[Chapter~III, (3.3)]{Dem} in that proof hold for every closed positive current $T$.
Stokes' theorem extends from smooth functions to continuous functions $b_\nu$ in $W^{1,2}_{\mathrm{loc}}$ by mollification, and the Cauchy--Schwarz inequality for $db_\nu\wedge d^cv\wedge\Theta$ with smooth $v$ and $\Theta$ holds almost everywhere.
The last step uses the weak convergence of the measures $(dd^cu_j)^m$ for regularizations $u_j$ of $u$ \cite[Theorem~2.1]{BT82}, for which the continuity of $b_\nu$ suffices.
\end{proof}

\begin{lemma}\label{lem:closed-pluripolar}
Let $X\subset\C^m$ be an open set, $\omega$ a complete K\"ahler form on $X$, and $O\subset\overline X$ an open set.
Suppose that there is a closed positive $(1,1)$-current $T$ on $O$ with $T=\omega$ on $O\cap X$.
Then $O\setminus X$ has measure zero and is pluripolar.
\end{lemma}

\begin{proof}
Let $B$ be an open ball with $\overline B\subset O$.
It meets $X$, and $\int_{B\cap X}\omega\wedge\beta^{m-1}\le\int_{\overline B}T\wedge\beta^{m-1}<\infty$.
By \cref{fact:cutoff}~\ref{it:cutoff-null}, $B\setminus X$ has measure zero, so $E=O\setminus X$ has measure zero.
Let $\chi_\nu$ be the functions of \cref{fact:cutoff}~\ref{it:cutoff-functions}, extended by zero, and put $b_\nu=1-\chi_\nu$.
Then $b_\nu=1$ on $E$, $b_\nu\to0$ pointwise on $O\cap X$, and $db_\nu\wedge d^cb_\nu\le4^{-\nu}T$ on $O$, since $T$ is positive and equal to $\omega$ on $O\cap X$.
\Cref{lem:null-pluripolar} gives the assertion.
\end{proof}

\begin{lemma}[Richberg {\cite[Chapter~I, Theorem~5.21]{Dem}}]\label{fact:richberg}
Let $X$ be a complex manifold, $\gamma$ a continuous positive definite $(1,1)$-form on $X$, and $\Phi$ a continuous plurisubharmonic function on $X$ with $dd^c\Phi\ge\gamma$ as currents.
Let $\lambda\colon X\to(0,1)$ be a continuous function.
Then there is a smooth strictly plurisubharmonic function $\widetilde\Phi$ on $X$ with $\Phi\le\widetilde\Phi\le\Phi+\lambda$ and $dd^c\widetilde\Phi\ge(1-\lambda)\gamma$.
\end{lemma}
\section{cK-complements, bounded potentials and the capacity}\label{sec:ends}

We characterize cK-complements by exhaustion pairs and by the
capacity $C_\infty$, and we glue local potentials to complete K\"ahler metrics.

\subsection{cK-complements with a closed extension}\label{subsec:ends-definition}

We define the closed sets studied in this paper by a condition on complete K\"ahler forms near their points.

\begin{definition}\label{def:end}
Let $n\ge1$, and let $B\subset\C^n$ be an open ball.
Let $A\subset B$ be a relatively closed set with $A\ne B$, and let $\omega$ be a K\"ahler form on $B\setminus A$.
We consider the following hypothesis on $(B,A,\omega)$.
\begin{enumerate}[label=\textup{(E)}]
\item\label{it:E} The form $\omega$ is complete, its coefficients are locally integrable in $B$, and its extension by zero is a closed current on $B$.
\end{enumerate}
Let $\Omega\subset\C^n$ be an open set.
A relatively closed set $A\subset\Omega$ is \emph{locally a cK-complement} in $\Omega$ if every point of $A$ has an open ball neighborhood $B\subset\Omega$ with the following property: $A\cap B\ne B$, and \ref{it:E} holds for $(B,A\cap B,\omega)$ with some K\"ahler form $\omega$ on $B\setminus A$.
The term is short for ``locally the complement of a complete K\"ahler domain''.
Here cK stands for complete K\"ahler.
We also call $A$ a \emph{cK-complement}.
\end{definition}

\begin{lemma}\label{lem:q7-1}
Assume \ref{it:E} for a relatively closed set $A$ in an open ball $B\subset\C^n$ and a K\"ahler form $\omega$ on $B\setminus A$.
\begin{enumerate}
\item\label{it:q7-1-pluripolar} The set $A$ is pluripolar and has measure zero, and $B\setminus A$ is connected.
\item\label{it:q7-1-potential} There is a plurisubharmonic function $\psi$ on $B$ that is smooth on $B\setminus A$ with $dd^c\psi=\omega$ there.
\item\label{it:q7-1-distance} For $x_0\in B\setminus A$, the function $\rho=d_\omega(x_0,\cdot)$ on $B\setminus A$ is locally Lipschitz and satisfies $d\rho\wedge d^c\rho\le\omega$ almost everywhere. Moreover, $\rho(x_j)\to\infty$ for every sequence $(x_j)$ in $B\setminus A$ that converges to a point of $A$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:q7-1-pluripolar} Let $T$ be the extension of $\omega$ by zero, a closed positive current on $B$.
Let $B_1$ be an open ball with $\overline{B_1}\subset B$ that meets $B\setminus A$.
Then $\int_{B_1\setminus A}\omega\wedge\beta^{n-1}<\infty$, so $B_1\cap A$ has measure zero by \cref{fact:cutoff}~\ref{it:cutoff-null}.
Thus the points near which $A$ has measure zero form a nonempty open and closed subset of $B$.
So $A$ has measure zero, and $B\subset\overline{B\setminus A}$.
By \cref{lem:closed-pluripolar} with $X=B\setminus A$ and $O=B$, the set $A$ is pluripolar.
By \cref{fact:pluripolar}~\ref{it:pluripolar-connected}, $B\setminus A$ is connected.

\ref{it:q7-1-potential} There is a plurisubharmonic function $\psi$ on $B$ with $dd^c\psi=T$.
This holds on every complex manifold $X$ with $H^2(X)=0$ and $H^{0,1}(X)=0$ \cite[Proposition~2.1]{Ma12}.
On $B\setminus A$, the Laplacian of $\psi$ is smooth, so $\psi$ is smooth there by elliptic regularity.

\ref{it:q7-1-distance} The distance function of a Riemannian metric is locally Lipschitz with $\lvert d\rho\rvert_{g_\omega}\le1$ almost everywhere.
By \eqref{eq:preliminaries-levi}, $(d\rho\wedge d^c\rho)(Y,\mathcal J Y)=\tfrac12(d\rho(Y)^2+d\rho(\mathcal J Y)^2)\le\omega(Y,\mathcal J Y)$ for every real tangent vector $Y$.
Since $\omega$ is complete on the connected manifold $B\setminus A$, closed bounded sets for $d_\omega$ are compact by the Hopf--Rinow theorem.
If $\rho(x_j)$ had a bounded subsequence, a further subsequence would converge in $B\setminus A$, which contradicts the convergence of $(x_j)$ to a point of $A$.
\end{proof}

\subsection{Bounded potentials}\label{subsec:ends-potential}

The potential $\psi$ of \cref{lem:q7-1} may tend to $-\infty$ at $A$.
We replace it by the bounded function $1/\log(-\psi)$, which Xu Liu \cite[Lemma~2.2]{Liu} used for the same purpose, and combine it with the distance $\rho$.

\begin{theorem}\label{thm:q7-2}
Assume \ref{it:E} for a relatively closed set $A$ in an open ball $B\subset\C^n$ and a K\"ahler form $\omega$ on $B\setminus A$.
Let $B'$ be a concentric open ball with $\overline{B'}\subset B$.
Then there are a plurisubharmonic function $\Psi$ on $B'$ with $0\le\Psi\le\tfrac12$, smooth on $B'\setminus A$, and a locally Lipschitz function $\rho'\ge0$ on $B'\setminus A$ such that
\begin{equation}\label{eq:ends-bounded-potential}
d\rho'\wedge d^c\rho'\le4\,dd^c\Psi\quad\text{almost everywhere on }B'\setminus A,
\end{equation}
and $\rho'(x_j)\to\infty$ for every sequence $(x_j)$ in $B'\setminus A$ that converges to a point of $A\cap B'$.
Consequently, $4\,dd^c\Psi+\omega_{B'}$ is a complete K\"ahler form on $B'\setminus A$.
\end{theorem}

\begin{proof}
Let $\psi$ and $\rho$ be as in \cref{lem:q7-1}, and let $\chi$ be the function of \cref{subsec:preliminaries-conventions}.

\emph{The potential.}
The function $\psi$ is bounded above on $B'$, and after subtracting a constant, we have $\psi\le-e^2$ on $B'$.
Hence $\Psi=\chi\circ\psi$ is plurisubharmonic on $B'$ with $0\le\Psi\le\tfrac12$.
It is smooth on $B'\setminus A$, where
\begin{equation}\label{eq:q7-1}
dd^c\Psi=\chi'(\psi)\,\omega+\chi''(\psi)\,d\psi\wedge d^c\psi .
\end{equation}

\emph{The function $\rho'$.}
On $B'\setminus A$, put
\[
\rho_1=\log\log(-\psi),\qquad\rho_2=\log\bigl(2\log\max(\rho,e)\bigr),\qquad\rho'=\max(\rho_1,\rho_2) .
\]
Both $\rho_1$ and $\rho_2$ are locally Lipschitz and at least $\log2$.
By \eqref{eq:preliminaries-loglog}, $d\rho_1\wedge d^c\rho_1\le dd^c\Psi$.

Put $s=-\psi$ and $\ell=\log s$.
Almost everywhere on the set where $\rho_2\ge\rho_1$ and $\rho>e$, we have $\rho^2\ge s$.
Hence $\rho^{-2}\le s^{-1}$ and $(\log\rho)^{-2}\le4\ell^{-2}$, and \cref{lem:q7-1}~\ref{it:q7-1-distance}, \eqref{eq:preliminaries-chi} and \eqref{eq:q7-1} give
\[
d\rho_2\wedge d^c\rho_2=\frac{d\rho\wedge d^c\rho}{\rho^2\log^2\rho}\le\frac4{s\ell^2}\,\omega=4\chi'(\psi)\,\omega\le4\,dd^c\Psi .
\]
On the set where $\rho\le e$, we have $d\rho_2=0$ almost everywhere.
Almost everywhere, $d\rho'$ is equal to $d\rho_1$ on $\{\rho_1\ge\rho_2\}$ and to $d\rho_2$ on $\{\rho_2\ge\rho_1\}$, which proves \eqref{eq:ends-bounded-potential}.
If $x_j\to a\in A\cap B'$, then $\rho(x_j)\to\infty$ by \cref{lem:q7-1}~\ref{it:q7-1-distance}, so $\rho'(x_j)\to\infty$.

\emph{Completeness.}
Put $\omega'=4\,dd^c\Psi+\omega_{B'}$, a K\"ahler form on $B'\setminus A$.
By \eqref{eq:preliminaries-levi} and \eqref{eq:ends-bounded-potential}, $d\rho'(Y)^2\le2\omega'(Y,\mathcal J Y)$ almost everywhere.
Mollifying the locally Lipschitz function $\rho'$ near a curve and using the continuity of $\omega'$, we see that $\rho'$ is $\sqrt2$-Lipschitz for the distance of $\omega'$ on each component.
Let $(x_j)$ be a Cauchy sequence for $\omega'$ in a component of $B'\setminus A$.
Since $\omega'\ge\omega_{B'}$ and $\omega_{B'}$ is complete, it converges to a point $x\in B'$.
Since $\rho'(x_j)$ is bounded, $x\notin A$, so $x_j\to x$ also for $\omega'$.
\end{proof}

\begin{remark}\label{rem:q7-5}
Let $D\subset\C^n$, $n\ge2$, be a bounded domain with a complete K\"ahler form $\omega$.
Let $G$ be the domain of \cref{fact:ambient}, and let $B$ be an open ball with $\overline B\subset G$.
Then \ref{it:E} holds for $A=B\setminus D$ in $B$ with the form $\omega+\omega_B$ on $B\cap D$.

Indeed, a Cauchy sequence for $\omega+\omega_B$ in a component of $B\cap D$ converges in $D$ for $\omega$ and in $B$ for $\omega_B$, hence to a point of $B\cap D$, and $\omega+\omega_B$ is complete.
By \cref{fact:ambient}~\ref{it:ambient-pluripolar}, $B\setminus D$ is pluripolar, so it has measure zero and is not equal to $B$.
By \cref{fact:ambient}~\ref{it:ambient-current}, the extension of $\omega$ by zero is closed on $B$, and that of $\omega_B|_{B\cap D}$ is the smooth form $\omega_B$.

In particular, $G\setminus D$ is locally a cK-complement in $G$.
\end{remark}

\subsection{Exhaustion pairs}\label{subsec:ends-pairs}

We recover a complete K\"ahler form from the two functions of
\cref{thm:q7-2}, under weaker regularity assumptions.

\begin{definition}\label{def:q7-6}
Let $\Omega\subset\C^n$ be open, and let $A\subset\Omega$ be a relatively closed set that contains no connected component of $\Omega$.
An \emph{exhaustion pair} for $A$ in $\Omega$ is a pair $(\Psi,\rho)$ of a bounded plurisubharmonic function $\Psi$ on $\Omega$ and a continuous function $\rho\colon\Omega\setminus A\to[0,\infty)$ with the following properties.
\begin{enumerate}
\item\label{it:q7-6-inequality} The function $\rho$ is in $W^{1,2}_{\mathrm{loc}}(\Omega\setminus A)$, and $dd^c\Psi-d\rho\wedge d^c\rho$ is a positive current on $\Omega\setminus A$.
\item\label{it:q7-6-limit} We have $\rho(x_j)\to\infty$ for every sequence $(x_j)$ in $\Omega\setminus A$ that converges to a point of $A$.
\end{enumerate}
\end{definition}

For an exhaustion pair $(\Psi,\rho)$ and $t>0$, put $v_t=\min(1,\rho/t)$ on $\Omega\setminus A$ and $v_t=1$ on $A$.
By \ref{it:q7-6-limit}, this function is continuous on $\Omega$ and equal to $1$ on a neighborhood of $A$.
Since $dv_t=0$ near $A$ and $dv_t\in\{0,d\rho/t\}$ almost everywhere, we have
\begin{equation}\label{eq:ends-truncation}
dv_t\wedge d^cv_t\le t^{-2}\,dd^c\Psi\quad\text{on }\Omega\text{ as currents.}
\end{equation}

If \ref{it:E} holds for $A$ in a ball $B$, then the pair $(4\Psi,\rho')$ of \cref{thm:q7-2} is an exhaustion pair for $A\cap B'$ in every concentric ball $B'$ with $\overline{B'}\subset B$, and $\rho'$ is locally Lipschitz.
Here, $A\cap B'\ne B'$ by \cref{lem:q7-1}~\ref{it:q7-1-pluripolar}.

\begin{lemma}\label{lem:q7-7}
Let $\Omega\subset\C^n$ be open and $A\subset\Omega$ a relatively closed set that has an exhaustion pair in $\Omega$.
Then $A$ has measure zero and is pluripolar.
In particular, the restriction of an exhaustion pair to a ball $B_0\subset\Omega$ is an exhaustion pair for $A\cap B_0$ in $B_0$.
\end{lemma}

\begin{proof}
Let $(\Psi,\rho)$ be an exhaustion pair for $A$ in $\Omega$.

\emph{Measure zero.}
Let $B$ be an open ball with $\overline B\subset\Omega$ that meets $\Omega\setminus A$.
By \eqref{eq:ends-truncation} and \eqref{eq:preliminaries-gradient}, the functions $v_t$ are in $W^{1,2}(B)$ and, with a constant $c$ that depends only on $n$,
\[
\int_B\lvert\nabla v_t\rvert^2\,dV\le ct^{-2}\int_Bdd^c\Psi\wedge\beta^{n-1}\to0\qquad(t\to\infty) .
\]
They converge pointwise and boundedly to the indicator function of $A$, which is therefore almost everywhere constant on $B$.
The constant is $0$ because $B\setminus A$ is a nonempty open set.
Hence the set of points near which $A$ has measure zero is open, closed and not empty in each component of $\Omega$, and $A$ has measure zero.

\emph{Pluripolarity.}
By \eqref{eq:ends-truncation}, the functions $b_\nu=v_{2^\nu}$ satisfy the hypotheses of \cref{lem:null-pluripolar} with $E=A$ and $T=dd^c\Psi$, so $A$ is pluripolar.
In particular, $A\cap B_0\ne B_0$ for every ball $B_0\subset\Omega$, which gives the last assertion.
\end{proof}

\subsection{The capacity}\label{subsec:ends-capacities}

We compare exhaustion pairs with separators of small energy and obtain
pairs with a continuous potential.

\begin{definition}\label{def:q7-16}
Let $n\ge1$, and let $\overline B\subset\C^n$ be a closed ball with interior $B$.
A \emph{form} on $\overline B$ is a continuous real $(1,1)$-form on $\overline B$.
It is \emph{positive} if it is positive semidefinite at every point.
\begin{enumerate}
\item\label{it:def-potential} Let $\mathcal P(\overline B)$ be the set of functions that are smooth and plurisubharmonic on a neighborhood of $\overline B$. For a positive form $\theta$ on $\overline B$, let $m(\theta)$ be the infimum of the numbers $s\ge0$ for which there is a function $\Psi\in\mathcal P(\overline B)$ with
\[
-s\le\Psi\le0\quad\text{and}\quad dd^c\Psi\ge\theta\qquad\text{on }\overline B .
\]
\item\label{it:def-capacity} Let $A,L\subset\overline B$ be disjoint compact sets.
A \emph{separator} of $A$ and $L$ is a real $C^1$ function near
$\overline B$ equal to one near $A$ and zero near $L$.
Let $\mathcal V(A,L)$ consist of the restrictions of these functions to $\overline B$. We put
\[
C_\infty(A,L)=\inf_{v\in\mathcal V(A,L)}m(dv\wedge d^cv) .
\]
\end{enumerate}
\end{definition}

We call $A$ and $L$ the \emph{plates}.
An \emph{admissible pair of size $s$} consists of a separator $v$
and a function $\Psi$ satisfying \ref{it:def-potential} with $\theta=dv\wedge d^cv$.
If the ball matters, we write $m^{\overline B}$ for $m$ and $C_\infty^{\overline B}$ for $C_\infty$.
Let $z_0$ be the center and $R$ the radius of $\overline B$.
The number $m(\theta)$ is finite, because the function $c(\lvert z-z_0\rvert^2-R^2)$ is admissible in \ref{it:def-potential} for large $c$.
Since $\mathcal V(A,L)$ is not empty, $C_\infty(A,L)$ is finite.

We also use $C_\infty^F(A,L)$ for disjoint compact subsets $A,L$ of an arbitrary compact set $F\subset\C^n$.
Here, $v,\Psi$ and the inequalities of \cref{def:q7-16} are required on some open neighborhood of $F$, which may depend on the pair.
For a closed ball $F$, this gives the same number.
Indeed, one can pull a pair on the closed ball back by a contraction toward its center.
For a factor sufficiently close to one, the pair still separates $A,L$ and the inequalities now hold on a neighborhood of the ball.

\begin{lemma}\label{lem:regular-pairs}
Let $A\ne B$ be relatively closed in an open ball $B$.
\begin{enumerate}
\item\label{it:pair-separate} If $A$ has an exhaustion pair in $B$, then for every closed ball $F\subset B$ and every compact $L\subset F\setminus A$ one has $C_\infty^F(A\cap F,L)=0$.
\item\label{it:separate-pair} Let $K\subset\overline B$ be compact with $K\cap B=A$.
If $C_\infty^{\overline B}(K,L)=0$ for every compact $L\subset\overline B\setminus K$, then $A$ has an exhaustion pair $(\Psi,\rho)$ in $B$ with $\Psi$ continuous on $B$ and $\rho$ of class $C^1$ on $B\setminus A$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:pair-separate} Let $(\Psi,\rho)$ be an exhaustion pair in $B$.
Choose $c\ge0$ with $\rho<c$ near $L$. For $t>0$, set
\[
 v=\min(1,(\rho-c)^+/t)\ \text{on } B\setminus A,\qquad v=1\ \text{on }A .
\]
Then $v$ is constant near each plate.
As in \eqref{eq:ends-truncation}, $dv\wedge d^cv\le t^{-2}dd^c\Psi$ on $B$.
Convolve both functions with the same radial mollifier of radius $\varepsilon$.
By the Cauchy--Schwarz inequality on each complex direction,
\[
 dv_\varepsilon\wedge d^cv_\varepsilon
 \le (dv\wedge d^cv)*\eta_\varepsilon
 \le t^{-2}dd^c\Psi_\varepsilon
\]
near $F$ for sufficiently small $\varepsilon$.
The two constant values persist by compactness, and $t^{-2}(\Psi_\varepsilon-\sup_B\Psi)$ has oscillation at most $t^{-2}(\sup_B\Psi-\inf_B\Psi)$.
Let $t\to\infty$.

\ref{it:separate-pair} Take an increasing compact exhaustion $L_j$ of $B\setminus A$.
Choose separators $v_j$ of $K,L_j$ on $\overline B$ with $0\le v_j\le1$ and smooth potentials $\Psi_j$ satisfying
\[
  -4^{-j}\le\Psi_j\le0,\qquad dv_j\wedge d^cv_j\le dd^c\Psi_j .
\]
The range restriction costs only a fixed factor, by composing a separator with $x\mapsto\sin^2(\pi x/2)$.
Put
\[
 \rho=\sum_{j\ge1}v_j\quad\text{on }B\setminus A,\qquad
 \Psi=\sum_{j\ge1}2^j\Psi_j\quad\text{on }B .
\]
The first sum is locally finite and tends to infinity at $A$, since each finite initial sum equals the number of its terms near $A$.
The second converges uniformly and is continuous plurisubharmonic.
On $B\setminus A$, Cauchy--Schwarz with $\sum_j2^{-j}=1$ gives
\begin{equation}\label{eq:weighted-separators}
 d\rho\wedge d^c\rho\le\sum_{j\ge1}2^j\,dv_j\wedge d^cv_j\le dd^c\Psi .
\end{equation}
The last inequality follows by taking distributional limits of the finite sums.
\end{proof}

\begin{theorem}\label{thm:q7-8}
Let $B\subset\C^n$ be an open ball, $A\subset B$ a relatively closed set with $A\ne B$, and $(\Psi,\rho)$ an exhaustion pair for $A$ in $B$.
Let $B'$ be a concentric open ball with $\overline{B'}\subset B$.
Then there is a bounded plurisubharmonic function $\widetilde\Phi$ on $B'$, smooth and strictly plurisubharmonic on $B'\setminus A$, such that \ref{it:E} holds for $A\cap B'$ in $B'$ with the form $\omega=dd^c\widetilde\Phi+\omega_{B'}$ on $B'\setminus A$.

Consequently, for a relatively closed set $A$ in an open set $\Omega\subset\C^n$, the following are equivalent.
\begin{enumerate}
\item\label{it:q7-8-end} The set $A$ is locally a cK-complement in $\Omega$.
\item\label{it:q7-8-pair} Every point of $A$ has an open ball neighborhood $B\subset\Omega$ such that $A\cap B$ has an exhaustion pair in $B$.
\end{enumerate}
\end{theorem}

The use of a sum of small potentials and Richberg smoothing follows Diederich and Forn\ae ss \cite[p.~494]{DF84}.
Here, the same sum of separators controls the distance to $A$.

\begin{proof}
\emph{A continuous potential.}
By \cref{lem:q7-7}, the set $A$ is pluripolar and $A\cap B'\ne B'$.
Apply both parts of \cref{lem:regular-pairs}, first to $F=\overline{B'}$ and then to $K=A\cap F$ in the ball $B'$.
This gives an exhaustion pair $(P,R)$ on $B'$ with $P$ continuous and $R$ of class $C^1$ off $A$.
On $B'\setminus A$, we have
\[
 \Phi=P+|z|^2,\qquad
 dd^c\Phi\ge\gamma:=\beta+dR\wedge d^cR .
\]
Since $\gamma$ is continuous and positive definite, \cref{fact:richberg} gives a smooth strictly plurisubharmonic function $\widetilde\Phi$ on $B'\setminus A$ with
$\Phi\le\widetilde\Phi\le\Phi+\tfrac12$ and $dd^c\widetilde\Phi\ge\tfrac12\gamma$.
It extends to a bounded plurisubharmonic function on $B'$ by \cref{fact:pluripolar}~\ref{it:pluripolar-removable}.

\emph{Completeness.}
Put $\omega=dd^c\widetilde\Phi+\omega_{B'}$ on $B'\setminus A$.
By \eqref{eq:preliminaries-levi}, $\omega(Y,\mathcal J Y)\ge\tfrac14 dR(Y)^2$.
Thus $R$ is $2$-Lipschitz for the metric distance on each component.
Every Cauchy sequence converges in $B'$ since $\omega\ge\omega_{B'}$.
Its $R$-values are bounded, so the limit lies off $A$ and convergence also holds for $\omega$.

\emph{Closed extension.}
Let $z_0$ and $r'$ be the center and the radius of $B'$.
The function $u=\widetilde\Phi-\log(r'^2-\lvert z-z_0\rvert^2)$ is plurisubharmonic and locally bounded on $B'$, and $dd^cu=\omega$ on $B'\setminus A$.
Let $K\subset A\cap B'$ be compact, and let $B''$ be an open ball with $K\subset B''$ and $\overline{B''}\subset B'$.
For suitable constants $c>0$ and $c'$, the function $w=c(u+\lvert z\rvert^2)+c'$ is plurisubharmonic on $B''$ with $0<w<1$.
Since $(dd^cw)^n\ge nc^n\,dd^cu\wedge\beta^{n-1}$ and $K$ is pluripolar, we have
\[
\int_Kdd^cu\wedge\beta^{n-1}\le\frac1{nc^n}\,C(K,B'')=0 .
\]
So the closed positive current $dd^cu$ has no mass on $A\cap B'$.
Since $A$ has measure zero and $u$ is smooth off $A$, it is the extension of $\omega$ by zero, and \ref{it:E} holds on $B'$.

\emph{The equivalence.}
If \ref{it:q7-8-end} holds, then \cref{thm:q7-2} on a smaller concentric ball that still contains the point gives \ref{it:q7-8-pair}.
The converse is the first part of the theorem, applied on such a ball.
\end{proof}

By \cref{lem:q7-7}, the balls in both conditions of \cref{thm:q7-8} can be taken arbitrarily small.
So if $A$ is locally a cK-complement in $\Omega$, then $A\cap\Omega_0$ is locally a cK-complement in every open set $\Omega_0\subset\Omega$.

\begin{theorem}\label{thm:q7-20}
Let $\Omega\subset\C^n$ be an open set and $A\subset\Omega$ a relatively closed set that contains no connected component of $\Omega$.
The following two conditions are equivalent.
\begin{enumerate}
\item\label{it:cap-end} The set $A$ is locally a cK-complement in $\Omega$.
\item\label{it:cap-infty} Every point of $A$ has a closed ball neighborhood $\overline B\subset\Omega$ such that $C_\infty(A\cap\overline B,L)=0$ for every compact set $L\subset\overline B\setminus A$.
\end{enumerate}
\end{theorem}

\begin{proof}
By \cref{thm:q7-8} a cK-complement has local exhaustion pairs.
Thus \cref{lem:regular-pairs}~\ref{it:pair-separate} proves \ref{it:cap-infty}.
Conversely, for each ball in \ref{it:cap-infty} with $A\cap B\ne B$, part \ref{it:separate-pair} of the lemma with $K=A\cap\overline B$ gives an exhaustion pair on $B$.
By \cref{thm:q7-8}, this suffices.

It remains to show that $A$ has empty interior, so that $A\cap B\ne B$ for all these balls.
Otherwise, since $A$ contains no component of $\Omega$, the interior $V$ of $A$ has a boundary point $q\in\Omega$, and $q\in A$.
The ball $B$ of condition \ref{it:cap-infty} at $q$ meets $V$ and is not contained in $A$.
As just proved, $A\cap B$ has an exhaustion pair in $B$, so it has measure zero by \cref{lem:q7-7}, a contradiction.
\end{proof}

\subsection{Complete K\"ahler domains}\label{subsec:complete-domains}

We pass from local potentials to a complete K\"ahler metric on the whole complement.
The method of gluing is that of Xu Liu \cite[Proposition~2.1]{Liu}.

\begin{lemma}\label{lem:gluing}
Let $n\ge1$, and let $G\subset\C^n$ be a pseudoconvex domain.
Let $A\ne G$ be a relatively closed subset of $G$ that is locally a cK-complement in $G$.
Then there is a smooth function $W\ge1$ on $G\setminus A$, locally bounded near every point of $G$, such that $dd^cW$ is a complete K\"ahler form on $G\setminus A$.
\end{lemma}

\begin{proof}
We add squares of local potentials, multiplied by cutoff functions, and a convex function of an exhaustion function of $G$ that compensates the negative terms.

\emph{Local potentials.}
By \cref{lem:q7-7}, exhaustion pairs restrict to smaller balls. So every point $a\in A$ is the center of arbitrarily small balls $B_a'\subset G$ on which \cref{thm:q7-8} gives a bounded function $\widetilde\Phi$.
Let $\varrho$ be the radius of $B_a'$.
Then $\varphi_a=\widetilde\Phi-\log(\varrho^2-\lvert z-a\rvert^2)$ is plurisubharmonic on $B_a'$, smooth on $B_a'\setminus A$ and bounded on every smaller concentric ball, and $\omega_a=dd^c\varphi_a$ is a complete K\"ahler form on $B_a'\setminus A$.

\emph{The covering.}
Let $(G_k)_{k\ge1}$ be an exhaustion of $G$ by compact sets with $G_k\subset\interior G_{k+1}$, and put $G_k=\varnothing$ for $k\le0$.
For each $k\ge0$, we cover the compact set $A\cap(G_{k+1}\setminus\interior G_k)$ by finitely many open balls $U_i'$ with centers $a_i$ in this set.
We choose them so that there are concentric open balls $U_i$ with
\[
\overline{U_i'}\subset U_i,\qquad \overline{U_i}\subset B_{a_i}'\subset\interior G_{k+2}\setminus G_{k-1} .
\]
The family $(U_i)$ of all these balls is locally finite in $G$.
Choose $\chi_i\in C_c^\infty(U_i)$ with $0\le\chi_i\le1$ and $\chi_i=1$ on $U_i'$.
After an affine change of the potential $\varphi_{a_i}$, we obtain a function $\varphi_i$ with $1\le\varphi_i\le2$ on $U_i$ and $dd^c\varphi_i=c_i\omega_{a_i}$ on $U_i\setminus A$ for a constant $c_i>0$.

\emph{The local estimate.}
On $U_i\setminus A$, put $u=\varphi_i^2$.
Then
\begin{equation}\label{eq:duality-gluing}
\begin{aligned}
dd^c(\chi_i^2u)&=u\,dd^c\chi_i^2+2\chi_i(d\chi_i\wedge d^cu+du\wedge d^c\chi_i)+\chi_i^2\,dd^cu\\
&\ge\varphi_i^2\,dd^c\chi_i^2-64\,d\chi_i\wedge d^c\chi_i+\chi_i^2\,dd^c\varphi_i .
\end{aligned}
\end{equation}
The inequality follows from the three relations
\begin{align*}
2\chi_i(d\chi_i\wedge d^cu+du\wedge d^c\chi_i)&\ge-64\,d\chi_i\wedge d^c\chi_i-\tfrac1{16}\chi_i^2\,du\wedge d^cu ,\\
du\wedge d^cu=4\varphi_i^2\,d\varphi_i\wedge d^c\varphi_i&\le16\,d\varphi_i\wedge d^c\varphi_i ,\\
dd^cu=2\varphi_i\,dd^c\varphi_i+2\,d\varphi_i\wedge d^c\varphi_i&\ge2\,dd^c\varphi_i+2\,d\varphi_i\wedge d^c\varphi_i .
\end{align*}
There is a constant $C_i\ge0$ such that the sum of the first two terms in the last line of \eqref{eq:duality-gluing} is at least $-C_i\beta$.

\emph{The global function.}
Let $\psi$ be a smooth strictly plurisubharmonic exhaustion function of the pseudoconvex domain $G$, and let $t_0=\min_G\psi$.
We choose a smooth function $r$ on a neighborhood of $[t_0,\infty)$ with $r'>0$, $r''\ge1$ and
\begin{equation}\label{eq:duality-exhaustion}
r'(\psi)\,dd^c\psi\ge\beta+\sum_iC_i\mathbf 1_{U_i}\beta\qquad\text{on }G .
\end{equation}
Such a function exists, because only finitely many $U_i$ meet the compact set $\{\psi\le t\}$, so that \eqref{eq:duality-exhaustion} only requires $r'$ to exceed a finite nondecreasing function.

Put $W=r(\psi)+\sum_i\chi_i^2\varphi_i^2$ on $G\setminus A$, where the terms of the sum are extended by zero.
Adding a constant, we arrange $W\ge1$ since $r(\psi)\ge r(t_0)$.
By \eqref{eq:duality-gluing} and \eqref{eq:duality-exhaustion}, the form $\omega=dd^cW$ satisfies
\begin{equation}\label{eq:duality-omega}
\omega\ge\beta+d\psi\wedge d^c\psi+\sum_i\chi_i^2\,dd^c\varphi_i\qquad\text{on }G\setminus A ,
\end{equation}
so it is a K\"ahler form on $G\setminus A$.
The function $W$ is locally bounded near every point of $G$, because $1\le\varphi_i\le2$ on $U_i$ and the sum is locally finite.

\emph{Completeness.}
Let $(x_j)$ be a Cauchy sequence for $\omega$ in a component of $G\setminus A$.
By \eqref{eq:preliminaries-levi} and \eqref{eq:duality-omega}, we have $d\psi(Y)^2\le2\omega(Y,\mathcal J Y)$ for every real tangent vector $Y$, so $\psi(x_j)$ is bounded.
Hence the sequence stays in a compact subset of $G$.
Since $\omega\ge\beta$, it is a Cauchy sequence for the Euclidean distance, and it converges to a point $x\in G$.

Suppose that $x\in A$.
Choose $i$ and $\delta>0$ such that $\chi_i=1$ on the ball $P$ of radius $3\delta$ about $x$.
For large $j$ and $k$, the points $x_j$ and $x_k$ lie within $\delta$ of $x$ and are joined by a curve in $G\setminus A$ of $\omega$-length less than $\delta$, which stays in $P$ because $\omega\ge\beta$.
Since $\omega\ge c_i\omega_{a_i}$ on $P\setminus A$, the sequence converges in $B_{a_i}'\setminus A$, a contradiction.
Hence $x\in G\setminus A$, and $\omega$ is complete.
\end{proof}

\begin{corollary}\label{cor:q7-21}
Let $D\subset\C^n$, $n\ge2$, be a bounded domain.
The following two conditions are equivalent.
\begin{enumerate}
\item\label{it:char-kahler} The domain $D$ admits a complete K\"ahler metric.
\item\label{it:char-end} There are a pseudoconvex domain $G$ and a relatively closed set $A\subset G$, $A\ne G$, such that $D=G\setminus A$ and $A$ is locally a cK-complement in $G$.
\end{enumerate}
In \ref{it:char-end}, one can take for $G$ the domain of \cite[Corollary~1.3]{A}.
\end{corollary}

\begin{proof}
\emph{\ref{it:char-kahler} implies \ref{it:char-end}.}
Let $G$ be the domain of \cite[Theorem~1.2]{A}, which is the domain of \cite[Corollary~1.3]{A}.
The set $A=G\setminus D$ is relatively closed in $G$, and it is locally a cK-complement in $G$ by \cref{rem:q7-5}.

\emph{\ref{it:char-end} implies \ref{it:char-kahler}.}
This is \cref{lem:gluing}.
\end{proof}

The domain $G$ in \ref{it:char-end} is not determined by $D$ in general.
For example, a complex hypersurface $H$ of a bounded pseudoconvex domain $G$ is locally a cK-complement by \cref{rem:q7-10}, and $G\setminus H$ is itself pseudoconvex.

\begin{lemma}\label{lem:ball-complement}
Let $A\subset\C^n$, $n\ge2$, be compact and let $B\supset A$ be an open ball such that $B\setminus A$ is connected.
Then $B\setminus A$ admits a complete K\"ahler metric if and only if $A$ is a cK-complement in $\C^n$.
The connectedness is automatic if $A$ is pluripolar.
\end{lemma}

\begin{proof}
The last assertion follows from \cref{fact:pluripolar}~\ref{it:pluripolar-connected}. Write $U=B\setminus A$.
If $A$ is locally a cK-complement, then $U$ admits a complete K\"ahler metric by \cref{cor:q7-21}, applied with $G=B$.

Conversely, suppose that $U$ has a complete K\"ahler metric.
Since $A$ is compact in $B$ and $U$ is connected, every holomorphic
function on $U$ extends to $B$ by Hartogs' theorem \cite[Chapter~I, Theorem~3.28]{Dem}.
The ball $B$ is pseudoconvex, so by the uniqueness in \cite[Corollary~1.3]{A} it is the pseudoconvex domain that this corollary attaches to $U$.
By \cref{cor:q7-21}~\ref{it:char-end}, where one can take this domain for $G$, the set $A=B\setminus U$ is locally a cK-complement in $B$.
Since $A$ is compact in $B$, it is locally a cK-complement in $\C^n$.
\end{proof}

\subsection{Rules for the capacity}\label{subsec:rules}

The rules for $C_\infty$ give stability of cK-complements under
relatively closed countable unions, intersections of nonempty families,
products and, with one exception, holomorphic preimages (\cref{cor:q7-24}).

\begin{lemma}\label{lem:q7-23}
Let $\overline B\subset\C^n$ be a closed ball, and let $A$ and $L$ be disjoint compact subsets of $\overline B$.
Fix a smooth nondecreasing function $g\colon\R\to[0,1]$ with $g=0$ on $(-\infty,\tfrac14]$, $g=1$ on $[\tfrac34,\infty)$ and $0\le g'\le3$.
\begin{enumerate}
\item\label{it:rule-m} The function $m$ is positively homogeneous, subadditive and monotone on positive forms. If $v\in\mathcal V(A,L)$, then $g\circ v\in\mathcal V(A,L)$, $0\le g\circ v\le1$, and
\[
m\bigl(d(g\circ v)\wedge d^c(g\circ v)\bigr)\le9\,m(dv\wedge d^cv) .
\]
\item\label{it:rule-monotone} If $A'\subset A$ and $L'\subset L$ are compact, then $C_\infty(A',L')\le C_\infty(A,L)$.
\item\label{it:rule-union} If $A=\bigcup_{j\ge1}A_j$ with compact sets $A_j$, then
\[
C_\infty(A,L)\le9\sum_{j\ge1}2^j\,C_\infty(A_j,L) .
\]
In particular, if $C_\infty(A_j,L)=0$ for all $j$, then $C_\infty(A,L)=0$.
\item\label{it:rule-map} Let $\overline{B'}\subset\C^m$ be a closed ball, $F$ a holomorphic map from a neighborhood of $\overline{B'}$ to $\C^n$ with $F(\overline{B'})\subset\overline B$, and $L'\subset\overline{B'}$ a compact set with $F(L')\cap A=\varnothing$. Then
\[
C_\infty^{\overline{B'}}(F^{-1}(A)\cap\overline{B'},L')\le C_\infty^{\overline B}(A,F(L')) .
\]
In particular, $C_\infty^{\overline{B_0}}(A\cap\overline{B_0},L\cap\overline{B_0})\le C_\infty^{\overline B}(A,L)$ for every closed ball $\overline{B_0}\subset\overline B$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:rule-m} Scaling and adding potentials in \cref{def:q7-16}~\ref{it:def-potential}
give positive homogeneity and subadditivity.
Decreasing $\theta$ preserves admissibility.
The rest follows from $d(g\circ v)=g'(v)\,dv$ and $0\le g'\le3$.

\ref{it:rule-monotone} This holds because $\mathcal V(A,L)\subset\mathcal V(A',L')$.

\ref{it:rule-union} Let $\varepsilon>0$, and choose $v_j\in\mathcal V(A_j,L)$ with $m(dv_j\wedge d^cv_j)\le C_\infty(A_j,L)+\varepsilon8^{-j}$, which is possible because $C_\infty(A_j,L)$ is finite.
Put $g_j=g\circ v_j$.
By compactness, the interiors of $\{g_j=1\}$ cover $A$ for some finite index set $I$.
Put
\[
w=1-\prod_{j\in I}(1-g_j) .
\]
Then $w$ is of class $C^1$, $w=1$ near $A$ and $w=0$ near $L$.
Moreover, $dw=\sum_{j\in I}c_j\,dg_j$ with functions $c_j$ that satisfy $0\le c_j\le1$.
By the Cauchy--Schwarz inequality in \eqref{eq:weighted-separators} and $\sum_{j\ge1}2^{-j}\le1$, we have
\[
dw\wedge d^cw\le\sum_{j\in I}2^j\,dg_j\wedge d^cg_j .
\]
By \ref{it:rule-m}, $m(dw\wedge d^cw)\le9\sum_{j\ge1}2^j(C_\infty(A_j,L)+\varepsilon8^{-j})$.
The claim follows as $\varepsilon\to0$.

\ref{it:rule-map} Let $v\in\mathcal V(A,F(L'))$, and let $\Psi\in\mathcal P(\overline B)$ satisfy $-s\le\Psi\le0$ and $dd^c\Psi\ge dv\wedge d^cv$ on $\overline B$.
The function $v\circ F$ belongs to $\mathcal V(F^{-1}(A)\cap\overline{B'},L')$, and $\Psi\circ F\in\mathcal P(\overline{B'})$ satisfies the same bounds as $\Psi$.
The pullback of a positive form by a holomorphic map is positive, so
\[
dd^c(\Psi\circ F)=F^*dd^c\Psi\ge F^*(dv\wedge d^cv)=d(v\circ F)\wedge d^c(v\circ F) .
\]
This proves the inequality.
For the last statement, let $F$ be the identity map near $\overline{B_0}$ and $L'=L\cap\overline{B_0}$, and use \ref{it:rule-monotone}.
\end{proof}

By \cref{thm:q7-20}, every point of a set that is locally a cK-complement has some ball in which the capacities vanish.
The next lemma shows that they vanish in every ball.

\begin{lemma}\label{lem:q7-25}
Let $\Omega\subset\C^n$ be open, and let $A\subset\Omega$ be a relatively closed set that contains no component of $\Omega$ and is locally a cK-complement in $\Omega$.
Then for every closed ball $\overline B\subset\Omega$ there is an open ball $B'$ with $\overline B\subset B'\subset\Omega$ in which $A\cap B'$ has an exhaustion pair.
Moreover, $C_\infty^{\overline B}(A\cap\overline B,L)=0$ for every compact set $L\subset\overline B\setminus A$.
\end{lemma}

\begin{proof}
If $A$ does not meet a neighborhood of $\overline B$, then $(0,1)$ is an exhaustion pair in a ball $B'\supset\overline B$, and the function $v=0$ shows that the capacities vanish.
Otherwise, let $B_2$ be an open ball concentric with $\overline B$ such that $\overline B\subset B_2$ and $\overline{B_2}\subset\Omega$.
The set $A\cap B_2$ is relatively closed in the pseudoconvex domain $B_2$ and locally a cK-complement in $B_2$.
It is not equal to $B_2$, because $A$ has empty interior by \cref{lem:q7-7}.
Let $W$ be the function of \cref{lem:gluing} for $G=B_2$ and the set $A\cap B_2$, and let $\omega=dd^cW$, a complete K\"ahler form on $B_2\setminus A$.

By \cref{lem:q7-7}, applied in the balls of the exhaustion pairs, $A\cap B_2$ is pluripolar and has measure zero.
Hence $W$ extends to a locally bounded plurisubharmonic function on $B_2$ by \cref{fact:pluripolar}~\ref{it:pluripolar-removable}, and we denote the extension by $\widehat W$.
By the argument for the closed extension in the proof of \cref{thm:q7-8}, with $\widehat W$ in place of $u$, the trace measure of $dd^c\widehat W$ vanishes on $A$.
So the coefficients of $\omega$ are locally integrable in $B_2$, and the extension of $\omega$ by zero is the closed current $dd^c\widehat W$.
Therefore \ref{it:E} holds for $A\cap B_2$ in $B_2$.
By \cref{thm:q7-2}, $A\cap B'$ has an exhaustion pair in every concentric ball $B'$ with $\overline{B'}\subset B_2$, and we choose $B'\supset\overline B$.
Now, \cref{lem:regular-pairs}~\ref{it:pair-separate} gives $C_\infty^{\overline B}(A\cap\overline B,L)=0$.
\end{proof}

\begin{corollary}\label{cor:q7-24}
Let $\Omega\subset\C^n$ be open.
\begin{enumerate}
\item\label{it:op-union} Let $A_j\subset\Omega$, $j\ge1$, be relatively closed sets that are locally cK-complements in $\Omega$. If $\bigcup_jA_j$ is relatively closed in $\Omega$, then it is locally a cK-complement in $\Omega$.
\item\label{it:op-intersection} The intersection of any nonempty family of relatively closed cK-complements in $\Omega$ is locally a cK-complement.
\item\label{it:op-preimage} Let $A\subset\Omega$ be relatively closed and locally a cK-complement in $\Omega$, and let $F\colon\Omega'\to\Omega$ be a holomorphic map on an open set $\Omega'\subset\C^m$. If $F^{-1}(A)$ contains no component of $\Omega'$, then $F^{-1}(A)$ is locally a cK-complement in $\Omega'$.
\item\label{it:op-product} For $i=1,2$, let $\Omega_i\subset\C^{n_i}$ be open and $A_i\subset\Omega_i$ a nonempty relatively closed set that contains no component of $\Omega_i$. Then $A_1\times A_2$ is locally a cK-complement in $\Omega_1\times\Omega_2$ if and only if $A_1$ and $A_2$ are locally cK-complements in $\Omega_1$ and $\Omega_2$.
\end{enumerate}
\end{corollary}

\begin{proof}
\ref{it:op-union} Each $A_j$ has measure zero by \cref{lem:q7-7}, so the union $A$ contains no component of $\Omega$.
Let $a\in A$, let $\overline B\subset\Omega$ be a closed ball about $a$, and let $L\subset\overline B\setminus A$ be compact.
By \cref{lem:q7-25}, $C_\infty^{\overline B}(A_j\cap\overline B,L)=0$ for every $j$.
Hence $C_\infty^{\overline B}(A\cap\overline B,L)=0$ by \cref{lem:q7-23}~\ref{it:rule-union}, and \cref{thm:q7-20} applies.

\ref{it:op-intersection} Write $A=\bigcap_i A_i$. These sets contain no component of $\Omega$, since each $A_i$ has measure zero by \cref{thm:q7-8,lem:q7-7}.
Fix a closed ball $F\subset\Omega$ and a compact set $L\subset F\setminus A$.
The open sets $\Omega\setminus A_i$ cover $L$, so $L$ is covered by finitely many compact subsets $L_j$ of $L$, each disjoint from some $A_{i_j}$.
If $L$ is empty, the constant one suffices.
Otherwise, take separators $0\le v_j\le1$ for $A_{i_j}\cap F,L_j$ of arbitrarily small size by \cref{lem:q7-25,lem:q7-23}.
Their product $v$ separates $A\cap F,L$, and for $N$ factors
\[
                dv\wedge d^cv\le N\sum_{j=1}^N dv_j\wedge d^cv_j .
\]
Thus $C_\infty^F(A\cap F,L)=0$ and \cref{thm:q7-20} applies.

\ref{it:op-preimage} Let $q\in F^{-1}(A)$, and let $\overline B$ be a closed ball neighborhood of $F(q)$ as in condition \ref{it:cap-infty} of \cref{thm:q7-20} for $A$.
Choose a closed ball $\overline{B'}\subset\Omega'$ about $q$ that $F$ maps into the interior of $\overline B$.
By \cref{lem:q7-23}~\ref{it:rule-map}, condition \ref{it:cap-infty} of \cref{thm:q7-20} holds for $F^{-1}(A)$ at $q$ with the ball $\overline{B'}$.

\ref{it:op-product} Suppose both factors are locally cK-complements.
Pull them back by the two projections using \ref{it:op-preimage} and intersect by \ref{it:op-intersection}.
Conversely, let $A_1\times A_2$ be locally a cK-complement and $a_2\in A_2$.
The map $\iota(z)=(z,a_2)$ satisfies $\iota^{-1}(A_1\times A_2)=A_1$, so $A_1$ is locally a cK-complement by \ref{it:op-preimage}.
The map $z\mapsto(a_1,z)$ with $a_1\in A_1$ gives the statement for $A_2$.
\end{proof}

\subsection{Holomorphic maps}\label{subsec:ends-maps}

The preimage assertion extends to connected complex manifolds.
Here, a set in a manifold is locally a cK-complement if it has this property in local coordinates.
This is independent of coordinates by \cref{cor:q7-24}~\ref{it:op-preimage}.

\begin{theorem}\label{thm:q7-3}
Let $A$ be a relatively closed cK-complement in an open set $\Omega\subset\C^n$.
Let $Z$ be a connected complex manifold of positive dimension and let $F\colon Z\to\Omega$ be holomorphic.
Then either $F(Z)\subset A$ or $F^{-1}(A)$ is locally a cK-complement in $Z$ and hence locally pluripolar.
\end{theorem}

\begin{proof}
Suppose $F^{-1}(A)\ne Z$. If its interior $V$ were not empty, it would have a boundary point $x$, since $Z$ is connected.
A connected coordinate neighborhood of $x$ meets $V$ and is not contained in $F^{-1}(A)$.
On it, \cref{cor:q7-24}~\ref{it:op-preimage} gives a cK-complement, which has measure zero by \cref{thm:q7-8,lem:q7-7}, a contradiction.
Thus $V$ is empty, and the same preimage assertion applies in every connected coordinate neighborhood.
The resulting sets are pluripolar by \cref{thm:q7-8,lem:q7-7}.
\end{proof}

\begin{remark}\label{rem:q7-10}
Closed complete pluripolar sets are locally cK-complements. Indeed, by a theorem of Col\c{t}oiu (\cite[Corollary~1]{Co90}, quoted as \cite[Theorem~2.2]{XW23}), each closed complete pluripolar set is equal on each relatively compact ball to $\{u=-\infty\}$ for a plurisubharmonic function $u$ that is smooth off the set. By upper semicontinuity, $u(x_j)\to-\infty$ when $x_j$ tends to a point of the set. On a ball where $u\le-e^2$, the functions $\Psi=1/\log(-u)$ and $\rho=\log\log(-u)$ form an exhaustion pair by \eqref{eq:preliminaries-loglog}. So by \cref{cor:q7-24}~\ref{it:op-intersection}, the intersection of a set that is locally a cK-complement with a closed complete pluripolar set, for example with a nowhere dense complex analytic set, is locally a cK-complement.
\end{remark}
\section{Disc envelopes and closed sets}\label{sec:discs}

We construct, as an envelope over analytic discs, a plurisubharmonic
function $u$ with $dd^cu\ge\theta$ and a prescribed upper bound.

\subsection{The energy of analytic discs}\label{subsec:energy}

Disc energies determine the least oscillation of a bounded
plurisubharmonic function whose Levi form dominates a given positive form.
A \emph{form} on an open set $D\subset\C^n$ is a continuous real $(1,1)$-form $\theta=i\sum\theta_{j\bar k}\,dz_j\wedge d\bar z_k$ on $D$.
We write $\theta_x(\xi,\bar\xi)=\sum\theta_{j\bar k}(x)\xi_j\bar\xi_k$ for $x\in D$ and $\xi\in\C^n$, so that $\theta$ is positive if $\theta_x(\xi,\bar\xi)\ge0$ for all $x$ and $\xi$.

\begin{definition}[discs and their energy]\label{def:q7-40}\label{def:q11-1}
Let $D\subset\C^n$ be an open set and $\theta$ a positive form on $D$.
\begin{enumerate}
\item An \emph{analytic disc} in $D$ is a map $h$ that is holomorphic on a neighborhood of $\overline\Delta$ with $h(\overline\Delta)\subset D$. We write $\mathcal A_D$ for the set of analytic discs in $D$.
\item For $h\in\mathcal A_D$, the \emph{energy} of $h$ with respect to $\theta$ is
\begin{equation}\label{eq:discs-energy}
H_\theta(h)=\frac1\pi\int_\Delta\log\frac1{\lvert\zeta\rvert}\,h^*\theta=\frac2\pi\int_\Delta\log\frac1{\lvert\zeta\rvert}\,\theta_{h(\zeta)}\bigl(h'(\zeta),\overline{h'(\zeta)}\bigr)\,dA(\zeta) .
\end{equation}
\item For $x\in D$, we put $S^D_\theta(x)=\sup\{H_\theta(h):h\in\mathcal A_D,\ h(0)=x\}\in[0,\infty]$.
\item For real $v\in C^1(D)$, we write $H_v=H_{dv\wedge d^cv}$, and the \emph{disc energy} of $v$ on $D$ is
\[
E_D(v)=\sup_{h\in\mathcal A_D}H_v(h)=\sup_DS^D_{dv\wedge d^cv}\in[0,\infty] .
\]
\end{enumerate}
\end{definition}

Since $dv\wedge d^cv=i\partial v\wedge\bar\partial v$, we have
\begin{equation}\label{eq:discs-green-energy}
H_v(h)=\frac1{2\pi}\int_\Delta\log\frac1{\lvert\zeta\rvert}\,\lvert\nabla(v\circ h)\rvert^2\,dA .
\end{equation}
For a linear disc $h(\zeta)=x+r\zeta\xi$ and a constant form $\theta$, we have
\begin{equation}\label{eq:discs-linear}
H_\theta(h)=r^2\theta(\xi,\bar\xi),
\end{equation}
because $\int_\Delta\log\frac1{\lvert\zeta\rvert}\,dA=\frac\pi2$.

\begin{lemma}[Riesz inequality]\label{lem:q7-41}
Let $\theta$ be a positive form on an open set $D\subset\C^n$, and let $\Psi$ be a bounded plurisubharmonic function on $D$ with $dd^c\Psi\ge\theta$ as currents.
Then for every $h\in\mathcal A_D$,
\[
\Psi(h(0))\le\int_{\partial\Delta}\Psi\circ h\,d\sigma-H_\theta(h) .
\]
In particular, $\sup\Psi-\inf\Psi\ge\sup_DS^D_\theta$.
\end{lemma}

\begin{proof}
For smooth $\Psi$, the Riesz representation of the subharmonic function $\Psi\circ h$ on the disc \cite[Theorem~4.5.1]{Ra} is
\[
\Psi(h(0))=\int_{\partial\Delta}\Psi\circ h\,d\sigma-\frac1\pi\int_\Delta\log\frac1{\lvert\zeta\rvert}\,dd^c(\Psi\circ h),
\]
and $dd^c(\Psi\circ h)=h^*dd^c\Psi\ge h^*\theta$.
In general, put $\Psi_\varepsilon=\Psi*\eta_\varepsilon$.
By the uniform continuity of $\theta$, we have $dd^c\Psi_\varepsilon\ge\theta*\eta_\varepsilon\ge\theta-\kappa(\varepsilon)\beta$ near $h(\overline\Delta)$ with $\kappa(\varepsilon)\to0$.
Apply the smooth case to $\Psi_\varepsilon+\kappa(\varepsilon)\lvert z\rvert^2$ and let $\varepsilon\to0$, with monotone convergence on the circle.
\end{proof}

\begin{lemma}[semicontinuity]\label{lem:q7-42}
Let $\theta$ be a positive form on an open set $D\subset\C^n$.
Then $S^D_\theta$ is lower semicontinuous on $D$.
If $D$ is contained in a ball of radius $R$ and $\theta\le c\beta$ on $D$ for a constant $c$, then $0\le S^D_\theta\le cR^2$.
\end{lemma}

\begin{proof}
Let $h\in\mathcal A_D$.
For small $y\in\C^n$, we have $h+y\in\mathcal A_D$, and $H_\theta(h+y)\to H_\theta(h)$ as $y\to0$, because $\theta$ is uniformly continuous on a compact neighborhood of $h(\overline\Delta)$.
So $S^D_\theta(x')\ge H_\theta(h+x'-x)\to H_\theta(h)$ as $x'\to x=h(0)$, which proves the semicontinuity.
If $z_0$ is the center of the ball, the bound is \cref{lem:q7-41} for $\Psi=c(\lvert z-z_0\rvert^2-R^2)$, which has its values in $[-cR^2,0]$.
\end{proof}

The next lemma attaches to the boundary of a disc $g$ a family of discs centered at the boundary points of $g$.
It follows the construction of Poletsky \cite{Po93} for the Poisson functional, and it does not need that $\theta$ is closed.

\begin{lemma}[attaching discs]\label{lem:q7-43}
Let $\theta$ be a positive form on an open set $D\subset\C^n$,
let $b\colon D\to\R$ be continuous and put
\[
 J_b(h)=\int_{\partial\Delta} b\circ h\,d\sigma-H_\theta(h)
       \quad (h\in\mathcal A_D).
\]
Let $g\in\mathcal A_D$.
Let $F\colon\partial\Delta\times\overline\Delta\to D$ be continuous with $F(e^{it},0)=g(e^{it})$.
Suppose that for some $a>0$ every $F(e^{it},\cdot)$ extends holomorphically to $\{\lvert w\rvert<1+a\}$, with extensions that are uniformly bounded and continuous in $(t,w)$.
Then for every $\varepsilon>0$ there is $f\in\mathcal A_D$ with
$f(0)=g(0)$ and
\[
 J_b(f)\le\int_{\partial\Delta}J_b(F(\xi,\cdot))\,d\sigma(\xi)
                  -H_\theta(g)+\varepsilon .
\]
\end{lemma}

\begin{proof}
We approximate $F$ by a map $G(\zeta,w)$ that is meromorphic in $\zeta$ and take $f(\zeta)=G(\zeta,\zeta^N)$ with a large $N$.
In the limit $N\to\infty$, the energy of $f$ splits into the energy of $g$ and the mean of the energies of the attached discs.

\emph{Approximation.}
Write $F(e^{it},w)-g(e^{it})=\sum_{k\ge1}\gamma_k(t)w^k$.
The coefficients $\gamma_k$ are continuous in $t$ with $\lvert\gamma_k(t)\rvert\le C(1+a)^{-k}$.
So $F$ and $\partial_wF$ are continuous on $\partial\Delta\times\overline\Delta$, and $H_\theta(F(e^{it},\cdot))$ is continuous in $t$.
We truncate the sum at $k\le K$ and replace each $\gamma_k$ by a trigonometric polynomial $c_k(e^{it})$, where $c_k$ is a Laurent polynomial in $\zeta$.
This gives
\[
G(\zeta,w)=g(\zeta)+\sum_{k=1}^Kc_k(\zeta)w^k
\]
such that $G$ and $\partial_wG$ are as close as we like to $F$ and $\partial_wF$ uniformly on $\partial\Delta\times\overline\Delta$.
Then $G(e^{it},\cdot)\in\mathcal A_D$ for all $t$.
Let $m_0\ge0$ be the largest order of a pole of the $c_k$ at $0$, and let $C_1$ be a bound for $\lvert\zeta^{m_0}c_k(\zeta)\rvert$ and $\lvert\zeta^{m_0+1}c_k'(\zeta)\rvert$ on $\overline\Delta$ for all $k\le K$.

\emph{The discs.}
For $N>m_0+1$, put
\[
f_N(\zeta)=g(\zeta)+\sum_{k=1}^Kc_k(\zeta)\zeta^{Nk}=G(\zeta,\zeta^N)\quad(\zeta\ne0).
\]
Each $c_k(\zeta)\zeta^{Nk}$ extends holomorphically across zero
with a zero of order at least $N-m_0$. Thus $f_N$ extends to a
neighborhood of $\overline\Delta$ and $f_N(0)=g(0)$.
Since $G$ is continuous near $\partial\Delta\times\overline\Delta$ and $G(\partial\Delta\times\overline\Delta)$ is a compact subset of $D$, there are $r<1$ and a compact set $Q\subset D$ with $G(\zeta,w)\in Q$ for $r\le\lvert\zeta\rvert\le1$ and $\lvert w\rvert\le1$.
Enlarge $Q$ to a compact neighborhood of $g(\overline\Delta)$ in $D$.
For $\lvert\zeta\rvert\le r$, we have $\lvert f_N(\zeta)-g(\zeta)\rvert\le KC_1r^{N-m_0}$, which tends to $0$.
So $f_N\in\mathcal A_D$ and $f_N(\overline\Delta)\subset Q$ for all large $N$.
Let $c_\theta$ be a constant with $\theta\le c_\theta\beta$ on $Q$.

\emph{The energy.}
For $\zeta\ne0$, we have $f_N'=G_\zeta+N\zeta^{N-1}G_w$,
with both partial derivatives taken at $(\zeta,\zeta^N)$.
With $\Theta(X,Y)=\theta_{f_N(\zeta)}(X,\overline Y)$, we get
\[
\frac\pi2H_\theta(f_N)=\int_\Delta\log\frac1{\lvert\zeta\rvert}\Bigl[\Theta(G_\zeta,G_\zeta)+N^2\lvert\zeta\rvert^{2N-2}\Theta(G_w,G_w)+2\operatorname{Re}\bigl(N\zeta^{N-1}\Theta(G_w,G_\zeta)\bigr)\Bigr]dA .
\]
We write the right side as $I_1+I_2+I_3$, in the order of the three terms.
On $0<|\zeta|\le1$, we have $\lvert G_\zeta(\zeta,\zeta^N)\rvert\le C_2$ and $\lvert G_w(\zeta,\zeta^N)\rvert\le C_2\lvert\zeta\rvert^{-m_0}$ for $N>m_0+1$, with a constant $C_2$ independent of $N$.

The integrand of $I_1$ is bounded by $c_\theta C_2^2\log\frac1{\lvert\zeta\rvert}$.
It converges pointwise on $\Delta\setminus\{0\}$ to $\log\frac1{\lvert\zeta\rvert}\,\theta_{g(\zeta)}(g',\overline{g'})$, because $\zeta^N$, $c_k'(\zeta)\zeta^{Nk}$ and $c_k(\zeta)\zeta^{Nk}$ tend to $0$.
So $I_1\to\frac\pi2H_\theta(g)$.

For $I_3$, we have
\[
\lvert I_3\rvert\le2c_\theta C_2^2\int_0^{2\pi}\!\!\int_0^1N\varrho^{N-1-m_0}\log\frac1\varrho\ \varrho\,d\varrho\,dt\to0 .
\]

The part of $I_2$ over $\{\lvert\zeta\rvert<r\}$ is at most $2\pi c_\theta C_2^2\int_0^rN^2\varrho^{2N-1-2m_0}\log\frac1\varrho\,d\varrho$, which tends to $0$.
In the part over $\{r\le\lvert\zeta\rvert\le1\}$, we substitute $s=\varrho^N$, so that $\varrho^{2N-1}d\varrho=s\,ds/N$ and $\log\frac1\varrho=\frac1N\log\frac1s$.
On $\{r\le\lvert\zeta\rvert\le1\}\times\overline\Delta$, the function
$\Xi(\zeta,w)=\theta_{G(\zeta,w)}\bigl(G_w(\zeta,w),\overline{G_w(\zeta,w)}\bigr)$
is continuous. The outer part of $I_2$ equals
\[
\int_0^{2\pi}\!\!\int_{r^N}^1\log\frac1s\ \Xi\bigl(s^{1/N}e^{it},se^{iNt}\bigr)\,s\,ds\,dt .
\]
For a continuous function $\phi$ on the torus, $\int_0^{2\pi}\phi(t,Nt)\,dt\to\frac1{2\pi}\int_0^{2\pi}\!\int_0^{2\pi}\phi(t,\tau)\,d\tau\,dt$, by approximation with trigonometric polynomials.
For fixed $s\in(0,1]$, we have $s^{1/N}\to1$, so
\[
\int_0^{2\pi}\Xi\bigl(s^{1/N}e^{it},se^{iNt}\bigr)\,dt\to\frac1{2\pi}\int_0^{2\pi}\!\!\int_0^{2\pi}\Xi(e^{it},se^{i\tau})\,d\tau\,dt .
\]
By dominated convergence in $s$,
\[
I_2\to\int_0^{2\pi}\frac{dt}{2\pi}\int_\Delta\log\frac1{\lvert w\rvert}\,\Xi(e^{it},w)\,dA(w)=\frac\pi2\int_{\partial\Delta}H_\theta\bigl(G(e^{it},\cdot)\bigr)\,d\sigma(t) .
\]
Hence
\begin{equation}\label{eq:discs-limit}
H_\theta(f_N)\to H_\theta(g)+\int_{\partial\Delta}H_\theta\bigl(G(e^{it},\cdot)\bigr)\,d\sigma(t),
\end{equation}
while torus averaging for $b\circ G$ gives
\[
 \int_{\partial\Delta}b\circ f_N\,d\sigma
 \longrightarrow\int_{\partial\Delta}\int_{\partial\Delta}
             b(G(\xi,w))\,d\sigma(w)\,d\sigma(\xi).
\]
Both limits depend continuously on $G$ and $\partial_w G$ in the
uniform norm on $\partial\Delta\times\overline\Delta$.
Thus first choosing a sufficiently close approximation and then
taking $N$ large gives the assertion.
\end{proof}

\subsection{The disc formula}\label{subsec:disc-formula}

We prove the disc formula directly, allowing $\theta$ to be nonclosed.
For the general theory of holomorphic currents, see Poletsky
\cite[Theorems~5.1 and~6.2]{Po93}.
For $\theta=dd^cv$ with $v$ plurisubharmonic, L\'arusson and Sigurdsson
\cite[Theorem~2.2]{LS} treat the case $b=0$ of the envelope below, and
Magn\'usson \cite[Corollary~1.2]{Ma12} the case of general $b$.

\begin{lemma}\label{lem:weighted-envelope}
With $\theta,b,J_b$ as in \cref{lem:q7-43}, put
\[
         u(x)=\inf\{J_b(h):h\in\mathcal A_D,\ h(0)=x\}.
\]
If $u$ is bounded below, then $u$ is plurisubharmonic on $D$ and $u\le b$.
Moreover, $dd^cu\ge\theta$ as currents.
\end{lemma}

\begin{proof}
Constant discs give $u\le b$. Translating a fixed disc slightly
changes $J_b$ continuously, so $u$ is upper semicontinuous.
We claim that for every $g\in\mathcal A_D$,
\begin{equation}\label{eq:discs-submean}
 u(g(0))\le\int_{\partial\Delta}u\circ g\,d\sigma-H_\theta(g).
\end{equation}
Given $\varepsilon>0$, choose a continuous $a\ge u\circ g$ on
$\partial\Delta$ with $\int a\,d\sigma\le\int u\circ g\,d\sigma+\varepsilon$.
Around each $\xi_0\in\partial\Delta$, choose a closed arc on which
translates by $g(\xi)-g(\xi_0)$ of a fixed disc centered at $g(\xi_0)$
have $J_b<a(\xi)+\varepsilon$. This is possible by continuity
starting with a disc sufficiently close to the infimum.
Partition the circle into finitely many arcs subordinate to these
neighborhoods, repeating a family if needed.

Near the endpoints of each arc, shrink the disc parameter by a
continuous factor in $[0,1]$ equal to zero at the endpoints and one
off the transition intervals. This gives a continuous family
$F(\xi,\cdot)$ centered at $g(\xi)$ as in \cref{lem:q7-43}.
All these discs extend to a common larger disc by finiteness.
Their images on $\overline\Delta$ stay in a fixed compact subset of
$D$, independent of the transition widths. Since $H_\theta\ge0$,
the maximum of $b$ on this compact set bounds their $J_b$ from above.
Taking the intervals short enough we get
\[
 \int_{\partial\Delta}J_b(F(\xi,\cdot))\,d\sigma(\xi)
 \le\int_{\partial\Delta}u\circ g\,d\sigma+3\varepsilon .
\]
Apply \cref{lem:q7-43} and let $\varepsilon\to0$.
This proves \eqref{eq:discs-submean} and hence plurisubharmonicity
by restriction to complex lines.

\emph{The Levi form.}
Let $x_0\in D$ and $\varepsilon>0$, and let $q$ be the quadratic polynomial
\[
q(z)=\sum_{j,k}\bigl(\theta_{j\bar k}(x_0)-\varepsilon\delta_{jk}\bigr)(z-x_0)_j\overline{(z-x_0)_k},
\]
so that $dd^cq$ is the constant form $\theta_{x_0}-\varepsilon\beta$.
Let $B_0\subset D$ be a ball about $x_0$ so small that $-\varepsilon\beta\le\theta_y-\theta_{x_0}\le\varepsilon\beta$ for $y\in B_0$.
For a linear disc $g(\zeta)=x+r\zeta\xi$ in $B_0$ with $\lvert\xi\rvert=1$, \eqref{eq:discs-linear} gives
\[
\int_{\partial\Delta}q\circ g\,d\sigma-q(x)=r^2\bigl(\theta_{x_0}(\xi,\bar\xi)-\varepsilon\bigr)\le H_\theta(g) .
\]
With \eqref{eq:discs-submean}, we get $(u-q)(x)\le\int(u-q)\circ g\,d\sigma$ for all these discs.
Thus the upper semicontinuous function $u-q$ is plurisubharmonic on $B_0$ by the submean inequality on complex lines.
Hence on $B_0$,
\[
dd^cu=dd^cq+dd^c(u-q)\ge\theta_{x_0}-\varepsilon\beta\ge\theta-2\varepsilon\beta .
\]
For fixed $\varepsilon$, these balls cover $D$, so $dd^cu\ge\theta-2\varepsilon\beta$ on $D$.
Now, let $\varepsilon\to0$.
\end{proof}

\begin{theorem}[disc formula]\label{thm:q11-2}
Let $\theta$ be a positive form on an open set $D\subset\C^n$.
\begin{enumerate}
\item\label{it:disc-upper} If $\Psi$ is plurisubharmonic on $D$ with $a\le\Psi\le b$ and $dd^c\Psi\ge\theta$, then $S^D_\theta\le b-\Psi\le b-a$.
\item\label{it:disc-envelope} If $M=\sup_DS^D_\theta<\infty$, then $\Psi_\theta=-S^D_\theta$ is plurisubharmonic on $D$ with $-M\le\Psi_\theta\le0$ and $dd^c\Psi_\theta\ge\theta$. It is the largest nonpositive bounded plurisubharmonic function on $D$ with Levi form at least $\theta$.
\end{enumerate}
Hence $\sup_DS^D_\theta$ is the least oscillation $\sup\Psi-\inf\Psi$ of a bounded plurisubharmonic function $\Psi$ on $D$ with $dd^c\Psi\ge\theta$, and it is infinite exactly when there is no such function.
In particular, for real $v\in C^1(D)$, $E_D(v)$ is the least oscillation of a bounded plurisubharmonic function $\Psi$ on $D$ with $dd^c\Psi\ge dv\wedge d^cv$.
\end{theorem}

\begin{proof}
\ref{it:disc-upper}
By \cref{lem:q7-41}, $\Psi(h(0))\le\int\Psi\circ h\,d\sigma-H_\theta(h)\le b-H_\theta(h)$ for every $h\in\mathcal A_D$.

\ref{it:disc-envelope}
For $b=0$, the envelope in \cref{lem:weighted-envelope} is
$-S^D_\theta$, bounded below by $-M$.
If $\Psi\le0$ is bounded and plurisubharmonic on $D$ with $dd^c\Psi\ge\theta$, then \ref{it:disc-upper} with $b=0$ gives $\Psi\le-S^D_\theta=\Psi_\theta$.
The statements on the least oscillation follow from \ref{it:disc-upper} and \ref{it:disc-envelope}.
\end{proof}

\begin{corollary}[disc formula on a ball]\label{thm:q7-44}
Let $B\subset\C^n$ be an open ball and $\theta$ a positive form on $\overline B$.
Then $-S^B_\theta$ is the largest nonpositive bounded plurisubharmonic function on $B$ with Levi form at least $\theta$, and
\[
\min\bigl\{\sup\Psi-\inf\Psi:\ \Psi\text{ bounded plurisubharmonic on }B,\ dd^c\Psi\ge\theta\bigr\}=\sup_{h\in\mathcal A_B}H_\theta(h)<\infty .
\]
\end{corollary}

\begin{proof}
Since $\theta$ is bounded on $\overline B$, \cref{lem:q7-42} shows that $\sup_BS^B_\theta<\infty$, and \cref{thm:q11-2} applies.
\end{proof}

\subsection{cK-complements by discs}\label{subsec:ends-discs}

Disc energies alone characterize the vanishing of $C_\infty$ and hence cK-complements.

\begin{corollary}[bounded potentials and cK-complements by discs]\label{cor:q7-45}
Let $B\subset\C^n$ be an open ball, and let $C^1(\overline B)$ be the space of the restrictions to $\overline B$ of real $C^1$ functions on neighborhoods of $\overline B$.
\begin{enumerate}
\item\label{it:ends-potential} Let $v\in C^1(\overline B)$ and $s\ge0$. There is a bounded plurisubharmonic function $\Psi$ on $B$ with $dd^c\Psi\ge dv\wedge d^cv$ and $\sup\Psi-\inf\Psi\le s$ if and only if the Green energy $H_v(h)$ is at most $s$ for every analytic disc $h\in\mathcal A_B$.
\item\label{it:ends-balls} For every positive form $\theta$ on $\overline B$,
\[
             m^{\overline B}(\theta)=\sup_{h\in\mathcal A_B}H_\theta(h).
\]
\item\label{it:ends-discs} Let $\Omega\subset\C^n$ be open, and let $A\subset\Omega$ be a relatively closed set that contains no component of $\Omega$. Then $A$ is locally a cK-complement if and only if every point of $A$ has a closed ball neighborhood $\overline B\subset\Omega$ with the following property. For every compact $L\subset\overline B\setminus A$ and every $\varepsilon>0$, there is $v\in\mathcal V(A\cap\overline B,L)$ with $H_v(h)\le\varepsilon$ for every analytic disc $h\in\mathcal A_B$.
\end{enumerate}
\end{corollary}

\begin{proof}
\ref{it:ends-potential} This is \cref{thm:q7-44} for $\theta=dv\wedge d^cv$.

\ref{it:ends-balls} One inequality follows from \cref{lem:q7-41}.
For the other, let $z_0,R$ be the center and radius of $B$, put $\Psi=-S^B_\theta$ and let $F_t(z)=z_0+t(z-z_0)$ for $0<t<1$.
Take $\varepsilon=(1-t)R/2$.
By \cref{thm:q7-44}, $dd^c\Psi\ge\theta$ on $B$.
Uniform continuity on $\overline B$ gives
\[
 dd^c\big((\Psi*\eta_\varepsilon)\circ F_t\big)
 \ge F_t^*(\theta*\eta_\varepsilon)\ge\theta-\kappa_t\beta
 \quad\text{on }\overline B,\qquad \kappa_t\downarrow0\quad(t\uparrow1).
\]
Here, the factor $t^2$ on the coefficients of the pulled-back form tends to one.
Adding $\kappa_t(|z-z_0|^2-R^2)$ gives a smooth potential near $\overline B$, nonpositive on $\overline B$ and bounded below there by $-\sup_B S^B_\theta-\kappa_t R^2$.
Let $t\uparrow1$.

\ref{it:ends-discs} By \ref{it:ends-balls}, the condition says exactly that the capacities in \cref{thm:q7-20}~\ref{it:cap-infty} vanish.
\end{proof}

\subsection{One function on the complement}\label{subsec:single-proof}

In place of separating functions that depend on the compact set and
the error, we now test with a single function.

For a relatively closed $A\subset G$,
$r$ smooth on $D=G\setminus A$ and $U\subseteq G$ open, put
\begin{equation}\label{eq:through}
 E_{U,A}(r)=\sup_{h\in\mathcal A_U}
   \frac1{2\pi}\int_{\Delta\setminus h^{-1}(A)}
             \log\frac1{|\zeta|}\,|\nabla(r\circ h)|^2\,dA .
\end{equation}
The discs can cross $A$.
An empty integral is zero.

\begin{theorem}\label{thm:one-exhaustion}
Let $G\subset\C^n$ be a pseudoconvex domain, $n\ge1$,
let $A\subsetneq G$ be relatively closed and put $D=G\setminus A$.
Then $A$ is locally a cK-complement in $G$ if and only if there is
a smooth exhaustion $r\colon D\to[0,\infty)$ with
$E_{U,A}(r)<\infty$ for each ball $U\Subset G$.
If $A$ is known to be pluripolar, it suffices to use only discs
in $U\setminus A$.
If $G$ is a ball and $A$ is compact, one can require
$E_{G,A}(r)<\infty$.
\end{theorem}
\begin{proof}
Suppose $A$ is locally a cK-complement in $G$.
By \cref{thm:q7-8,lem:q7-7}, the set $A$ is pluripolar.
Take the smooth potential $W$ of \cref{lem:gluing} with $dd^cW$ complete on
$D$ and $W$ locally bounded near every point of $G$.
By \cref{fact:cutoff}, take $\chi_j\in C_c^\infty(D)$ with
$0\le\chi_j\le1$ and $Q(\chi_j)\le4^{-j}dd^cW$.
The functions $\chi_j$ are eventually one on each compact subset of $D$.
Then $r=\sum_{j\ge1}(1-\chi_j)$ is smooth by local finiteness.
It is an exhaustion of $D$ since $r\ge N$ off the supports of the first $N$ cutoffs.
The triangle inequality in each complex direction gives
$Q(r)\le(\sum_j2^{-j})^2dd^cW=dd^cW$.
By \cref{fact:pluripolar}~\ref{it:pluripolar-removable}, $W$ extends
to a locally bounded plurisubharmonic function on $G$.
Fix a ball $U\Subset G$. Choose smooth truncations $r_m$ of $r$
that agree with $r$ for $r\le m$, are constant for $r\ge 2m$, and
have scalar derivatives in $[0,1]$. Extend them by these constants
on $A$. They are smooth on $G$ since $r$ is an exhaustion of $D$. Thus
$Q(r_m)\le dd^cW$ on $G$ since the left side vanishes near $A$.
By \cref{lem:q7-41}, $H_{r_m}(h)\le\sup_U W-\inf_U W$ for
$h\in\mathcal A_U$. Fatou's lemma gives the same bound in
\eqref{eq:through}.

Conversely, fix a ball $U\Subset G$ about a point of $A$ and a
smaller concentric ball $B\Subset U$. Choose a smooth function
$\chi\colon\R\to[0,1]$ that vanishes up to $1$ and equals one
from $2$ on. Set $v_m=\chi(r/m)$ off $A$ and $v_m=1$ on $A$.
For each compact $L\subset\overline B\setminus A$,
$v_m\in\mathcal V(A\cap\overline B,L)$ for large $m$. Also
\[
       E_B(v_m)\le m^{-2}\|\chi'\|_\infty^2 E_{U,A}(r).
\]
Apply \cref{cor:q7-45}~\ref{it:ends-discs}.

If $A$ is known to be pluripolar, suppose only that
$E_{U\setminus A}(r)<\infty$ for each such $U$.
On $U\setminus A$, \cref{thm:q11-2} gives a bounded plurisubharmonic
$\Psi$ with $dd^c\Psi\ge Q(r)$. It extends across $A\cap U$ by
\cref{fact:pluripolar}~\ref{it:pluripolar-removable}.
Then $(\Psi,r)$ is an exhaustion pair on $U$ since $r$ is an exhaustion of $D$, and
\cref{thm:q7-8} applies.

For the global estimate, suppose $G$ is a ball and $A$ is a compact
cK-complement in $G$. Normalize $G=\{|x|<1\}$
by a translation and a dilation. Choose concentric balls
$A\subset U_1\Subset U_2\Subset U_3\Subset G$ and a smooth cutoff
$0\le\lambda\le1$ supported in $U_2$, equal to one near $\overline U_1$.
On $D$, $Q(\lambda r)\le2\lambda^2dd^cW+2r^2Q(\lambda)$.
The last term is dominated by $C\beta$ since $d\lambda$ is supported
on a compact subset of $D$. There is a bounded plurisubharmonic
function $W_0$ on $D$ equal to $W$ on $D\cap U_2$.
Indeed, a function $a|x|^2+b$, $a>0$, can be chosen below
$\inf_{D\cap U_3}W$ on $U_2$ and above $\sup_{D\cap U_3}W$
near $\partial U_3$. Take its maximum with $W$ on $D\cap U_3$
and use the quadratic elsewhere.
It follows that $Q(\lambda r)\le dd^c(2W_0+C|x|^2)$ on $D$.

For the outer boundary, put $P=4-\log(1-|x|^2)$ and $s=\log P$.
We have $dd^cP=Q(P)+(1-|x|^2)^{-1}\beta$, so
\[
 dd^c(-1/P)=P^{-2}dd^cP-2P^{-3}Q(P)
 \ge \tfrac12 Q(s).
\]
Thus $\lambda r+s$ is a smooth exhaustion of $D$.
Its squared differential is dominated by the Levi form of the bounded
plurisubharmonic function $4W_0+2C|x|^2-4/P$, which extends across $A$.
The truncation argument above gives $E_{G,A}(\lambda r+s)<\infty$.
The converse follows by restriction.
\end{proof}

For an open set $\Omega$ and relatively closed $A\subset\Omega$ containing
no component, this is also a local test. Apply the result on a ball
neighborhood $G$ of each point of $A$ with $\overline G\subset\Omega$
and $G\setminus A\ne\varnothing$. In the forward direction, such balls
exist by pluripolarity.
\section{The criterion for bounded domains}\label{sec:intrinsic}

From a pair $u,r$ satisfying the conditions of \cref{prop:singular-criterion},
we construct a pseudoconvex domain $G\supset D$ such that $G\setminus D$
is pluripolar. The plurisubharmonic function $u$ may be discontinuous
and unbounded near the boundary.

\begin{proposition}\label{prop:singular-criterion}
A bounded domain $D\subset\C^n$, $n\ge2$, admits a complete K\"ahler
metric if and only if there are a nonnegative plurisubharmonic
function $u$ on $D$ and a smooth exhaustion $r\colon D\to[1,\infty)$ with
\begin{equation}\label{eq:singular-criterion}
                 dd^cu\ge Q(r)\qquad\text{on }D
\end{equation}
as currents. In the forward direction, $u$ may be chosen smooth
with $u\le r^2/4$.
\end{proposition}

\subsection{From the metric to the inequality}
Assume that $D$ carries a complete K\"ahler metric.
By \cref{cor:q7-21,lem:gluing}, there is a smooth potential $\Phi\ge1$
on $D$ with $dd^c\Phi$ complete. As in the proof of
\cref{thm:one-exhaustion}, the cutoffs for this metric give a smooth
exhaustion $s$ of $D$ with $Q(s)\le dd^c\Phi$.
Put
\[
          \Lambda=e^{\Phi^2},\qquad r=\Lambda+s,\qquad u=\Lambda^2/4 .
\]
Then $r$ is a smooth exhaustion of $D$ and $0<u\le r^2/4$.
By Cauchy--Schwarz and $1+4\Phi^2\le5\Phi^2\le\Phi e^{2\Phi^2}$ for $\Phi\ge1$,
\begin{equation}\label{eq:endpoint-levi}
\begin{aligned}
 Q(r)&\le (1+4\Phi^2)\bigl(\Lambda^2Q(\Phi)+Q(s)\bigr)\\
     &\le (1+4\Phi^2)\Lambda^2Q(\Phi)+\Phi\Lambda^2dd^c\Phi=dd^cu .
\end{aligned}
\end{equation}
Indeed, $\partial r=2\Phi\Lambda\,\partial\Phi+\partial s$.

\subsection{An extension domain and a contact}\label{sec:iwcontact}
Suppose now that $u,r$ satisfy the hypotheses of
\cref{prop:singular-criterion}.
Let $G$ be the union of
open sets $O$ such that $O\setminus D$ is pluripolar and $u$ extends
from $O\cap D$ to a plurisubharmonic function on $O$.
The set $G$ contains $D$ and lies in $\overline D$, so is a bounded
domain. The set $G\setminus D$ is pluripolar by a countable subcover.
The extensions agree by uniqueness across pluripolar sets.
Write $\widehat u$ for the extension on $G$. It is nonnegative by
upper semicontinuity and density. In particular, it is locally bounded.
We show that $G$ is pseudoconvex.

If $G$ is not pseudoconvex, there exist $p\in\partial G$, a ball
$V$ about $p$, a smooth real function $q$ near $\overline V$ and
a nonempty open set $\mathcal P$ of complex two-dimensional directions
with
\begin{equation}\label{eq:iwcontact}
 q(p)>0,\quad q<0\ \text{on }\partial V\setminus G,\qquad
 (dd^cq)|_P\ge c\beta|_P\ \text{on }\overline V
 \quad(P\in\mathcal P)
\end{equation}
for some $c>0$. This is the geometric part of the proof of
\cite[Lemma~5.6]{A}. We recall it to avoid assuming a metric here.

Write $d_G$ for distance to the complement.
If $-\log d_G$ were plurisubharmonic, it would be a plurisubharmonic
exhaustion of the bounded domain $G$, contrary to our assumption.
An affine disc $\ell(\tau)=a+\tau b$ violating the submean inequality
for $-\log d_G$ in $G$, and a trigonometric approximation from above on
its boundary, give a holomorphic polynomial $g$ with
$-\log d_G(\ell(\tau))<\mathrm{Re}g(\tau)$ for $|\tau|=1$
and the reverse strict inequality at $0$. Thus
$\eta=-\log d_G\circ\ell-\mathrm{Re}g+\epsilon|\tau|^2$
for small $\epsilon>0$ has a maximum at some $\tau_0\in\Delta$.
Choose a nearest boundary point $p$ to $\ell(\tau_0)$ and put
$b'=p-\ell(\tau_0)$. If $b,b'$ were dependent, replacing the distance
in $\eta$ by $|p-\ell(\tau)|$ would give a strictly subharmonic
minorant attaining that same maximum at $\tau_0$.
Choose an affine complex function $\mu$ with
$\mu(\ell(\tau)+s b')=\tau$ and put
\[
 v(z)=-\log|z-\ell(\mu(z))|-\mathrm{Re}g(\mu(z))
             +\epsilon|\mu(z)|^2-\eta(\tau_0).
\]
Then $v(p)=0$, and $v\le0$ off $G$ near $p$ by the maximum property.
In the indicated plane coordinates $(\tau,s)$, the term
$-\log|z-\ell(\mu(z))|$ equals $-\log|s|-\log|b'|$.
At $p$, we have $s=1$ and $\partial_s v=-1/2$.
The Levi form of $v$ is positive in the $\tau$ direction and has
kernel the $s$ direction on this plane.
Hence $dd^c(v+v^2)$ is positive definite on this plane at $p$.
Subtract a small positive multiple of $|z-p|^2$ and take $V$ small.
Adding a sufficiently small positive constant gives \eqref{eq:iwcontact}
by continuity.

\subsection{Localization on a plane}\label{subsec:plane-localization}
Write $D_L=D\cap L$ for an affine complex two-plane $L$ and
$r_L,u_L$ for the restrictions on $D_L$.
We have $dd^cu_L\ge Q(r_L)$ on $D_L$. Indeed, convolve the
current inequality locally on $D$, restrict the smooth inequalities
to $L$ and pass to the limit. The plurisubharmonic regularizations
decrease to $u$ and the right sides converge locally uniformly.

Let $W$ be a ball in $L$, let $A_L=L\setminus D_L$ and let $a$
be smooth plurisubharmonic near $\overline W$ with $a<0$ on
$\partial W\cap A_L$. Then
\begin{equation}\label{eq:iwlocal}
              A_L\cap W\cap\{a>0\}\quad\text{is pluripolar in }L .
\end{equation}
This is the argument of \cite[Proposition~4.1]{A} with the current
$T=dd^cu_L$ in place of the smooth metric.
Normalize $|a|\le1$ near $\overline W$ by positive rescaling.
Choose $0<\alpha<1$ with $a<-2\alpha$ on $\partial W\cap A_L$
and concentric balls $W\Subset W'\Subset W''$ with $a$ plurisubharmonic
and $|a|\le1$ near $\overline{W''}$. Put
\[
 F=A_L\cap\overline W\cap\{a\ge-2\alpha\},\quad
 R=\overline W'\cap\{a\le-\alpha\}.
\]
Take $0\le\theta\le1$ smooth compactly supported in $W$ and one
near $F$. Choose a smooth $\chi\colon\R\to[0,1]$ equal to zero
on $(-\infty,1]$ and one on $[2,\infty)$. Put $b_m=\chi(r_L/m)$
on $D_L$ and $b_m=1$ on $A_L$. Since $r$ is an exhaustion of $D$, the function $b_m$ is smooth.
On $D_L$, we have
$Q(b_m)\le C m^{-2}T$. For large $m$, the function $b_m$ vanishes on
$\Supp d\theta\cap\{a\ge-3\alpha/2\}$, a fixed compact subset of $D_L$.
Take a compact neighborhood $F_m\subset W$ of $F$ where $\theta b_m=1$.

Let $h_m$ be the regularized relative extremal function of $R\cup F_m$
in $W''$, with values in $[-1,0]$. For fixed $m$, take smooth
plurisubharmonic regularizations $v_j\downarrow1+h_m$ on $W'$.
They lie in $[0,1]$ and, for $j$ large, vanish near
$A_L\cap\Supp\theta$ and $\Supp d\theta\cap\{a\le-3\alpha/2\}$,
since both compact sets lie in the interior of $R\cup F_m$.
Set $S_j=dd^cv_j$. Uniformly in $m,j$ as above,
\[
 \int_{W\cap D_L}\theta\,T\wedge S_j
      =\int_{W\cap D_L}v_j\,dd^c\theta\wedge T\le C,\qquad
 \int_W\theta Q(v_j)\wedge S_j\le C .
\]
For the first identity, we may insert a cutoff supported in
$W\cap D_L$ equal to one near $\Supp\theta\cap\Supp v_j$.
The right side is supported on the fixed compact set
$\Supp d\theta\cap\{a\ge-3\alpha/2\}\subset D_L$.
The second bound follows from $2Q(v_j)\le dd^c(v_j^2)$ and two
integrations by parts on $W'$ with nested cutoffs.
Thus
\[
  \int_W\theta b_m S_j^2
  =-\int_W\theta\,db_m\wedge d^cv_j\wedge S_j\le C/m
\]
by Cauchy--Schwarz. On $\Supp d\theta$, either $b_m=0$ or $v_j$
vanishes in a neighborhood, so the term with $b_m\,d\theta$ vanishes.
All products with $T$ have smooth factors on $D_L$.
Let $j\to\infty$ for fixed $m$. The measure $(dd^ch_m)^2$
is supported in $R\cup F_m$ by \cite[Proposition~5.3]{BT82}.
Since $\theta b_m=1$ on $F_m$, weak convergence
\cite[Theorem~2.1]{BT82} gives mass at most $C/m$ outside $R$.

For any plurisubharmonic $0<v<1$ on $W''$, put
$\psi=-1+(a+\alpha v)/4$. Then $\psi\le-1/2$,
$\psi<h_m$ on $R$, and $\psi>h_m$ on $A_L\cap W\cap\{a>0\}$.
We have $(dd^c\psi)^2\ge(\alpha/4)^2(dd^cv)^2$ by positivity
of mixed products \cite[Corollary~2.2]{BT82}.
Since $h_m$ tends to zero on the outer boundary, comparison
\cite[Theorem~4.1]{BT82} gives
\[
 (\alpha/4)^2\int_{A_L\cap W\cap\{a>0\}}(dd^cv)^2
 \le\int_{\{h_m<\psi\}}(dd^ch_m)^2\le C/m .
\]
This proves \eqref{eq:iwlocal} by the capacity criterion on compact
pieces and a countable exhaustion.

Now, fix $P\in\mathcal P$ and take almost every translate $L=y+P$,
$y\in P^\perp$, meeting $V$. A plurisubharmonic function on $\C^n$
equal to $-\infty$ on $G\setminus D$ and not identically $-\infty$
restricts to a function $v\not\equiv-\infty$ on almost every such
$L$, by Fubini. For $n=2$, take the one plane.
Normalize $v<0$ on $\overline V\cap L$.
For each integer $k\ge1$, the function $q+v/k$ is strictly negative on
$(\partial V\cap L)\setminus D$. By compactness, the same holds after
replacing $v$ by a sufficiently fine decreasing smooth approximation
$v_k\ge v$. Apply \eqref{eq:iwlocal} to $W=V\cap L$ and $a=q+v_k/k$.
The union of the resulting pluripolar sets and $\{v=-\infty\}$ contains
$(V\cap L\setminus D)\cap\{q>0\}$. Consequently,
\begin{equation}\label{eq:iwslices}
       (V\cap L\setminus D)\cap\{q>0\}\ \text{is pluripolar in }L .
\end{equation}
In particular, $(V\setminus D)\cap\{q>0\}$ has measure zero.

\subsection{Two gradient estimates}
We continue under the assumption that $G$ is not pseudoconvex.
We use the mass estimate in the proof of \cite[Lemma~6.1]{A}.
Only absolutely continuous lower bounds for the trace masses will
be used.

Let $\delta=q(p)/3$ and choose $0\le\theta\le1$ smooth with
compact support in $V$, equal to one near
$(\overline V\setminus G)\cap\{q\ge\delta\}$. This is possible by
\eqref{eq:iwcontact}. Then
\[
       F_0=\Supp d\theta\cap\{q\ge\delta\}\Subset G .
\]
Take a ball $N$ about $p$ with $\overline N\subset V$ on which
$\theta=1$ and $q\ge2\delta$.
On every plane $L$ of \eqref{eq:iwslices}, consider
\[
          S=dd^c(u_L+u_L^2)\ge Q(r_L)+2Q(u_L)
          \qquad\text{on }D_L.
\]
Indeed, nonnegative plurisubharmonic functions are locally bounded
and locally in $W^{1,2}$. The inequality for the square follows by
convolution and weak lower semicontinuity, applied in each fixed
direction as in the proof of \cite[Lemma~3.4(a)]{A}.
The integral $\int_{F_0\cap D_L}S\wedge\beta|_L$ is bounded
uniformly in $L$. To see this take a nonnegative smooth cutoff $\xi$
of compact support in $G$, equal to one near $F_0$, and integrate by parts with the
potential $(\widehat u+\widehat u^2)|_{G\cap L}$ against
$dd^c(\xi|_L)\wedge\beta|_L$. The potential is uniformly bounded
on $\Supp\xi$ and the planar sections of this compact set have
bounded four-dimensional volumes.

Take a plurisubharmonic pole function $v\not\equiv-\infty$ on $L$
for the set in \eqref{eq:iwslices}, negative on $\overline V\cap L$.
Choose smooth regularizations $v_j\downarrow v$ negative there and
less than $-j(1+\sup_{\overline V}|q|)$ near
$(\Supp\theta\cap L\setminus D)\cap\{q\ge\delta\}$.
Put $s_j=q-\delta+v_j/j$ on the plane.
Let $\gamma$ be smooth, convex and nondecreasing, zero on
$(-\infty,0]$ and with $\gamma'>0$ on $(0,\infty)$.
Then $\gamma(s_j)$ vanishes near $\Supp\theta\cap L\setminus D$ and
$dd^c\gamma(s_j)\ge c\gamma'(s_j)\beta|_L$.
We omit the restrictions to $L$. Integration by parts gives
\[
 c\int_{V\cap D_L}\theta\gamma'(s_j)\,\beta\wedge S
 \le\int_{V\cap D_L}\theta\,dd^c\gamma(s_j)\wedge S
 =\int_{V\cap D_L}\gamma(s_j)\,dd^c\theta\wedge S\le C.
\]
The last integral is supported in $F_0\cap D_L$, and the
constant does not depend on $L$ or $j$. On $N\cap L$, the lower
limit of $\gamma'(s_j)$ is at least $\gamma'(\delta)>0$ almost
everywhere for volume. Use the absolutely continuous lower bound
for $\beta\wedge S$ before applying Fatou's lemma. We obtain
\[
       \int_{N\cap D_L}\bigl(|\nabla r_L|^2+|\nabla u_L|^2\bigr)
                 \,dV_L\le C' .
\]
For each fixed $P\in\mathcal P$, the weak derivatives of $u_L$
along $P$ agree with the restricted directional derivatives of $u$
on almost every translate, by local Sobolev slicing on $D$.
Choose finitely many $P$ in the open family whose span is $\C^n$.
The sum of the squared norms of the corresponding orthogonal
projections bounds a positive multiple of the squared norm of a vector.
Integrating in $y\in P^\perp$ for each of these finitely many
directions gives
\begin{equation}\label{eq:iwenergy}
       \int_{N\cap D}\bigl(|\nabla r|^2+|\nabla u|^2\bigr)\,dV<\infty .
\end{equation}

\subsection{Extension}
We know that $N\setminus D$ has measure zero. With the same scalar
cutoff $\chi$ as in \cref{subsec:plane-localization}, let
$\eta_m=1-\chi(r/m)$ on $D$, extended by zero outside $D$.
The functions are smooth with compact support in $D$.
On $N$, they tend to one almost everywhere and their gradients tend to
zero in $L^2$ by \eqref{eq:iwenergy}.

Extend $u$ and its gradient by zero as measurable functions on $N$.
For $t>0$ consider $u_t=\min(u,t)$.
The functions $\eta_m u_t$ tend to $u_t$ in $L^2(N)$ and their
gradients tend in $L^2$ to the zero extension of the gradient of
$u_t$ on $N\cap D$. Indeed, the remaining term is bounded in norm
by $t\|\nabla\eta_m\|_2$. Hence $u_t$ belongs to $W^{1,2}(N)$,
with gradient norm bounded independently of $t$.
Poincar\'e's inequality, using the mean on a fixed smaller ball in
$N\cap D$ where $u$ is bounded, gives a uniform $L^2(N)$ bound.
Monotone convergence gives $u\in L^2(N)$. By dominated convergence,
$u_t$ and its gradient converge in $L^2$ to $u$ and the extended
gradient. Thus $u\in W^{1,2}(N)$ with this gradient.

For each constant complex direction $e$ and nonnegative
$\phi\in C_c^\infty(N)$, we have
\[
 \langle\partial_e\bar\partial_e u,\phi\rangle
 =\lim_m\langle\partial_e\bar\partial_e u,\eta_m\phi\rangle\ge0,
\]
since $\eta_m\phi\to\phi$ in $W^{1,2}(N)$ and $u$ is
plurisubharmonic on $D$. The plurisubharmonic representative on $N$ \cite[Chapter~I, Theorem~5.8]{Dem}
agrees everywhere on $N\cap D$ with the original $u$.
It is nonnegative by density and locally bounded.
On a smaller ball about $p$, it forms an exhaustion pair with $r$
for the complement of $D$ there. Indeed, $dd^cu\ge Q(r)$ on the
intersection with $D$, and $r$ tends to infinity along every
sequence in $D$ tending to a point outside $D$.
\Cref{lem:q7-7} gives pluripolarity of that complement.
This puts $p$ in $G$, contrary to $p\in\partial G$.

Thus $G$ is pseudoconvex. On each relatively compact ball in $G$,
the pair $(\widehat u,r)$ is an exhaustion pair for the part of
$G\setminus D$ there. By \cref{thm:q7-8,lem:gluing}, $D$ admits
a complete K\"ahler metric. This proves \cref{prop:singular-criterion}.

\subsection{The disc test and its optimal constant}\label{subsec:endpoint}

We prove \cref{thm:intrinsic}~\ref{it:intrinsic-domain} and show that
the factor $1/4$ is optimal.

\begin{proof}[Proof of \cref{thm:intrinsic}~\ref{it:intrinsic-domain}]
If $D$ admits a complete K\"ahler metric, take smooth $u,r$ as in
\cref{prop:singular-criterion} with $0\le u\le r^2/4$. Green's
formula gives
\[
 H_r(h)\le\int_{\partial\Delta}u\circ h\,d\sigma-u(h(0))
       \le\frac14\int_{\partial\Delta}(r\circ h)^2\,d\sigma .
\]
Conversely, suppose that for some finite $C\ge0$ and one smooth
exhaustion $r\ge1$ of $D$ we have
\begin{equation}\label{eq:endpoint}
 H_r(h)\le C\int_{\partial\Delta}(r\circ h)^2\,d\sigma
                         \qquad(h\in\mathcal A_D).
\end{equation}
Apply \cref{lem:weighted-envelope} with $\theta=Q(r)$ and $b=Cr^2$.
The envelope is nonnegative by \eqref{eq:endpoint}, so
\cref{prop:singular-criterion} gives a complete K\"ahler metric.

\emph{A consequence of a smaller constant.}
Suppose \eqref{eq:endpoint} holds with $C<1/4$. For an analytic disc
$h$, put $f(t,\theta)=r(h(e^{t+i\theta}))$, $t\le0$.
Let $\|\cdot\|_2$ denote the norm on the circle with normalized
measure. For $a<s\le0$, apply \eqref{eq:endpoint} to $h(e^s\,\cdot)$.
In logarithmic polar coordinates, dropping the angular derivative and
the inner part of the integral, we obtain
\[
          \int_a^s(s-t)\|\partial_t f(t,\cdot)\|_2^2\,dt
                \le C\|f(s,\cdot)\|_2^2 .
\]
Choose a nonnegative integer $m$ so large that
$\lambda=2\sqrt{C(m+2)/(m+1)}<1$. Multiply by $(-s)^m$ and integrate
from $a$ to $0$. Interchanging the integrals gives
\[
 \begin{aligned}
 I&=\int_a^0(-t)^m\|f(t,\cdot)\|_2^2\,dt,\\
 J&=\int_a^0(-t)^{m+2}\|\partial_t f(t,\cdot)\|_2^2\,dt
          \le C(m+1)(m+2)I .
 \end{aligned}
\]
Integrating $I$ by parts and applying Cauchy--Schwarz gives
\[
       I\le\frac{(-a)^{m+1}}{m+1}\|f(a,\cdot)\|_2^2
                 +\frac{2}{m+1}\sqrt{IJ}
        \le\frac{(-a)^{m+1}}{m+1}\|f(a,\cdot)\|_2^2+\lambda I .
\]
Thus $I$ stays bounded along any sequence of such discs for which
the circles of radius $e^a$ stay in a common compact subset of $D$.

\emph{Sharpness.}
Take $z_k=2^{-k-1}$ for $k\ge1$ and on $\Delta$ put
\[
 v(z)=\sum_{k\ge1}2^{-k}\log\bigl(|z-z_k|/2\bigr),\qquad
 U=\max\{v,v(0)-1\}.
\]
The terms are negative and $v(0)>-\infty$, so $U$ is bounded
subharmonic, $U(0)=v(0)$ and $U(z_k)=U(0)-1$.
The domain
\[
 D=\{(z,w)\in\Delta\times\C: |w|<e^{-U(z)}\}
\]
is bounded and connected. It is pseudoconvex, since it is the increasing
union of the Hartogs domains over smaller concentric discs defined by
smooth subharmonic regularizations decreasing to $U$ \cite[Chapter~I, Example~7.4~b)]{Dem}. Thus $D$ admits a complete
K\"ahler metric \cite[Satz~7]{Gr56}.
For $R=e^{-U(0)+1/2}$, consider the discs $h_k(\zeta)=(z_k,R\zeta)$.
Each closed disc maps into $D$. For $a=-1$, the circles of radius
$e^a$ have images in a common compact subset of $D$, since the limit
circle is inside $D$. But throughout $-1/3\le t\le-1/4$,
$h_k(e^{t+i\theta})$ tends uniformly to points outside $D$.
Since $r$ is an exhaustion, $r(h_k(e^{t+i\theta}))$ tends uniformly to infinity
there, contrary to the bound on $I$. Taking the product with
$\Delta^{n-2}$ and using the same discs with zero extra coordinates
proves the assertion in every dimension.
\end{proof}

\subsection{Compact holes}

For a compact hole, we can bound the energy independently of the
boundary values. In the converse direction, applying the domain
criterion to the component near $\partial B$ also gives connectedness.

\begin{proof}[Proof of \cref{thm:intrinsic}~\ref{it:intrinsic-hole}]
Suppose $D=B\setminus A$ is connected and complete K\"ahler.
Then $A$ is a cK-complement by \cref{lem:ball-complement},
so $A$ is pluripolar by \cref{thm:q7-8,lem:q7-7}.
By \cref{thm:one-exhaustion}, we can even arrange
$E_{B,A}(r)<\infty$, adding one to $r$ if necessary.
In particular, $E_D(r)<\infty$.

Conversely, suppose $E_D(r)=M<\infty$.
The function $r+1+2\sqrt M$ satisfies the disc inequality with
coefficient $1/4$ on every component of $D$. The restriction to a
component is an exhaustion since the component is closed in $D$.
Let $D_0$ be the component containing a collar of the sphere
$\partial B$. By \cref{thm:intrinsic}~\ref{it:intrinsic-domain}, it admits a complete
K\"ahler metric. Its complement $B\setminus D_0$ is compact,
so the forward implication applied to $D_0$ makes $B\setminus D_0$
pluripolar. It contains no other open
component of $D$, whence $D=D_0$.
\end{proof}
\section{Projection and propagation from the interior}\label{sec:wermer}

We project separating functions and their potentials to the base.
We show that a closed cK-complement containing all the fibers of
$\Supp T$ over a nonpolar set in the interior contains $\Supp T$, for a
normalized current $T$ as in \cref{thm:main}.

Points of $\C^n=\C\times\C^{n-1}$, $n\ge2$, are written $(z,w)$, and $\pi(z,w)=z$.
For $X\subset\C^n$ and $z\in\C$, we put $X_z=\{w:(z,w)\in X\}$, and $D_r=\{z\in\C:\lvert z\rvert<r\}$.
On a Riemann surface with a local coordinate and its Lebesgue measure $dA$, we have $du\wedge d^cu=\tfrac12\lvert\nabla u\rvert^2\,dA$.

\subsection{The set and its fibers}\label{subsec:wermer-set}

We recall the construction in \cite[pp.~3--5 and~21]{HST} for $n=2$ and describe the fibers of $E$ by sums with signs.
Let $(a_l)_{l\ge1}$ be the dense sequence of pairwise distinct points of $\C$ and $(\varepsilon_l)_{l\ge1}$ the decreasing sequence of positive numbers fixed there, with
\begin{equation}\label{eq:wermer-epsilon}
\varepsilon_l\lvert z-a_l\rvert^{1/2}<2^{-l}\qquad\text{for }\lvert z\rvert<l .
\end{equation}
Let $S_\nu(z)$ be the set of the values of $\sum_{l\le\nu}\varepsilon_l\sqrt{z-a_l}$ for the $2^\nu$ choices of the square roots, and put $E_\nu=\{(z,w):w\in S_\nu(z)\}$. These sets are algebraic curves \cite[Lemma~1]{HST}.
Let $E\subset\C^2$ be the set constructed there, which proves \cite[Theorem~1]{HST}.
We call it the Wermer type set and write $E_K=E\cap\pi^{-1}(K)$ for $K\subset\C$.
We use the following facts.
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item\label{it:H2} The set $E$ is closed, and $(z,w)\in E$ if and only if there are $w_\nu\to w$ with $(z,w_\nu)\in E_\nu$ for all $\nu$ \cite[Lemma~2~(2)]{HST}.
\item\label{it:H3} We have $E=\{\varphi=-\infty\}$ for a plurisubharmonic function $\varphi\not\equiv-\infty$ on $\C^2$ that is pluriharmonic off $E$ \cite[Lemma~12 and Theorem~1]{HST}, and $E$ contains no analytic variety of positive dimension \cite[Lemma~9]{HST}.
\end{enumerate}
By \ref{it:H3} and \cref{rem:q7-10}, the set $E$ itself is locally a cK-complement in $\C^2$.

Let $\Sigma=\{\pm1\}^{\mathbb N}$ with the product topology.
For $z\in\C$ and $l\ge1$, fix a value $s_l(z)$ of $\sqrt{z-a_l}$, and for $\tau=(\tau_l)\in\Sigma$ put
\[
w_\tau(z)=\sum_{l\ge1}\tau_l\varepsilon_ls_l(z),
\qquad
w_\tau^{(\nu)}(z)=\sum_{l\le\nu}\tau_l\varepsilon_ls_l(z) .
\]
By \eqref{eq:wermer-epsilon}, the series converges uniformly in $\tau$, so $\tau\mapsto w_\tau(z)$ is continuous.

\begin{lemma}\label{lem:fibres}
For all $z\in\C$, we have $E_z=\{w_\tau(z):\tau\in\Sigma\}$.
When $\nu\ge |z|$,
\begin{equation}\label{eq:fibres-close}
 |w_\tau(z)-w_\tau^{(\nu)}(z)|\le 2^{-\nu}\quad(\tau\in\Sigma).
\end{equation}
Over a compact set of base points the $w$-coordinates of $E$ and
of every $E_\nu$ are uniformly bounded.
\end{lemma}
\begin{proof}
The estimate follows by summing \eqref{eq:wermer-epsilon} for $l>\nu$.
This also proves the last statement, since the initial finite sums
are bounded over a compact base. Every infinite sum belongs to $E_z$
by \ref{it:H2}. Conversely, if $w\in E_z$, choose sign sequences
$\tau^\nu$ with $w_{\tau^\nu}^{(\nu)}(z)\to w$ by \ref{it:H2}.
The tail estimate gives $w_{\tau^\nu}(z)\to w$. The image of
$\Sigma$ is compact, hence contains $w$.
\end{proof}

\subsection{Projection of the capacity}\label{subsec:projection}

We call a closed set $X\subset\overline{D_R}\times\C^{n-1}$ \emph{proper over} $\overline{D_R}$ if $X_F=X\cap\pi^{-1}(F)$ is compact for every compact $F\subset\overline{D_R}$.
Here, $0<R\le\infty$, with $D_\infty=\overline{D_\infty}=\C$.
Over the interior of the base, we consider positive closed currents $T$ of bidimension $(1,1)$ on $D_R\times\C^{n-1}$ with
\begin{equation}\label{eq:normal-projection}
 \Supp T\subset X_{D_R},\qquad \pi_*T=[D_R],
\end{equation}
where $[D_R]$ denotes integration on $D_R$.
In particular, $T$ acts on $(1,1)$-forms. Properness permits a cutoff in the fiber variables identically one near the support over any compact part of the base.
For a finite covering, the projection averages over the sheets as in \cref{fig:two-base-sets}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
  \foreach \y in {1.75,3.15} {
    \draw (0,\y) ellipse (3.4 and 0.55);
    \draw[line width=2.2pt] (-2.3,\y+0.08) .. controls (-2.0,\y+0.28) and (-1.5,\y-0.12) .. (-1.0,\y+0.08);
    \fill[black!30] (1.15,\y-0.22) ellipse (0.5 and 0.14);
    \draw (1.15,\y-0.22) ellipse (0.5 and 0.14);
    \draw[dash pattern=on 2pt off 1.5pt] (0.2,\y+0.12) -- (2.6,\y+0.354);
    \fill (0.2,\y+0.12) circle (1.5pt);
  }
  \draw (0,0) ellipse (3.4 and 0.55);
  \draw[line width=2.2pt] (-2.3,0.08) .. controls (-2.0,0.28) and (-1.5,-0.12) .. (-1.0,0.08);
  \fill[black!30] (1.15,-0.22) ellipse (0.5 and 0.14);
  \draw (1.15,-0.22) ellipse (0.5 and 0.14);
  \draw (0.2,0.12) circle (1.5pt);
  \draw[densely dotted] (0.2,0.2) -- (0.2,3.2);
  \node[below] at (-1.65,-0.02) {$K$};
  \node[right] at (1.7,-0.14) {$L$};
  \node[right] at (3.5,0) {$D_{r'}$};
  \node[right] at (3.5,2.45) {$V$};
  \draw[->] (3.75,2.1) -- node[right] {$\pi$} (3.75,0.4);
  \node[left] at (-3.5,2.45) {$v=1$ over $K$};
  \node[left] at (-3.5,1.95) {$v=0$ over $L$};
\end{tikzpicture}
\caption{Projection in \cref{thm:base-projection} for a covering of degree two with plates $K,L$ (schematic).
The two sheets are joined crosswise along the dashed cuts, which start at a branch point.}
\label{fig:two-base-sets}
\end{figure}

\begin{theorem}\label{thm:base-projection}
Let $X\subset\overline{D_R}\times\C^{n-1}$ be compact, $R<\infty$, and suppose \eqref{eq:normal-projection} holds.
For any disjoint compact sets $K,L\subset\overline{D_R}$,
\[
 C_\infty^X(X_K,X_L)=C_\infty^{\overline{D_R}}(K,L).
\]
\end{theorem}

\begin{proof}
Pullback by $\pi$ gives $\le$.
Conversely, let $v,\Psi$ on a neighborhood of $X$ be admissible on the left, with $-s\le\Psi\le0$ and $dd^c\Psi\ge Q(v)$.
Average both functions over the fibers by setting
\[
 u=\pi_*(vT),\qquad p=\pi_*(\Psi T),\qquad M=\pi_*(Q(v)\wedge T).
\]
Positivity and \eqref{eq:normal-projection} give bounded functions $u,p$ with $-s\le p\le0$ almost everywhere.
Since $T$ is closed and of pure type, $du=\pi_*(dv\wedge T)$, $d^cu=\pi_*(d^cv\wedge T)$ and $dd^cp\ge M$.
The first two identities follow by $C^1$ approximation.

Write a subscript $\delta$ for convolution on the base by a nonnegative smooth mollifier of mass one and radius $\delta$.
For every real affine function $\ell$, the current $\pi_*(Q(v-\ell\circ\pi)\wedge T)$ is positive.
Expanding and convolving gives
\[
 0\le M_\delta-du_\delta\wedge d^c\ell-d\ell\wedge d^cu_\delta+Q(\ell).
\]
At each point, choose $d\ell=du_\delta$ there.
It follows that $dd^cp_\delta\ge M_\delta\ge Q(u_\delta)$ on $D_{R-\delta}$.

By compactness, the function $v$ has the prescribed constant values on $X$ over relative neighborhoods of $K,L$ in $\overline{D_R}$.
Indeed, the complement in $X$ of either open region of constancy projects to a compact set missing the corresponding plate.
Thus $u$ has those values almost everywhere on their interior parts.
Choose $t<1$ close enough to one that $tK,tL$ still lie in the respective neighborhoods.
For sufficiently small $\delta$, pulling $u_\delta,p_\delta$ back by $z\mapsto tz$ gives an admissible pair near $\overline{D_R}$ with the same bound $s$.
This proves $\ge$ even for plates meeting the boundary.
\end{proof}

\subsection{Restriction of currents and mass on the fibers}\label{subsec:two-parts}

Restriction to a cK-complement preserves closedness for positive
closed currents of bidimension $(1,1)$, even when the current charges the set.

\begin{lemma}\label{lem:ck-cutoffs}
Let $A$ be a relatively closed cK-complement in an open set $\Omega$
and $F\subset\Omega$ a closed ball. There are $C^1$ functions $b_j$
and smooth plurisubharmonic functions $\Psi_j$ on neighborhoods of $F$
such that on $F$
\[
 0\le b_j\le1,\qquad Q(b_j)\le dd^c\Psi_j,\qquad -1/j\le\Psi_j\le0 .
\]
Here, $b_j=1$ near $A\cap F$ and $b_j=0$ near
$\{x\in F:\dist(x,A)\ge1/j\}$.
\end{lemma}
\begin{proof}
Use \cref{lem:q7-23,lem:q7-25} with these two plates, allowing a factor of nine for the cutoff.
For $A=\varnothing$, take $b_j=\Psi_j=0$.
\end{proof}

\begin{proposition}\label{prop:restriction}
With $A$ and $\Omega$ as in \cref{lem:ck-cutoffs}, if $T$ is a positive
closed current of bidimension $(1,1)$ on $\Omega$,
then $\mathbf{1}_A T$ and $\mathbf{1}_{\Omega\setminus A} T$ are closed.
\end{proposition}
\begin{proof}
Work inside $F$ as in \cref{lem:ck-cutoffs}. For
$0\le\chi\in C^\infty_c(\mathring F)$ we have
\[
 0\le\int\chi Q(b_j)\wedge T
 \le\int \Psi_j\,dd^c\chi\wedge T=O_\chi(1/j).
\]
For a smooth test one-form supported where $\chi=1$, evaluation of
$ d(b_jT)=db_j\wedge T$ against the form tends to zero by
Cauchy--Schwarz for the positive form on $(1,0)$-forms given by
$ i\int\alpha\wedge\bar\beta\wedge T$. Apply it to the two types
separately. The product rule follows by $C^1$ approximation.
Bounded convergence for the coefficient measures gives
$b_jT\to\mathbf{1}_A T$. Subtraction proves the second assertion.
\end{proof}

For a closed locally complete pluripolar set, this also follows
from the extension theorem of El Mir
\cite[Th\'eor\`eme~II.1]{EM84}, by extending the restriction to the
complement by zero and subtracting. The corresponding extension
statement can fail for cK-complements, as we shall see in
\cref{ex:zero-extension}.

We use slices over a plane domain, following
\cite[Theorem~2.1 and Lemma~2.2]{DSslice}.

\begin{lemma}\label{lem:slices}
Let $G$ be a plane domain and $S$ a positive closed current of
bidimension $(1,1)$ on $G\times\C^{n-1}$, $n\ge2$, with $\pi$ proper
on its support.
Then $\pi_*S=c_S[G]$ with $c_S\ge0$, and $c_S=0$ implies $S=0$.
At every $z\in G$, there is a measure $\mu^S_z$ of mass $c_S$, supported
on $(\Supp S)_z$, characterized for continuous $f$ by
\[
 \int f(z,w)\,d\mu_z^S(w)
 =\lim_{\delta\downarrow0}\big(\pi_*(fS)*\rho_\delta\big)(z),
\]
where $\rho_\delta$ are the usual nonnegative smooth radial mollifiers.
The construction is additive in $S$.
\end{lemma}
\begin{proof}
The projection is closed of degree zero, hence constant. If $c_S=0$, the positive
measure $\pi^*dA\wedge S$ vanishes. For $0\le\chi\in C^\infty_c(G)$,
properness allows fiber cutoffs in
\[
 \int(\chi\circ\pi)\,dd^c|w|^2\wedge S
   =\int |w|^2\pi^*(dd^c\chi)\wedge S=0 .
\]
The full trace therefore vanishes.

Work over a relatively compact subdisc. The projected distribution
$\pi_*(fS)$ is bounded there by $c_S$ times the supremum of $|f|$
on the support over its closure. For smooth plurisubharmonic $f$ near
that compact set, it has a subharmonic representative since
$dd^c\pi_*(fS)=\pi_*(dd^cf\wedge S)\ge0$. Radial mollification recovers
its value at every point. Adding a large multiple of $|(z,w)|^2$ reduces
smooth real tests to differences of such tests. Uniform approximation
gives the limit for continuous tests. At a fixed $z$, its absolute
value is bounded by $c_S\sup_{(\Supp S)_z}|f(z,\cdot)|$ by properness.
The positive functional on that fiber therefore gives the measure
claimed, with mass obtained by testing on one. Linearity gives additivity.
\end{proof}

The size of a compact set $K\subset D_r$ in the base is measured by
\[
\operatorname{cap}(K,D_r)=\inf_u\int_{D_r}\lvert\nabla u\rvert^2\,dA ,
\]
where $u$ runs over the functions in $C(\overline{D_r})\cap W^{1,2}(D_r)$ with $u=0$ on $\partial D_r$ and $u\ge1$ on $K$.

\begin{lemma}\label{lem:base-capacity}
For any nonpolar Borel subset of a bounded disc $V$, there are a
compact subset $K$ and a finite positive measure $\lambda$ on $V$
with $\lambda(K)>0$ and
\[
 \left|\int h\,d\lambda\right|\le C\|\nabla h\|_{L^2(V)}
 \qquad (h\in C_c^\infty(V)).
\]
In particular, $\operatorname{cap}(K_0,D_r)>0$ for every nonpolar compact set $K_0\subset D_r$.
\end{lemma}
\begin{proof}
Apply \cite[Definition~3.1, Theorem~6.9 and the capacitability theorem on p.~29]{BT82} on the disc.
In dimension one, they give a subharmonic function $0\le g\le1$ on $V$
and a compact subset $K$ of the given Borel set with
$\int_K dd^cg>0$. The normalization of $d^c$ is immaterial here.
By \cite[Lemma~3.4(a)]{A}, $g\in W^{1,2}_{\mathrm{loc}}(V)$. Take $\lambda=\xi\,dd^cg$ with
$0\le\xi\in C^\infty_c(V)$ equal to one near $K$. Integration by parts
against $\xi h$, Cauchy--Schwarz and Poincar\'e give the bound.
For the last assertion, take $V=D_r$ and $K\subset K_0$. For every
admissible $u$, the bound for mollifications of $(u-\tfrac12)^+$, which has
compact support, gives $\lambda(K)/2\le C\|\nabla u\|_{L^2(D_r)}$ in the limit.
\end{proof}

The mass on a closed cK-complement can increase on a polar set, for
instance when the set is one fiber of a graph.

\begin{theorem}\label{thm:slice-mass}
Let $T$ satisfy the hypotheses of \cref{lem:slices} in place of $S$
and suppose $\pi_*T=[G]$.
Let $A\subset\C^n$ be a closed cK-complement and let
$\pi_*(\mathbf{1}_A T)=c[G]$. Then
\[
 \mu_z^T(A_z)\ge c\quad(z\in G),\qquad
 \mu_z^T(A_z)=c\quad\text{outside a polar set in }G.
\]
If $A$ contains $(\Supp T)_K$ for a nonpolar $K\subset G$,
then $A$ contains $\overline{\Supp T}$ in $\C^n$.
\end{theorem}
\begin{proof}
Apply \cref{prop:restriction} on the cylinder and \cref{lem:slices}
to $T=\mathbf{1}_A T+S$, $S=\mathbf{1}_{A^c}T$. The first summand gives mass
$c$ on $A_z$ for every $z$. We prove that $\mu_z^S(A_z)=0$ outside
a polar set.

Choose concentric discs $U\Subset V\Subset W\Subset G$. Take a closed ball $F\subset\C^n$ with
$(\Supp T)_{\overline W}\subset\mathring F$ and use \cref{lem:ck-cutoffs}.
Write $u_j=\pi_*(b_jS)$ on $W$ and $u_{j,\delta}=u_j*\rho_\delta$.
We have $0\le u_j\le1$ almost everywhere and $\|u_j\|_{L^1(W)}\to0$
because $S$ gives no mass to $A$. Take $V\Subset V'\Subset W$.
For all small $\delta$, the argument of \cref{thm:base-projection} gives
\[
 Q(u_{j,\delta})\le
       \pi_*(Q(b_j)\wedge S)*\rho_\delta
 \quad\text{on } V'.
\]
Indeed, after convolution the mixed terms from
$Q(b_j-\ell\circ\pi)$ give $-2Q(u_{j,\delta})$ when $d\ell=du_{j,\delta}$ at the point in question.
The last term is $(1-c)Q(u_{j,\delta})$ since $\pi_*S=(1-c)[G]$.
The measure on the right before convolution has mass $O(1/j)$ on
any compact subdisc of $W$, by the proof of \cref{prop:restriction}
with a cutoff equal to one near the support there.
Consequently, for a fixed $0\le\chi\in C^\infty_c(V)$ equal to one on $U$,
\[
 \int_V|\nabla(\chi u_{j,\delta})|^2\,dA
 \le C\big(j^{-1}+\|u_j\|_{L^1(W)}\big).
\]

On $U$, the function $z\mapsto\mu_z^S(A_z)$ is Borel. Indeed, the
integrals $\int b_j(z,w)\,d\mu_z^S(w)$ are pointwise limits of continuous
mollifications and converge pointwise to this mass. If its positive set is nonpolar, some level set $\{\mu_z^S(A_z)\ge t\}\cap U$ with $t>0$ is nonpolar.
Apply \cref{lem:base-capacity} to this set in $V$, obtaining $K,\lambda$. Test with $h=\chi u_{j,\delta}$.
For each $j$, let $\delta\downarrow0$. By \cref{lem:slices} and bounded convergence,
\[
 \lim_{\delta\downarrow0}\int_V h\,d\lambda\ge \int_K\!\int b_j(z,w)\,d\mu_z^S(w)\,d\lambda(z)\ \ge\ t\lambda(K) .
\]
This contradicts the preceding bound as $j\to\infty$. A countable
cover by the discs $U$ proves the claim. Under the last hypothesis
of the theorem, $c=1$. Hence $S=0$ by \cref{lem:slices}, and closedness
of $A$ gives the conclusion.
\end{proof}

\subsection{Full fibers of the Wermer type set}\label{subsec:wermer-classification}

We recall Evans' theorem \cite[Theorem~5.5.6, p.~156]{Ra}.
For every nonempty compact polar set $F\subset\C$, there is a probability measure on $F$ whose logarithmic potential $g_F$ equals $-\infty$ at every point of $F$.
The function $g_F$ is subharmonic on $\C$ and harmonic off $F$.

\begin{corollary}\label{thm:wermer-classification}
Let $K\subset\C$ be compact.
If $K$ is polar, $E_K$ is complete pluripolar and $B\setminus E_K$ admits a complete K\"ahler metric for every ball $B\supset E_K$.
If $K$ is nonpolar, every closed cK-complement in $\C^2$ containing $E_K$ contains $E$.
In the nonpolar case, for every compact $H\supset E_K$ and every open ball $B\supset H$ with $B\setminus H$ connected, $B\setminus H$ admits no complete K\"ahler metric.
\end{corollary}

\begin{proof}
The projection is proper on $E$ by \cref{lem:fibres}.
For nonempty polar $K$, the function $\max(\varphi,g_K\circ\pi)$, with $\varphi$ from \ref{it:H3}, has pole set exactly $E_K$.
Apply \cref{rem:q7-10} and \cref{lem:ball-complement}. For $K=\varnothing$, the ball itself has a complete K\"ahler metric.

For nonpolar $K$, take $dd^c\varphi$. It vanishes off $E$ and cannot vanish near any point of $E$, since then $\varphi$ would be pluriharmonic there.
By \cref{lem:slices}, it can be normalized to a current $T_E$ with $\pi_*T_E=[\C]$ and $\Supp T_E=E$.
Apply \cref{thm:slice-mass}. No compact $H$ can contain $E$, so \cref{lem:ball-complement} concludes the proof.
\end{proof}

\begin{proposition}\label{thm:q7-32}
Let $A\subset E$ be compact. For any nonconstant holomorphic map $F$ from a connected complex manifold $Z$ to $\C^2$, the set $F^{-1}(A)$ is closed and locally pluripolar in $Z$.
\end{proposition}

\begin{proof}
If $\varphi\circ F$ were identically $-\infty$, a disc through a point where $dF\ne0$ in a direction of nonzero derivative would give an analytic curve in $E$, contrary to \ref{it:H3}.
Thus $\varphi\circ F$ is a plurisubharmonic function with poles on $F^{-1}(A)$.
\end{proof}
\section{Peak sets and the classification}\label{sec:graphs}

We prove \cref{thm:main}, using metrics off parts of a closed complete
pluripolar set on which a function attains its maximum. We also find
the least closed supersets of the removed sets.

\subsection{The general classification}\label{subsec:classification}

Write $X_K=X\cap\pi^{-1}(K)$. For a holomorphic graph, the current in
the theorem can be integration over the graph. For a branched covering,
one divides by the degree.

\begin{theorem}\label{thm:main}
Let $n\ge2$ and $0<R\le\infty$.
Let $X\subset\overline{D_R}\times\C^{n-1}$ be closed complete
pluripolar in $\C^n$ and proper over $\overline{D_R}$.
Suppose a positive closed current $T$ of bidimension $(1,1)$ on
$D_R\times\C^{n-1}$ satisfies
\[
             \Supp T\subset X_{D_R},\qquad\pi_*T=[D_R] .
\]
For a compact set $K\subsetneq\overline{D_R}$, put
$I=K\cap D_R$ and $J=K\cap\partial D_R$.
Write $|J|$ for the length of $J$, taken to be zero if $R=\infty$.
For every open ball $B\supset X_K$,
\[
\begin{aligned}
 B\setminus X_K\text{ admits a complete K\"ahler metric}
      &\iff I\text{ is polar},\\
 X_K\text{ is complete pluripolar in }\C^n
      &\iff I\text{ is polar and }|J|=0 .
\end{aligned}
\]
If $I$ is nonpolar, every closed cK-complement in $\C^n$ containing
$X_K$ contains $\overline{\Supp T}$.
In the excluded case $K=\overline{D_R}$ with $R<\infty$, both left-hand conditions hold.
\end{theorem}

Since $X_K$ is pluripolar, $B\setminus X_K$ is connected
(\cref{fact:pluripolar}).
We prove the theorem in \cref{subsec:full-fibres}.

\begin{proof}[Proof of \cref{thm:graph}]
Apply \cref{thm:main} with $R=1$, $X=g(\overline\Delta)$ and $T$ the
current of integration over $g(\Delta)$. The projection is injective
on $X$, so $X_K=g(K)$.
\end{proof}

For graphs, the polarity of $K\cap\Delta$ also follows from
\cref{lem:ball-complement,thm:q7-3}, applied to the map $g|_\Delta$ and
the set $g(K)$, since $g(\Delta)\subset g(K)$ only if $K=\overline\Delta$.

\emph{Least closed supersets.}
How much must one add to $X_K$ to obtain a closed cK-complement
or a closed complete pluripolar set?
We allow points outside $X$ and compare the two least sets under
inclusion with the ordinary pluripolar hull.
For a pluripolar set $H\subset\C^n$, its \emph{pluripolar hull} $H^*$
is the intersection of all sets $\{v=-\infty\}\supset H$ with
$v\not\equiv-\infty$ plurisubharmonic on $\C^n$.

\begin{corollary}\label{thm:hulls}
Under the hypotheses on $X$ and $T$ in \cref{thm:main}, suppose $X=\overline{\Supp T}$ in $\C^n$.
For every compact $K\subset\overline{D_R}$, including the full base when compact, let $I,J$ be as in that theorem.
The least closed cK-complement and the least closed complete pluripolar set containing $X_K$ exist in $\C^n$.
The table gives these two sets and the pluripolar hull.
\[
\begin{array}{lccc}
 \toprule
 \text{Condition}&\text{cK-complement}&\text{complete pluripolar}&(X_K)^*\\
 \midrule
 I\text{ polar},\ |J|=0       & X_K&X_K&X_K\\
 I\text{ polar},\ |J|>0       & X_K&X&X_{D_R}\cup X_J\\
 I\text{ nonpolar}           & X&X&X_{D_R}\cup X_J\\
 \bottomrule
\end{array}
\]
Each entry in the last column is itself of the form $\{v=-\infty\}$
with $v\not\equiv-\infty$ plurisubharmonic on $\C^n$.
\end{corollary}

The middle row gives three different sets whenever $J$ omits a
boundary point. In the last row with $R=\infty$, no compact enlargement
of $X_K$ can be a cK-complement.

\subsection{Localization along a complete pluripolar set}\label{subsec:localization}

We can compute the capacity in a ball using only neighborhoods of the part of $X$ in the ball.
We extend the potential with an arbitrarily small increase in oscillation.

\begin{lemma}\label{lem:pluripolar-gluing}
Let $F$ be a closed ball and $u\le0$ a plurisubharmonic function on a larger ball, smooth off its pole set and not identically $-\infty$.
Put $Y=F\cap\{u=-\infty\}$, let $s\ge0$ and suppose that $\Psi$ is smooth plurisubharmonic with $-s\le\Psi\le0$ on an open neighborhood $O$ of $Y$.
For every $\eta>0$ and all sufficiently large $M$, there is a smooth plurisubharmonic function $\Phi$ on a neighborhood of $F$ such that
\[
 \Phi=\Psi\ \text{near }Y,\qquad -s\le\Phi\le2\eta,\qquad
 \Phi\ge\eta+u/M .
\]
\end{lemma}

\begin{proof}
Take $M$ so large that $\lambda=\eta+u/M>\eta/2$ near the compact set $F\setminus O$.
On $O$ near $F$, take a regularized maximum of $\Psi,\lambda$.
Convolving the maximum on $\R^2$ with a smooth centered probability kernel of radius $\eta/4$ gives a smooth convex function, nondecreasing in each variable.
It lies between the maximum and the maximum plus $\eta/4$, and agrees with the larger entry for a gap of at least $\eta/2$.
Thus the function equals $\Psi$ near the poles and glues to $\lambda$ near $F\setminus O$.
The bounds follow.
\end{proof}

We use the smooth cutoff $g\colon\R\to[0,1]$ of \cref{lem:q7-23}, with $g=0$ on $(-\infty,\tfrac14]$, $g=1$ on $[\tfrac34,\infty)$ and $0\le g'\le3$.

\begin{proposition}\label{prop:localization}
Let $X$ be closed complete pluripolar in an open set $\Omega$, let $F\subset\Omega$ be a closed ball and put $Y=X\cap F$.
For disjoint compact sets $A\subset Y$ and $L\subset F$,
\[
                 C_\infty^F(A,L)=C_\infty^Y(A,L\cap Y).
\]
\end{proposition}

\begin{proof}
Restriction gives $\ge$.
Take an admissible pair $v,\Psi$ of size $s\ge0$ on $O\supset Y$ for the right side.
Choose a defining function $u$ of $X$ on a larger ball as in
\cref{rem:q7-10}, subtracting a constant on a slightly smaller ball to have $u\le0$.
Extend $\Psi$ by \cref{lem:pluripolar-gluing} for $0<\eta<1$.
Let $U$ be an open neighborhood of $L\cap Y$ in $O$ on which $v=0$.
Choose an open set $Y\subset V\Subset O$ with $\Phi=\Psi$ on $V$
and $\overline V\cap(L\setminus U)=\varnothing$.
This is possible since $L\setminus U$ is compact and disjoint from $Y$.

By \cref{rem:q7-10}, we can apply
\cref{lem:ck-cutoffs} to $X$. For $\delta>0$, choose $j$
so large that $1/j\le\delta$ and $b_j=0$ near $F\setminus V$.
This is possible since $F\setminus V$ is compact and disjoint from $X$.
Put $b=b_j$ and $\Theta=\Psi_j$.
Extending $bv$ by zero near $F\setminus V$ separates $A,L$ and gives
\[
 Q(bv)\le (1+\eta)\,dd^c\Phi
       +(1+\eta^{-1})\sup_{\overline V}|v|^2\,dd^c\Theta
 \quad\text{on } F .
\]
Subtracting the maximum of the resulting potential on $F$ gives a pair of size at most
$(1+\eta)(s+2\eta)+(1+\eta^{-1})\sup_{\overline V}|v|^2\delta$.
First let $\delta\to0$ and then $\eta\to0$.
\end{proof}

\begin{theorem}\label{thm:q7-29}
Let $\Omega\subset\C^n$ be an open set, $X\subset\Omega$ a closed complete pluripolar set, and $A\subset X$ a relatively closed subset.
Then $A$ is locally a cK-complement in $\Omega$ if and only if every point of $A$ has a closed ball neighborhood $\overline B\subset\Omega$ with the following property.
For every compact set $L\subset(X\cap\overline B)\setminus A$ and every $\varepsilon>0$, there are an open set $O\subset\C^n$ with $X\cap\overline B\subset O$, a function $v\in C^1(O)$ and a smooth plurisubharmonic function $\Psi$ on $O$ such that
\begin{enumerate}
\item\label{it:q7-29-v} $0\le v\le1$, $v=1$ near $A\cap\overline B$ and $v=0$ near $L$,
\item\label{it:q7-29-psi} $-\varepsilon\le\Psi\le0$ and $dd^c\Psi\ge dv\wedge d^cv$ on $O$.
\end{enumerate}
\end{theorem}

In this criterion, only compact sets $L$ inside $X$ have to be separated from $A$.

\begin{proof}
If $A$ is locally a cK-complement, then \cref{lem:q7-25} gives zero capacity on each such ball.
Restrict the pairs to $X\cap\overline B$, using the neighborhood convention after \cref{def:q7-16}.
Start with a pair of size at most $\varepsilon/9$ and replace
$v,\Psi$ by $g\circ v,9\Psi$ as in \cref{lem:q7-23}~\ref{it:rule-m}.
Conversely, the two conditions give zero capacity on $X\cap\overline B$ for every allowed plate.
By \cref{prop:localization}, this gives \cref{thm:q7-20}~\ref{it:cap-infty} for arbitrary compact second plates in $\overline B\setminus A$.
The set $A\subset X$ contains no component of $\Omega$.
\end{proof}

\subsection{Peak sets}\label{subsec:peak}

We verify the criterion of \cref{thm:q7-29} for sets on which plurisubharmonic functions defined near $X$ take almost their maximal value.

\begin{definition}\label{def:peak}
Let $\Omega\subset\C^n$ be open, and let $X\subset\Omega$ and $A\subset X$ be relatively closed in $\Omega$.
We say that $A$ is an \emph{approximate peak set} of $X$ for plurisubharmonic functions, or that $A$ \emph{peaks in} $X$, if every point of $A$ has a closed ball neighborhood $\overline B\subset\Omega$ with the following property.
For every compact set $L\subset(X\cap\overline B)\setminus A$ and every $\eta\in(0,1)$, there are an open set $O\subset\C^n$ with $X\cap\overline B\subset O$ and a smooth plurisubharmonic function $\varphi$ on $O$ with
\begin{equation}\label{eq:peak}
\varphi\le1\ \text{ on }O,\qquad\varphi\ge1-\eta\ \text{ near }A\cap\overline B,\qquad\varphi\le0\ \text{ near }L .
\end{equation}
\end{definition}

Here, ``near'' a set means on an open subset of $O$ that contains the set.
The set $O$ may depend on $L$ and $\eta$, and it need not contain $\overline B$.
The property passes to smaller closed balls about the same point.

\begin{lemma}\label{lem:q7-12}
Let $0<\delta<1$ and $0<\varepsilon<1/e$ with $1/\log(1/\varepsilon)\le\delta$.
There are $\varepsilon'\in(0,\varepsilon)$ and smooth functions $k,\kappa\colon\R\to[0,\infty)$ with the following properties.
The function $k$ is convex, $\kappa$ is nondecreasing, and $\kappa'=\sqrt{k''}$.
Moreover, $k=\kappa=0$ on $(-\infty,1-\varepsilon]$, $0\le k\le\delta$ on $(-\infty,1]$, and $\kappa\ge1$ on $[1-\varepsilon',\infty)$.

Consequently, if $\varphi\le1$ is a smooth plurisubharmonic function on an open set $O\subset\C^n$, then $k\circ\varphi$ is smooth and plurisubharmonic on $O$ with $0\le k\circ\varphi\le\delta$, and
\begin{equation}\label{eq:peak-energy}
d(\kappa\circ\varphi)\wedge d^c(\kappa\circ\varphi)\le dd^c(k\circ\varphi) .
\end{equation}
\end{lemma}

\begin{proof}
Since $\int_0^\varepsilon\frac{dy}{y\log(1/y)}=\infty$, there are $\varepsilon'\in(0,\varepsilon)$ and a smooth function $q_0\ge0$ with compact support in $(\varepsilon',\varepsilon)$ such that $q_0(y)\le(y\log(1/y))^{-1}$ and $\int q_0\,dy\ge1$.
Put $q=q_0^2$ and
\[
k(t)=\int(t-1+y)^+q(y)\,dy,\qquad\kappa(t)=\int_{-\infty}^tq_0(1-\tau)\,d\tau .
\]
Then $k''(t)=q(1-t)=\kappa'(t)^2$, and $k=\kappa=0$ for $t\le1-\varepsilon$.
For $t\ge1-\varepsilon'$, we have $\kappa(t)=\int q_0\,dy\ge1$.
For $t\le1$,
\[
0\le k(t)\le\int yq(y)\,dy\le\int_0^\varepsilon\frac{dy}{y\log^2(1/y)}=\frac1{\log(1/\varepsilon)}\le\delta .
\]

The function $k$ is convex and vanishes on a half-line to the left, so $k'\ge0$.
Since $dd^c\varphi\ge0$, we get
\[
dd^c(k\circ\varphi)=k'(\varphi)\,dd^c\varphi+k''(\varphi)\,d\varphi\wedge d^c\varphi\ge\kappa'(\varphi)^2\,d\varphi\wedge d^c\varphi ,
\]
which is \eqref{eq:peak-energy}.
\end{proof}

\begin{theorem}\label{thm:peak}
Let $\Omega\subset\C^n$ be open, $X\subset\Omega$ a closed complete pluripolar set, and $A\subset X$ a relatively closed set that peaks in $X$.
Then $A$ is locally a cK-complement in $\Omega$.
\end{theorem}

\begin{proof}
We verify the condition in \cref{thm:q7-29}.
Let $a\in A$, let $\overline B$ be the closed ball of \cref{def:peak}, and let $L\subset(X\cap\overline B)\setminus A$ be compact and $\varepsilon>0$.
Choose $\delta\in(0,1)$ with $9\delta\le\varepsilon$ and $\varepsilon_0\in(0,1/e)$ with $1/\log(1/\varepsilon_0)\le\delta$.
Let $\varepsilon_0'\in(0,\varepsilon_0)$, $k$ and $\kappa$ be given by \cref{lem:q7-12} for $\delta$ and $\varepsilon_0$.
Take $O$ and $\varphi$ as in \eqref{eq:peak} for $L$ and $\eta=\varepsilon_0'$, and put
\[
v=g\circ\kappa\circ\varphi\quad\text{and}\quad\Psi=9\,(k\circ\varphi-\delta)\qquad\text{on }O .
\]
Then $0\le v\le1$, $v=1$ where $\varphi\ge1-\varepsilon_0'$, hence near $A\cap\overline B$, and $v=0$ where $\varphi\le1-\varepsilon_0$, hence near $L$.
By \cref{lem:q7-12}, $\Psi$ is smooth and plurisubharmonic with $-\varepsilon\le-9\delta\le\Psi\le0$.
Since $0\le g'\le3$, \eqref{eq:peak-energy} gives
\[
dv\wedge d^cv\le9\,d(\kappa\circ\varphi)\wedge d^c(\kappa\circ\varphi)\le9\,dd^c(k\circ\varphi)=dd^c\Psi .
\]
\end{proof}

The scheme of the proof, a convex function of a peak function that is glued to a potential of the larger set, goes back to Diederich and Forn\ae ss \cite[Section~4]{DF84}.

\begin{corollary}\label{cor:max-set}
Let $\Omega\subset\C^n$ be open, $X\subset\Omega$ a closed complete pluripolar set, and $\rho$ a continuous real-valued plurisubharmonic function on an open neighborhood $W\subset\Omega$ of $X$ with $\rho\le0$ on $X$.
Then $A=X\cap\{\rho=0\}$ peaks in $X$, and it is locally a cK-complement in $\Omega$.
\end{corollary}

\begin{proof}
Let $a\in A$, and let $\overline B\subset\Omega$ be a closed ball about $a$.
The compact set $X\cap\overline B$ has a compact neighborhood $N\subset W$.
Let $L\subset(X\cap\overline B)\setminus A$ be compact and $\eta\in(0,1)$.
There is $c>0$ with $\rho\le-c$ on $L$.
Put $t=\eta c/8$.
By uniform continuity, choose a smooth plurisubharmonic mollification
$\rho_1$ near $N$ with $|\rho_1-\rho|<t$ on $N$.
Put
\[
O=\{x\in\interior N:\rho_1(x)<2t\}\quad\text{and}\quad\varphi=1+\frac{2(\rho_1-2t)}c .
\]
Since $\rho\le0$ on $X\cap\overline B$, we have $X\cap\overline B\subset O$.
On $O$, $\varphi<1$. On $A\cap\overline B$, we have
$\varphi>1-6t/c>1-\eta$. On $L$, $\rho_1<-c+t$ gives $\varphi<0$.
By continuity, \eqref{eq:peak} holds, so \cref{thm:peak} applies.
\end{proof}

The supporting lines of the unit disc give a single function that cuts out any prescribed compact part of the circle.

\begin{corollary}\label{cor:circle-part}
Let $\Omega\subset\C^n$ be open, $X\subset\Omega$ a closed complete pluripolar set, and $h$ a holomorphic function on an open neighborhood $W\subset\Omega$ of $X$ with $\lvert h\rvert\le1$ on $X$.
Then for every compact set $K\subset S^1$, the set $X\cap h^{-1}(K)$ peaks in $X$, and it is locally a cK-complement in $\Omega$.
\end{corollary}

\begin{proof}
For $K=\varnothing$, take the constant function $-1$ in \cref{cor:max-set}.
Otherwise, put
\[
 \rho(x)=\max_{\zeta\in K}\operatorname{Re}\bigl(\bar\zeta h(x)\bigr)-1,\qquad x\in W .
\]
This function is continuous and plurisubharmonic, as the maximum of a compact family of pluriharmonic functions that depend continuously on $\zeta$.
On $X$, we have $\rho\le0$, with equality precisely when $h(x)\in K$.
Now, apply \cref{cor:max-set}.
\end{proof}

\subsection{Closed graphs}\label{subsec:circle}

We apply these results to closed graphs over $\overline\Delta$ and obtain cK-complements that are not complete pluripolar.
Points of $\C^2$ are written $(z,w)$, and $\pi(z,w)=z$.
We consider functions $f$ that are holomorphic on $\Delta$ and smooth on $\overline\Delta$ and whose closed graph satisfies
\begin{equation}\label{eq:pluripolar-graph}
\Gamma:=\{(z,f(z)):z\in\overline\Delta\}=\{u=-\infty\}\quad\text{for some }u\in\PSH(\C^2),\ u\not\equiv-\infty .
\end{equation}
For a compact set $K\subset\overline\Delta$, we write $\Gamma_K=\Gamma\cap\pi^{-1}(K)$ for the graph of $f$ over $K$.

\begin{lemma}[Levenberg, Martin and Poletsky]\label{lem:q8-8}
There exists a function $f$ holomorphic on $\Delta$ and smooth on $\overline\Delta$ satisfying \eqref{eq:pluripolar-graph}.
\end{lemma}

This is \cite[Proposition~2.15(B) and Examples~2.17, pp.~524--526]{LMP}. For example, that
proposition with $\varphi\equiv1$ applies to
\[
 f(z)=\sum_{k\ge2}\Bigl[\Bigl(1-\frac1k\Bigr)z\Bigr]^{n(k)},\qquad n(k)=k^{2k} .
\]
Indeed, let $a_k=(1-1/k)^{n(k)}$. Then $n(k)/n(k+1)\le(k+1)^{-2}$ and
$\sum_kn(k)^{-1}\log a_k=\sum_k\log(1-1/k)=-\infty$. Since
$-1/(k-1)\le\log(1-1/k)\le-1/k$, we have
$e^{-n(k)/(k-1)}\le a_k\le e^{-k^{2k-1}}$. Hence $a_{k+1}\le a_k/2$ and
$\sum_{j>k+1}a_j\le a_{k+1}$. With $a_k^{1/n(k)}\to1$, these are the
remaining hypotheses. Moreover, $\sum_kn(k)^ma_k<\infty$ for every $m$, so
$f$ is smooth on $\overline\Delta$.
The exponents $k^k$ printed there grow too slowly for the proposition.
The lemma also follows from a construction of Demailly, Lempert and Shiffman
\cite[Proposition~4.6 and the remark on p.~355]{DLS94}.

\begin{corollary}\label{thm:q7-13}
Let $f$ be holomorphic on $\Delta$ and smooth on $\overline\Delta$ with \eqref{eq:pluripolar-graph}, and let $K\subset S^1$ be a nonempty compact set.
Then $\Gamma_K$ is locally a cK-complement in $\C^2$, and its complement in every open ball that contains it has a complete K\"ahler metric.
\end{corollary}

\begin{proof}
The first statement is \cref{cor:circle-part} with $\Omega=W=\C^2$, $X=\Gamma$ and $h(z,w)=z$.
The second follows from \cref{lem:gluing}, applied to the ball.
\end{proof}

\begin{example}\label{ex:zero-extension}
\Cref{prop:restriction} requires a current on the ambient space.
Take $\Gamma$ as in \cref{lem:q8-8} and let $A=\Gamma_{S^1}$, a cK-complement by \cref{thm:q7-13}.
Integration over $\Gamma_\Delta$ is a positive closed current of finite mass on $\C^2\setminus A$ by smoothness up to the circle.
Its extension by zero has nonzero boundary by Stokes' theorem.
Test against the pullback of $x\,dy$ for $z=x+iy$, multiplied by a compactly supported cutoff equal to one near $\Gamma$.
\end{example}

\subsection{Parts over compact base sets}\label{subsec:full-fibres}

We use the notation of \cref{subsec:projection}. Write $\sigma$ for normalized arc length on $S^1$.
For a compact $K\subset\overline{D_R}$, including the full base, $I$, $J$ and $|J|$ are as in \cref{thm:main}.

\Cref{lem:support-maximum} is a form of the maximum principle on the support of a positive closed current
\cite[Proposition~2.2]{DL03}. We include a direct proof for a plane base.

\begin{lemma}\label{lem:support-maximum}
Let $X$ be closed and proper over $\overline{D_R}$, let $T$ satisfy
\eqref{eq:normal-projection} and let $K,I,J$ be as in \cref{thm:main}.
If $u$ is plurisubharmonic near $X$, then
\[
 z\longmapsto M(z)=\max_{w\in(\Supp T)_z}u(z,w)
\]
is subharmonic or identically $-\infty$ on $D_R$. If $u=-\infty$ on
$X_K$ and either $I$ is nonpolar or $|J|>0$, then $u=-\infty$ on
$\Supp T$.
\end{lemma}
\begin{proof}
The fibers are nonempty by \cref{lem:slices}, and properness gives
upper semicontinuity. On a closed subdisc, take a continuous function $h$ harmonic inside and
majorizing $M$ on the boundary, and suppose that $u-h\circ\pi$ is positive
somewhere on the support inside. Subtract a small constant, truncate $u$
from below at $-N<\min h$, regularize it decreasingly and add a small
multiple of $|(z,w)|^2$. By compactness, this gives a smooth strictly
plurisubharmonic function $v$ near the support over the interior of the
disc that is negative near the boundary fibers and positive at our point.
Choose a smooth convex increasing function $\theta$ vanishing on
$(-\infty,0]$ with positive derivative on $(0,\infty)$.
Then $dd^c\theta(v)\wedge T$ is positive, nonzero near our point,
and has integral zero by closedness, a contradiction.
Indeed, one can multiply $\theta(v)$ by a compactly supported cutoff
identically one near the compact part of the support where $v\ge0$.
This proves harmonic comparison.

A nonpolar $I$ now gives $M\equiv-\infty$. For $|J|>0$, scale to
$R=1$ and subtract a constant so that $u\le0$ on $X$. For every $j$,
compactness and upper semicontinuity give $M(t\zeta)\le-j$ for
$\zeta\in J$ and all $t<1$ sufficiently near one.
The Poisson inequality on $D_t$ for $\max(M,-j)$ followed by
$t\uparrow1$ gives, for normalized length $\sigma$,
\[
 M(p)\le-j\int_J\frac{1-|p|^2}{|\zeta-p|^2}\,d\sigma(\zeta)
 \quad (p\in\Delta).
\]
Let $j\to\infty$.
\end{proof}

One construction gives both pole sets needed for the reverse inclusions.
Nilsson \cite[Theorem~3.2 and proof, pp.~6--8]{Ni26} used sums of
harmonic measures composed with peak functions to study boundary
pluripolarity. Here, the extension step gives poles in an ambient open set.

\begin{lemma}\label{lem:boundary-poles}
Let $X\subset\overline\Delta\times\C^{n-1}$ be compact and complete
pluripolar in $\C^n$.
For any compact $S\subset S^1$, the set $X_{\Delta\cup S}$ is the pole set of a global plurisubharmonic function.
If $\sigma(S)=0$, the same holds for $X_S$.
\end{lemma}

\begin{proof}
Choose continuous functions $0\le g_j\le1$ on $S^1$, equal to one on $S$ and supported within distance $1/j$ of $S$.
If $\sigma(S)=0$, choose the supports also of normalized length at most $2^{-j}$.
Let $h_j$ be the Poisson integrals of $g_j$ and choose $0<t_j<1$ so close to one that
\[
  1-t_j^{2j}\le 2^{-j},\qquad
  \sup_{|\zeta|=1}|h_j(t_j\zeta)-g_j(\zeta)|\le 2^{-j}.
\]
On $|z|<1/t_j$, use the smooth plurisubharmonic functions
\[
 \Psi_j(z,w)=-h_j(t_jz)+\begin{cases}
       |t_jz|^{2j}-1 &\text{for }X_{\Delta\cup S},\\
       0 &\text{for }X_S\text{ when }\sigma(S)=0.
 \end{cases}
\]
They lie between $-2$ and zero. On the boundary fibers of $X$, the series $\sum_j\Psi_j$ diverges to $-\infty$ exactly over $S$ in both cases.
At every interior point, the extra term in the first case tends to $-1$.
In the second case, $h_j(t_jz)=O_z(2^{-j})$ there, by the bound for the Poisson kernel.

Take a closed ball $F$ containing $X$ in its interior.
By \cref{rem:q7-10}, we can choose a
plurisubharmonic defining function $u\le0$ on a larger ball, smooth off $X$.
Apply \cref{lem:pluripolar-gluing} to $\Psi_j$ with $\eta_j=2^{-j}$ and $M_j\ge2^j$.
On $\mathring F$, the sum $v=\sum_j(\Phi_j-2\eta_j)$ is a decreasing limit.
On $X$, it agrees with $\sum_j\Psi_j$ up to an additive constant, and off $X$ it is bounded below by $\sum_j(u/M_j-\eta_j)$.
Thus $v$ is plurisubharmonic and locally bounded off $X$.
To globalize, take concentric balls $X\subset B_1\Subset B_2\Subset\mathring F$.
Near $\overline{B_2}\setminus B_1$, the function $v$ is bounded, and we glue it
by a maximum to a quadratic function $a|x-x_0|^2-b$, $a>0$, that is smaller than $v$ near
$\partial B_1$ and larger than $v$ near $\partial B_2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Put $S=R^{-1}J$ for $R<\infty$ and $S=\varnothing$ for $R=\infty$.
The set $X_K$ is compact and pluripolar, so \cref{lem:ball-complement} applies.
For the full base, the assertions follow from $X_K=X$ and \cref{rem:q7-10}.
Assume henceforth that $K$ is proper.

\emph{Enlargements and the metric.}
Suppose $I$ is nonpolar. Every closed cK-complement containing $X_K$
contains $\overline{\Supp T}$ by \cref{thm:slice-mass}.
If $X_K$ were a cK-complement, then $\Supp T\subset X_K$. By \cref{lem:slices},
every interior fiber meets the support, so $D_R\subset K$, although $K$ is closed and proper.

Conversely, suppose $K\cap D_R$ is polar.
Take $r_j\uparrow R$ with $0<r_j<R$. Write
\[
       X_K=X_{K\setminus D_R}\cup\bigcup_{j\ge1}X_{K_j},
       \qquad K_j=K\cap\overline{D_{r_j}} .
\]
Each $X_{K_j}$ is complete pluripolar.
Indeed, take the maximum of a local defining function of $X$ and the pullback of a subharmonic function with pole set $K_j$ given by Evans' theorem in \cref{subsec:wermer-classification}
(use zero if $K_j$ is empty).
For finite $R$, the boundary part is locally a cK-complement by \cref{cor:circle-part} applied to $h(z,w)=z/R$ and $S$.
The union is compact, so \cref{cor:q7-24}~\ref{it:op-union} proves the claim.

\emph{Complete pluripolarity.}
If $X_K$ is complete pluripolar, then it is a cK-complement, so $I$ is polar.
If $|J|>0$, apply \cref{lem:support-maximum} to a global defining function of $X_K$ given by \cite[Corollary~1]{Co90}.
This again implies $\Supp T\subset X_K$, a contradiction.

Conversely, suppose $I$ is polar and $|J|=0$.
The interior pieces $X_{K_j}$ above are complete pluripolar.
So is the boundary part, by \cref{lem:boundary-poles} after rescaling when $R<\infty$.

Finally, a compact union $A=\bigcup_j A_j$ of compact complete pluripolar sets is complete pluripolar.
On a ball containing $A$, choose negative plurisubharmonic defining functions $f_j$ smooth off $A_j$ by \cite[Corollary~1]{Co90} on a larger ball.
Take $c_j>0$ so small that $|c_jf_j|\le2^{-j}$ on the $j$th member of an increasing compact exhaustion of the ball minus $A$.
Then $\sum_j c_j f_j$ has exactly the prescribed poles.
Apply this observation to the decomposition above, including the boundary part when present.
\end{proof}

\subsection{Three ways of enlarging the removed set}\label{subsec:hulls}

The pluripolar hull of $X_K$ need not contain the boundary fibers over
$\partial D_R\setminus J$.

\begin{proof}[Proof of \cref{thm:hulls}]
For the first column, apply \cref{thm:slice-mass,thm:main}.
Both $X$ and, in the first row, $X_K$ are closed complete pluripolar sets, hence global pole sets by \cite[Corollary~1]{Co90}.
This proves the first row.

In the last two rows, \cref{lem:support-maximum} forces the hull to contain $X_{D_R}\cup X_J$, since $\Supp T=X_{D_R}$ by relative closedness.
Every closed complete pluripolar superset must therefore contain $X$.
For $R=\infty$, this also settles the last column.
For finite $R$, the reverse inclusion follows from \cref{lem:boundary-poles} after rescaling.
\end{proof}

For the exclusion of the remaining boundary fibers, one can also apply
\cite[Theorem~4.6]{EW04} to $(1+\bar\zeta z)/2$ after rescaling to $R=1$, for each $\zeta\in S^1\setminus J$.
The map takes $X_K$ into $\Delta$ and the hull into $\overline\Delta$, so it takes the hull into $\Delta$.

\begin{example}\label{ex:extra}
Adjoin to $\Gamma$ of \cref{ex:zero-extension} one point outside it over zero.
The resulting $X$ is closed complete pluripolar (add two defining
functions) and still carries the graph current. For $K$ the circle of
radius $1/2$, the closed complete pluripolar superset $\Gamma$ of
$X_K$ omits the added point. Also, taking two disjoint vertical
translates of $\Gamma$ and averaging their currents gives full
support, but choosing only one sheet over $K$ cannot force both
sheets, since the selected graph itself is a closed complete pluripolar superset.
\end{example}

\begin{corollary}\label{cor:main-examples}
The following examples satisfy the full support condition of \cref{thm:hulls}.
\begin{enumerate}
\item\label{it:examples-graph} Let $n\ge2$, and let $f\colon\overline\Delta\to\C^{n-1}$ be continuous and holomorphic on $\Delta$ such that the closed graph $\Gamma=\{(z,f(z)):z\in\overline\Delta\}$ is complete pluripolar in $\C^n$. Then \cref{thm:main,thm:hulls} apply to $X=\Gamma$ with $R=1$.
\item\label{it:examples-wermer} Let $E\subset\C^2$ be the set of \cite[Theorem~1]{HST}. Then \cref{thm:main,thm:hulls} apply to $X=E$ with $R=\infty$.
\end{enumerate}
\end{corollary}

\begin{proof}
\ref{it:examples-graph} The set $\Gamma$ is compact, and $\pi(\Gamma)=\overline\Delta$.
Integration over the open graph gives \eqref{eq:normal-projection}, and the graph is its support closure by continuity.

\ref{it:examples-wermer} The set $E$ is closed complete pluripolar by \ref{it:H2} and \ref{it:H3}, and its parts over compact sets are compact by \cref{lem:fibres}.
Use the normalized current $T_E$ constructed in the proof of \cref{thm:wermer-classification}.
\end{proof}

\emph{One arc on two sets.}
We compare the parts over one closed arc $K\subset S^1$ of positive
length on the graph $\Gamma$ of the function $f$ of \cref{lem:q8-8} and on the set $E$ (\cref{fig:arc}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
  \draw (0,0) ellipse (1.7 and 0.42);
  \draw[line width=2.2pt] ({1.7*cos(-60)},{0.42*sin(-60)}) arc[start angle=-60,end angle=40,x radius=1.7,y radius=0.42];
  \fill[black!12] (0,2.1) ellipse (1.7 and 0.42);
  \draw (0,2.1) ellipse (1.7 and 0.42);
  \draw[line width=2.2pt] ({1.7*cos(-60)},{2.1+0.42*sin(-60)}) arc[start angle=-60,end angle=40,x radius=1.7,y radius=0.42];
  \draw[densely dotted] ({1.7*cos(-60)},{0.42*sin(-60)}) -- ({1.7*cos(-60)},{2.1+0.42*sin(-60)});
  \draw[densely dotted] ({1.7*cos(40)},{0.42*sin(40)}) -- ({1.7*cos(40)},{2.1+0.42*sin(40)});
  \node[left] at (-1.75,0) {$\overline\Delta$};
  \node[left] at (-1.75,2.1) {$\Gamma$};
  \node[right] at (1.75,0) {$K$};
  \node[right] at (1.75,2.1) {$\Gamma_K$};
  \begin{scope}[shift={(6.6,0)}]
    \foreach \y in {1.6,2.75} {
      \fill[black!12] (-2.3,\y-0.48) -- (1.9,\y-0.48) -- (2.5,\y+0.48) -- (-1.7,\y+0.48) -- cycle;
      \draw[densely dashed] (0,\y) ellipse (1.3 and 0.32);
      \draw[line width=2.2pt] ({1.3*cos(-60)},{\y+0.32*sin(-60)}) arc[start angle=-60,end angle=40,x radius=1.3,y radius=0.32];
    }
    \draw (0,0) ellipse (1.3 and 0.32);
    \draw[line width=2.2pt] ({1.3*cos(-60)},{0.32*sin(-60)}) arc[start angle=-60,end angle=40,x radius=1.3,y radius=0.32];
    \draw (-2.3,-0.48) -- (1.9,-0.48) -- (2.5,0.48) -- (-1.7,0.48) -- cycle;
    \node[right] at (2.5,0) {$\C$};
    \node[right] at (1.25,0) {$K$};
    \node[right] at (2.5,2.17) {$E_\nu$};
  \end{scope}
\end{tikzpicture}
\caption{The parts over an arc $K$ of the unit circle (schematic).
Left: $\Gamma_K$ lies on the boundary of the graph.
Right: two sheets of a curve $E_\nu$ near $E$, which continue across the circle on both sides of the arc.}
\label{fig:arc}
\end{figure}

The same arc lies on the boundary of one base and in the interior of
the other.

\begin{corollary}\label{cor:arc}
Let $E\subset\C^2$ be the set of \cite[Theorem~1]{HST}, let $\Gamma$ be the closed graph of a function $f$ that is holomorphic on $\Delta$ and smooth on $\overline\Delta$ with \eqref{eq:pluripolar-graph}, and let $K\subset S^1$ be a closed arc of positive length.
Let $B\subset\C^2$ be an open ball that contains $E\cap\pi^{-1}(K)$ and $\Gamma\cap\pi^{-1}(K)$.
\begin{enumerate}
\item\label{it:arc-pluripolar} Neither $E\cap\pi^{-1}(K)$ nor $\Gamma\cap\pi^{-1}(K)$ is complete pluripolar in $\C^2$.
\item\label{it:arc-discs} For every nonconstant holomorphic map $F\colon\Delta\to\C^2$, the preimages of $E\cap\pi^{-1}(K)$ and $\Gamma\cap\pi^{-1}(K)$ under $F$ are polar.
\item\label{it:arc-metric} The domain $B\setminus(\Gamma\cap\pi^{-1}(K))$ has a complete K\"ahler metric, and the domain $B\setminus(E\cap\pi^{-1}(K))$ has none.
\end{enumerate}
\end{corollary}

\begin{proof}
\ref{it:arc-metric} Apply \cref{thm:graph} to $\Gamma$, where $K\cap\Delta=\varnothing$, and
\cref{thm:wermer-classification} with $H=E_K$ to the nonpolar set $K$.

\ref{it:arc-pluripolar} Apply the second equivalence of \cref{thm:main}. The arc has positive length on the boundary of $\Delta$ and is nonpolar in the plane.

\ref{it:arc-discs} Apply \cref{thm:q7-32} to $E_K$.
For $\Gamma_K$, use \cref{thm:q7-13,thm:q7-3}. A disc in $\Gamma_K$ is constant since its first coordinate takes values in the circle.
\end{proof}
\section{Uniform energy and the boundary rate}\label{sec:rate-applications}

We compare separators chosen disc by disc, also under a bound on the
disc area, with one separator for all discs (\cref{cor:q7-45}). We also
compute how the energy of the latter decays as the interior part approaches the boundary.

\subsection{One disc and all discs}\label{subsec:one-disc}

For disjoint compact sets $A,L\subset\overline B$, put
\[
 p_B(A,L)=\sup_h\inf_v H_v(h),\qquad
 q_B(A,L)=\inf_v\sup_h H_v(h),
 \qquad h\in\mathcal A_B,\quad v\in\mathcal V(A,L).
\]
By \cref{cor:q7-45}~\ref{it:ends-balls},
\begin{equation}\label{eq:uniform-capacity}
                     q_B(A,L)=C_\infty^{\overline B}(A,L).
\end{equation}
We write $q_{B,M}(A,L)$ for $q_B(A,L)$ with the supremum restricted
to discs of area $\int_\Delta h^*\beta=2\int_\Delta |h'|^2\,dA\le M$,
counted with multiplicity.

\begin{lemma}\label{lem:bounded-area}
Let $X$ be closed complete pluripolar on a neighborhood of $\overline B$ and contain no nonconstant analytic disc.
If $A\subset X\cap\overline B$ and $L\subset\overline B\setminus A$ are compact, then
\[
                     p_B(A,L)=q_{B,M}(A,L)=0\quad(0<M<\infty).
\]
\end{lemma}

\begin{proof}
Fix a separator $v$. By \cref{lem:ck-cutoffs,lem:q7-41}, as in the proof of \cref{prop:localization}, there are $C^1$ cutoffs $0\le b_j\le1$ equal to one near $Y=X\cap\overline B$, zero where the distance to $X$ is at least $1/j$ and with $E_B(b_j)\le1/j$.
Then $b_jv$ still separates $A,L$. In the product rule on any disc, the term $(v\circ h)\nabla(b_j\circ h)$ tends to zero in the weighted $L^2$ norm of \eqref{eq:discs-green-energy}, uniformly in $h$.

For the other term, take any sequence $h_j$ of area at most $M$.
After passage to a subsequence the maps converge locally uniformly to $h\colon\Delta\to\overline B$, with convergence of derivatives.
If $h$ is constant, the derivatives tend to zero.
Otherwise, $h^{-1}(X)$ is polar, by composition with a defining function on a slightly larger ball (\cref{rem:q7-10}) and the disc hypothesis.
Off that polar set $b_j\circ h_j$ eventually vanishes pointwise.
Thus $(b_j\circ h_j)\nabla(v\circ h_j)$ tends to zero in the weighted norm on $D_t$ for every $t<1$, by dominated convergence.
On $\Delta\setminus D_t$, its squared norm is at most $C_v M\log(1/t)$, where $C_v$ depends only on $v$.
Letting $t\uparrow1$ proves uniform convergence over the area class by contradiction.
Every fixed disc belongs to such a class.
\end{proof}

\begin{theorem}\label{thm:exact-disc}
Let $X$ satisfy \cref{thm:main} with $R=1$ and let $B$ be any open ball containing $X$.
For disjoint compact $K,L\subset\overline\Delta$,
\[
                  q_B(X_K,X_L)=C_\infty^{\overline\Delta}(K,L).
\]
If $X$ contains no nonconstant analytic disc, then $p_B(X_K,X_L)=q_{B,M}(X_K,X_L)=0$ for every $0<M<\infty$.
\end{theorem}

\begin{proof}
By \eqref{eq:uniform-capacity} and \cref{prop:localization}, the left side is $C_\infty^X(X_K,X_L)$.
Apply \cref{thm:base-projection,lem:bounded-area}.
\end{proof}

\subsection{A sharp boundary rate}\label{subsec:rate}

We move a compact subset of the unit circle radially toward the
boundary from inside the disc. Its length affects the lower bound
at a fixed radius but disappears from the leading term.

\begin{theorem}\label{thm:boundary-rate}
Let $X,B$ be as in \cref{thm:exact-disc}, let $0<a<1$, and let $S\subset S^1$ be compact with $\sigma(S)>0$.
For $a<r\le1$ set $A_r=X_{rS}$, $L=X_{\overline{D_a}}$ and $q(r)=q_B(A_r,L)$.
None of the $A_r$ is complete pluripolar.
The complement $B\setminus A_r$ is complete K\"ahler exactly at $r=1$.
We have $q(1)=0$ and for $a<r<1$,
\begin{equation}\label{eq:radial-bound}
 \sigma(S)C_a(r)\le q(r)\le C_a(r),\qquad
 C_a(r)=\left[\log\frac{\log(1/a)}{\log(1/r)}\right]^{-1}.
\end{equation}
There is equality throughout \eqref{eq:radial-bound} for $S=S^1$.
For every compact $S\subset S^1$ of positive length,
\begin{equation}\label{eq:radial-limit}
                 \lim_{r\uparrow1} q(r)\log\frac1{1-r}=1 .
\end{equation}
\end{theorem}

\begin{proof}
The logarithmic kernel is integrable in absolute value on a circle against length measure.
Hence the normalized restriction of length to $rS$ has finite logarithmic energy, so $rS$ is nonpolar \cite[Definition~3.2.2 and Theorem~3.5.1]{Ra}.
The assertions about $A_r$ follow from \cref{thm:main}.
By \cref{lem:ball-complement}, $A_1$ is a cK-complement.
Thus $q(1)=0$ by \cref{lem:q7-25} and \eqref{eq:uniform-capacity}.
By \cref{thm:exact-disc}, we can work entirely on the closed unit disc.

\emph{Upper bound.}
Take $g\ge0$ smooth with compact support in $(a,r)$ and $\int_a^r g(t)\,dt=1$.
Use a radial separator $v(z)=\int_0^{|z|}g(t)\,dt$ and the radial potential $\Psi(z)=\psi(|z|)$ with
\[
 \psi(1)=0,\qquad \psi'(t)=t^{-1}\int_0^t xg(x)^2\,dx .
\]
Then $dd^c\Psi=dv\wedge d^cv$, and by changing the order of integration,
\[
             -\psi(0)=\int_a^r t\log(1/t)\,g(t)^2\,dt .
\]
Cut off $1/(t\log(1/t))$ smoothly near the two endpoints and normalize the integral to one.
The resulting values of $-\psi(0)$ tend to $1/\int_a^r [t\log(1/t)]^{-1}dt=C_a(r)$.

\emph{Lower bound.}
For $p\in\Delta$ and $\zeta\in S^1$, write
\[
 G_p(z)=\log\left|\frac{1-\bar p z}{z-p}\right|,\qquad
 I_p(r,\zeta)=\int_a^r\frac{dt}{tG_p(t\zeta)}
\]
with $1/G_p(p)=0$.
For every admissible base pair $v,\Psi$ of size $s$, Green's identity and the Cauchy--Schwarz inequality give
\begin{equation}\label{eq:ray-bound}
 s\ge\frac1{2\pi}\int_\Delta G_p(z)|\nabla v(z)|^2\,dA(z)
 \ge\int_S\frac{d\sigma(\zeta)}{I_p(r,\zeta)} .
\end{equation}
Indeed, we may discard the angular derivatives and integrate along each segment $[a,r]\zeta$ on which $v$ changes by one.
The choice $p=0$ proves the lower bound in \eqref{eq:radial-bound}.

\emph{The leading coefficient.}
For fixed $p\in\Delta$, let $P_p(\zeta)=(1-|p|^2)/|\zeta-p|^2$ be
the Poisson kernel on $S^1$. The identity
\[
 G_p(t\zeta)=\tfrac12\log\left(1+
            \frac{(1-|p|^2)(1-t^2)}{|t\zeta-p|^2}\right)
\]
gives $G_p(t\zeta)=(1-t)P_p(\zeta)+O_p((1-t)^2)$ uniformly on $S^1$.
Thus
\[
 I_p(r,\zeta)=P_p(\zeta)^{-1}\log\frac1{1-r}+O_{p,a}(1)
\]
uniformly, since $1/G_p$ is bounded on compact subdiscs.
First take the infimum over the pairs in \eqref{eq:ray-bound} and then let $r\uparrow1$.
This gives
\[
 \liminf_{r\uparrow1}q(r)\log\frac1{1-r}\ge\int_S P_p\,d\sigma .
\]
Now, let $p$ tend radially to a density point of $S$.
The right side tends to one by Fatou's theorem.
The upper bound has the same leading coefficient since $\log(1/r)\sim1-r$.
\end{proof}

\begin{corollary}\label{cor:fixed}
There is a compact complete pluripolar set $X\subset\C^3$
satisfying the hypotheses of \cref{thm:hulls} with $R=1$ and
containing no nonconstant analytic disc.
For every ball $B\supset X$ and every choice of $a,S$ as in
\cref{thm:boundary-rate}, the sets $A_r,L$ in that theorem satisfy
$p_B(A_r,L)=q_{B,M}(A_r,L)=0$ for all $a<r\le1$ and all $0<M<\infty$.
\end{corollary}

\begin{proof}
For the Wermer type set $E$ of \cref{sec:wermer} and the function $f$ of \cref{lem:q8-8}, put
\[
 X=\{(z,w,f(z)):(z,w)\in E,\ |z|\le1\}.
\]
It is compact by \cref{lem:fibres} and is the intersection of the inverse images of $E$ and the closed graph of $f$ under two coordinate projections.
The maximum of the pulled-back defining functions gives complete pluripolarity.
A disc in $X$ projects to a constant in $E$ by \ref{it:H3}, so it is constant.
On the open cylinder over $\Delta$, the embedding $(z,w)\mapsto(z,w,f(z))$ is holomorphic and proper.
Push forward the restriction of $T_E$ from the proof of \cref{thm:wermer-classification} to this cylinder.
The resulting positive closed current has projection $[\Delta]$ and support $X_\Delta$.
Every point of $X$ over the circle is a limit of points of $X_\Delta$.
Indeed, for $z_k\to z$ with $|z_k|<1$, choose the roots in \cref{lem:fibres}
so that each converges to the prescribed root.
The tails are uniformly small and $f$ is continuous.
Apply \cref{thm:hulls,thm:exact-disc,thm:boundary-rate}.
\end{proof}

\subsection{An interior plate in the Wermer type set}\label{subsec:interior-plate}

The projection argument also gives lower bounds when only part of the ambient set is in the ball.
Put $A_*=E_{\overline\Delta}$.
The larger set $E_{\overline{D_2}}$, which we use in \cref{prop:one-disc-all-discs}, is not complete pluripolar by \cref{thm:main} with $R=\infty$. So \cref{prop:localization} does not apply to it, and we use only restriction and projection.

\begin{proposition}\label{prop:one-disc-all-discs}
Let $E\subset\C^2$ be the Wermer type set and $B\subset\C^2$ an open ball.
\begin{enumerate}
\item\label{it:one-disc} For compact $L\subset\overline B\setminus A_*$, we have
$p_B(A_*\cap\overline B,L)=q_{B,M}(A_*\cap\overline B,L)=0$ for every finite $M>0$.
\item\label{it:all-discs} Let $B$ contain $E_{\overline{D_2}}$ and put $L=E\cap\{\tfrac54\le |z|\le2\}$. Then
\[
 q_B(A_*,L)\ge\left[\log\frac{\log2}{\log(8/5)}\right]^{-1}>0 .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:one-disc} Apply \cref{lem:bounded-area} with $X=E$.

\ref{it:all-discs} Let $J=\{5/4\le |z|\le2\}$.
For any compact $K\subset\overline\Delta$, restriction to $E_{\overline{D_2}}$ and \cref{thm:base-projection} give
\begin{equation}\label{eq:wermer-lower}
 q_B(E_K,L)\ge C_\infty^{E_{\overline{D_2}}}(E_K,L)
             = C_\infty^{\overline{D_2}}(K,J).
\end{equation}
For $K=\overline\Delta$, scale $D_2$ to $\Delta$ and interchange the plates by $v\mapsto1-v$.
The radial calculation of \cref{thm:boundary-rate} with $a=1/2$, $r=5/8$ gives the asserted lower bound.
Indeed, the lower estimate uses only the circle of radius $5/8$.
\end{proof}

\begin{corollary}\label{cor:arc-energy}
Let $B,L$ be as in \cref{prop:one-disc-all-discs}~\ref{it:all-discs}.
For compact $K\subset\overline\Delta$ and $0<M<\infty$,
\[
 p_B(E_K,L)=q_{B,M}(E_K,L)=0,\qquad
 q_B(E_K,L)\ge\frac{\log(8/5)}{2\pi}\operatorname{cap}(K,D_{5/4}).
\]
The uniform energy $q_B(E_K,L)$ vanishes exactly when $K$ is polar.
If $K\subset S^1$ and $B$ also contains the closed graph $\Gamma$ of \cref{cor:arc}, all three energies vanish for $\Gamma_K$ and the same $L$.
\end{corollary}

\begin{proof}
Since $E_K\subset A_*$, the vanishing of $p_B(E_K,L)$ and $q_{B,M}(E_K,L)$
follows from \cref{prop:one-disc-all-discs}~\ref{it:one-disc}.
For pairs on $\overline{D_2}$ separating $K,J$, apply Green's identity at zero as in \eqref{eq:ray-bound}.
The weight $\log(2/|z|)$ is at least $\log(8/5)$ on $D_{5/4}$ and the separator vanishes on $\partial D_{5/4}$.
This gives the estimate by \eqref{eq:wermer-lower} and the definition of $\operatorname{cap}$.
For nonpolar $K$, the bound is positive by \cref{lem:base-capacity}.
For polar $K$, the set $E_K$ is locally a cK-complement by \cref{thm:main}, as is $\Gamma_K$ for $K\subset S^1$.
In both cases \cref{lem:q7-25} and \eqref{eq:uniform-capacity} give zero uniform energy.
\end{proof}
\section{A circle and an open question}\label{sec:questions}

In dimension one, every cK-complement is locally contained in a closed complete
pluripolar set. Indeed, it is polar by \cref{thm:q7-8,lem:q7-7}, and compact polar sets
are complete pluripolar by Evans' theorem in \cref{subsec:wermer-classification}.
This fails in every dimension $n\ge2$.

\begin{theorem}\label{thm:circle}
For every $n\ge2$ there are a smoothly embedded circle $\Gamma\subset\C^n$ and
a point $p\in\Gamma$ with the following properties.
\begin{enumerate}
\item\label{it:circle-metric}
For every compact set $A\subset\Gamma$ and every open ball $B\supset A$, the
set $B\setminus A$ is connected and admits a complete K\"ahler metric.
\item\label{it:circle-point}
If $\Omega\subset\C^n$ is open, then no neighborhood of $p$ in $\Gamma$ lies
in a relatively closed complete pluripolar subset of $\Omega$.
\end{enumerate}
\end{theorem}

The point is that both properties hold together. A smooth curve that is
not pluripolar, as constructed by Diederich and Forn\ae ss \cite{DF82d},
has a point with property \ref{it:circle-point}, but
\ref{it:circle-metric} fails for it.

We obtain $\Gamma$ by an explicit perturbation of a circle $g(\partial\Delta)$
that is flat at $p$. It leaves the arcs away from $p$ removable, but the
corresponding perturbation of $g(\Delta)$ oscillates near $p$ and accumulates on tori.

\subsection{Construction of the circle}\label{subsec:explicit-circle}

Let $f$ be as in \cref{lem:q8-8}, and put $g(z)=(z,f(z),0,\ldots,0)\in\C^n$ for
$z\in\overline\Delta$. The set $X_0=g(\overline\Delta)$ is complete pluripolar in $\C^n$. Indeed, take the
maximum of a defining function of the graph of $f$ and $\log|x_j|$, $3\le j\le n$.
Choose $\alpha_1,\ldots,\alpha_n>0$ linearly independent over $\mathbb Q$. For
$z\in\overline\Delta\setminus\{1\}$ put
\[
 \zeta(z)=\frac{1+z}{1-z},\qquad
 e(z)=\bigl(e^{\alpha_1\zeta(z)^2},\ldots,e^{\alpha_n\zeta(z)^2}\bigr).
\]
The function $\zeta$ maps $\Delta$ onto the right half-plane. On the circle,
$\zeta(e^{i\theta})=i\cot(\theta/2)$, so the components of $e$ are
$e^{-\alpha_k\cot^2(\theta/2)}$. They extend by zero to smooth functions on
$\partial\Delta$ that vanish to infinite order at $1$.
For $\delta>0$ define
\[
 \Phi=g+\delta e\quad\text{on }\overline\Delta\setminus\{1\},\qquad
 \Phi(1)=p:=g(1),\qquad \Gamma=\Phi(\partial\Delta).
\]
Fix $\delta$ so small that $\Phi|_{\partial\Delta}$ is a smooth embedding and
$\delta|e_1'|<1$ on $\partial\Delta\setminus\{1\}$, where $e_1$ is the first component
of $e$. This is possible because $g|_{\partial\Delta}$ is an
embedding and the complex derivative $e_1'$ is bounded on $\partial\Delta\setminus\{1\}$.

\begin{proof}[Proof of \cref{thm:circle}]
\ref{it:circle-metric} Put $F(x)=x+\delta e(x_1)$ for $x_1\ne1$. Then $\Phi=F\circ g$ on
$\overline\Delta\setminus\{1\}$, and the Jacobian determinant $1+\delta e_1'(x_1)$ of $F$ is
not zero for $x_1\in\partial\Delta\setminus\{1\}$.
So $\partial\Delta\setminus\{1\}$ is a countable union of closed arcs $J_m$ such that $F$ is
biholomorphic from a neighborhood of $g(J_m)$ onto an open set.
Let $A\subset\Gamma$ be compact and put $K_m=\{z\in J_m:\Phi(z)\in A\}$.
By \cref{cor:circle-part} with $X=X_0$ and $h(x)=x_1$, the set $g(K_m)$ is a
cK-complement. By \cref{cor:q7-24}~\ref{it:op-preimage}, applied to the inverse of $F$
near $g(J_m)$, so is $\Phi(K_m)$. Since
\[
 A=(A\cap\{p\})\cup\bigcup_m\Phi(K_m)
\]
is closed, it is a cK-complement by \cref{cor:q7-24}~\ref{it:op-union}.
It is pluripolar by \cref{thm:q7-8,lem:q7-7}. So \cref{lem:ball-complement} gives
\ref{it:circle-metric}.

\ref{it:circle-point} Suppose that a neighborhood of $p$ in $\Gamma$ lies in a
relatively closed complete pluripolar set $X\subset\Omega$. Choose $r>0$ such that the
ball $U$ of radius $r$ about $p$ lies in $\Omega$, $\Gamma\cap U\subset X$ and
$X\cap U=\{u=-\infty\}$ for a plurisubharmonic function $u\not\equiv-\infty$ on $U$.
We show that $X\cap U$ contains a torus.

Use $\zeta=x+iy$ as a coordinate on $\Delta$. Here $z\to1$ means $\zeta\to\infty$, and
$|e^{\alpha_k\zeta^2}|=e^{\alpha_k(x^2-y^2)}$. Choose $R>0$ and $c<0$ such that
\[
 |g(z)-p|<\tfrac r2\quad\text{for }|\zeta|>R,\qquad
 \delta\Bigl(\sum_ke^{2\alpha_kc}\Bigr)^{1/2}<\tfrac r2 ,
\]
and put $W=\{x>0,\ y>0,\ x^2-y^2<c,\ |\zeta|>R\}$. This set is connected, and
$\Phi(W)\subset U$. Its boundary contains the points $iy$ with $y>y_0:=\max(R,\sqrt{-c})$.
There $\Phi$ is continuous up to the boundary with values in $\Gamma\cap U$,
where $u=-\infty$.

Let $H\subset W$ be a half-disc whose diameter $I$ is in $\{iy:y>y_0\}$ and such that
$\Phi(\overline H)\subset U$. The function $v=u\circ\Phi$ has an upper bound $C$ on $H$ and
tends to $-\infty$ at $I$. Let $\omega>0$ be the harmonic measure of $I$ in $H$.
The maximum principle gives $v\le C-t\omega$ on $H$ for every $t>0$, so $v=-\infty$ on $H$.
Hence $v\equiv-\infty$ on the connected set $W$, that is, $\Phi(W)\subset X$
(compare \cite[Proposition~2.18]{LMP}).

Fix $s<c$ and $\varphi_1,\ldots,\varphi_n\in\R$. By Kronecker's theorem there are
$\tau_j\to\infty$ with $\alpha_k\tau_j\to\varphi_k$ modulo $2\pi$ for every $k$.
Let $\zeta_j$ be the square root of $s+i\tau_j$ in the first quadrant. For large $j$ it lies
in $W$, and the images under $\Phi$ of the corresponding points of $\Delta$ converge to
\[
 p+\delta\bigl(e^{\alpha_1s+i\varphi_1},\ldots,e^{\alpha_ns+i\varphi_n}\bigr)\in U .
\]
Since $X\cap U$ is closed in $U$, it contains the torus
$\{|x_k-p_k|=\delta e^{\alpha_ks},\ 1\le k\le n\}$.
The closed polydisc bounded by this torus lies in $U$. By the submean inequality in each
variable, $u=-\infty$ on the open polydisc. Hence $u\equiv-\infty$ on $U$, a contradiction.
\end{proof}

The point $p$ is the only one with property \ref{it:circle-point}. Indeed, every point of
$\Gamma\setminus\{p\}$ has a neighborhood in $\Gamma$ that lies in $F(X_0\cap N)$ for a small open
set $N$ on which $F$ is biholomorphic, and $F(X_0\cap N)$ is a relatively closed complete
pluripolar subset of $F(N)$.

\subsection{Peak sets}\label{subsec:peak-question}

\Cref{thm:peak} assumes that the ambient set is complete pluripolar.
We do not know whether this is needed.

\begin{question}\label{q:peak-ambient}
Let $X$ be relatively closed in an open set $\Omega\subset\C^n$ and locally a cK-complement in $\Omega$, and let $A\subset X$ be a relatively closed set that peaks in $X$.
Is $A$ locally a cK-complement in $\Omega$?
\end{question}

The proof of \cref{thm:peak} uses the assumption to extend potentials
from a neighborhood of $X$ (\cref{prop:localization}).

\end{document}